\documentclass[11pt,a4paper]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={A quantitative separation between radial allocation and screening in the Lieb--Oxford inequality},pdfauthor={Kerem Kat}}
\title{A quantitative separation between radial allocation and screening in the Lieb--Oxford inequality}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every coefficient obtained by radial charge smearing and endpoint
allocation in the class studied here exceeds $1.52707$. Together
with Jinbo Zhang's shell certificate, this confines the infimum
of these coefficients to $[1.52707,1.53145]$, an interval of
relative width below $0.29\%$. The loss already occurs before
the endpoint costs are chosen. Even an optimal
estimate of the remaining direct-energy deficit gives this lower
bound. A single test density on sixty annuli suffices because the
deficit is convex in the reciprocal radius quantile of the cloud.
The bound allows countably many neutral channels of square-summable
total variation.

For comparison, we prove that the optimal three-dimensional
Lieb--Oxford constant satisfies $C_*<1.450790438$. We estimate the
overlap along rays crossing a nearest-neighbor bisector in
P\'alsson's screening construction, using estimates of Yong Li and
Kolli. Both quantitative bounds use exact rational computation.

We also determine the unique continuous optimal heights for the
exchange and uniform-ball kernels. An independent Fourier argument
gives a coefficient below $1.449902$ for densities taking values in
$\{0\}\cup[a,4a]$ for some $a>0$, with arbitrary spatial arrangement.
\end{abstract}
\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

How much does one lose in the Lieb--Oxford inequality by replacing
each point charge by a radial cloud and dividing the cost of each
interaction between its endpoints? The uniform ball is optimal for
the constant-density test and gives the ion-sphere value
\[
 C_0=\frac9{10}(4\pi/3)^{1/3}=1.45079275\ldots .
\]
P\'alsson's screening argument~\cite{Palsson} puts the optimal
universal constant below $C_0$. We show that every radial allocation
in the class defined below stays a fixed distance \emph{above} $C_0$.
The reason is already visible before the choice of endpoint costs.
Replacing the particles by their mean cloud discards both the
fluctuations of the smeared charge and part of the pair interaction.
Even an exact bound on the remaining direct-energy difference
cannot compensate for these losses.

\subsection{The inequality and the separation}
For $N\in\{1,2,\ldots\}$ let $\mathbb P$ be a probability law on
$(\mathbb R^3)^N$ whose summed one-body marginal has a density
$\rho\in L^1\cap L^{4/3}(\mathbb R^3)$, with $\int\rho=N$.
Symmetrizing $\mathbb P$ preserves both its density and its expected pair energy.
For finite-energy measures use the convention
\[
 D(f,g)=\frac12\iint_{\mathbb R^3\times\mathbb R^3}
                \frac{df(x)\,dg(y)}{|x-y|},\qquad D(f)=D(f,f).
\]
A density in $D(\cdot)$ denotes its measure against Lebesgue measure.
The indirect energy and the optimal universal constant are
\begin{align}
 E_{\mathrm{ind}}(\mathbb P)
 &=\int\sum_{1\le i<j\le N}|x_i-x_j|^{-1}\,d\mathbb P-D(\rho),\label{eq:energy}\\
 C_*&=\sup_{N\ge1}\ \sup_{\mathbb P}\,
           \frac{-E_{\mathrm{ind}}(\mathbb P)}{\int_{\mathbb R^3}\rho^{4/3}}.
 \label{eq:constant}
\end{align}
Interpolation gives $\rho\in L^{6/5}$, so the Hardy--Littlewood--Sobolev inequality
gives $D(\rho)<\infty$. Laws of infinite pair energy do not affect the supremum.

A radial allocation starts with a radial probability measure $\mu$
of finite self-energy. The cloud at $x$ is a translate of $\mu$
dilated by a multiple of $\rho(x)^{-1/3}$. One may also use signed
radial measures $z_k$ of mass zero with $\sum_k\|z_k\|_{\rm TV}^2<\infty$.
A nonnegative measurable function $h$ assigns a cost to each endpoint
at each scale. We call $h$ admissible if it covers the pair deficit
as in~\eqref{eq:alloc} and has finite cost $A(h)=\int_0^\infty h(a)a^{-2}\,da$.
Optimizing the common dilation gives the coefficient
$C_{\rm alloc}=(27\pi D(\mu)^2 A(h)/2)^{1/3}$
(Theorem~\ref{thm:smear}).

\begin{theorem}[Separation of the two coefficients]\label{thm:interval}
For every certificate of Theorem~\ref{thm:smear},
\[
 C_*< C_0 < 1.52707 < C_{\rm alloc}.
\]
In particular $C_{\rm alloc}-C_*>0.0762772$.
\end{theorem}
\begin{proof}
The two inputs are P\'alsson's upper bound~\cite[Theorem~2]{Palsson}
and the allocation floor of Theorem~\ref{thm:annular-floor}.
The comparison uses $C_0^3=243\pi/250$ and
$\pi<3.14159266$, which give $C_0<1.4507928$.
\end{proof}

Write $C_{\rm rad}$ for the infimum of $C_{\rm alloc}$ over the
class in Theorem~\ref{thm:smear}. The lower bound above and Zhang's
explicit allocation~\cite{Zhang} give
\[
 1.52707\le C_{\rm rad}\le1.531448133830534 .
\]
The width is less than $0.29\%$ of the lower endpoint. This
interval concerns the best coefficient of the method. The physical
constant $C_*$ lies strictly below the entire interval.

This separation already follows from Part~I and the cited upper bound.
Part~II gives two refinements. The first, Theorem~\ref{thm:angular-screen},
uses only P\'alsson's screening estimates as external screening inputs.
The stronger result below also uses the oscillation and packing
estimates of Yong Li and Kolli~\cite{YLi,Kolli}.
Both refinements use finite polynomial checks.

\begin{theorem}[Universal bound by screening]\label{thm:universal}
For the laws in~\eqref{eq:constant} and every allocation of
Theorem~\ref{thm:smear},
\[
 C_*\le (4\pi/3)^{1/3}(.9-1.44\cdot10^{-6})<1.450790438,
 \qquad C_{\rm alloc}-C_*>0.0762795.
\]
\end{theorem}
\begin{proof}
Drop the nonnegative remainder in Theorem~\ref{thm:priced-overlap}
and use the allocation floor of Theorem~\ref{thm:annular-floor}.
\end{proof}

\paragraph{Exact allocation at fixed kernel.}
Can a better choice of endpoint costs recover the loss?
Theorem~\ref{thm:interval} excludes this possibility even if we
optimize the cloud and the neutral channels as well. For two fixed
kernels we can say exactly what optimization achieves.
Theorems~\ref{thm:exact-exchange} and~\ref{thm:exact-ball} give
the unique continuous minimizing heights for exchange and for
the uniform ball without auxiliary channels. In both cases the
optimal pairing reflects an interval in the coordinate $a^{-4}$.

\paragraph{What remains after screening.}
The remainder in Theorem~\ref{thm:priced-overlap} includes the
electric field near faces shared by neighboring cells. For smooth
laws satisfying the local density and separation hypotheses of
Theorem~\ref{thm:midpoint-budget}, a coefficient below $1.45$
follows if small eligible cells carry at least $98\%$ of the
expected site weight, or if eligible sites with at least twelve
nearby neighbors carry at least $49\%$. Establishing such a gain
for arbitrary laws remains open.

\paragraph{A density condition without a geometric hypothesis.}
Theorem~\ref{thm:fourfold} gives $-E_{\rm ind}<1.449902\int\rho^{4/3}$
if the positive values of $\rho$ lie in $[a,4a]$ for some $a>0$.
This argument uses neither screening estimates from other papers
nor regularity of the support. It chooses seven scales and retains
the signs of spatial differences of clipped densities.

\subsection{Testing radial clouds}

Theorem~\ref{thm:annular-floor} uses a single annular density.
The reciprocal radius quantile makes the cloud energy linear
and the tested deficit convex. It therefore suffices to check a
family of one-dimensional integral inequalities at one reference
cloud. Two simpler tests give an independent analytical explanation
of the strict separation.

Figure~\ref{fig:radial} illustrates these two analytical tests.
One varies the cloud at fixed density. The other varies the density
while keeping the cloud fixed.

The first test uses constant density in a growing ball. It bounds
$C_{\rm alloc}^3$ from below by $\frac92\pi D(\mu)^2 M_2(\mu)$,
where $M_2(\mu)=\int |x|^2\,d\mu(x)$. The channel contributions
drop out. To see which clouds can nearly attain the bound $C_0$,
write $B_R$ for the uniform probability on the ball of radius $R$
about the origin. For finite $M_2$, Theorem~\ref{prop:transport-stability}
gives the sharp estimate
\[
 D(\mu)^2 M_2(\mu)\ge\frac{(3/5)^3}{1-\eta^2},\qquad
 \eta^2=\frac{\min_{R>0} W_2^2(\mu,B_R)}{M_2(\mu)} .
\]
Here $W_2$ is the quadratic transport distance. Matching radial
quantiles turns the deficit into an integral of a square. At any
fixed positive distance $\eta<1$, a vanishing amount of mass on a
receding shell shows that the bound is sharp.

After normalizing
$M_2=3/5$, we use the same density $1+\frac1{10}\cos(2x_1)$
in large boxes for every cloud close to $B_1$. Smearing attenuates
the first harmonic and creates higher ones because the radius itself
oscillates. We show that the gain from the first harmonic exceeds
the cost of all the others. This proves the strict lower bound even
if one could estimate the remaining direct-energy difference
optimally for every density
(Theorem~\ref{thm:strict-allocation-floor}).

\subsection{What screening retains}

The allocation proof discards the excess of the point interaction
over the cloud interaction. Screening counts particles in balls
about observation points. Two effects compete. If the radius enclosing
a fixed expected charge varies substantially, its gradient yields a
saving. If it varies little, a packing argument forces balls to contain
several particles often enough to yield a saving from overlap.
Section~\ref{sec:screen} controls the variance introduced by comparing
different charges. Section~\ref{sec:packing} converts that control
into the upper bound in Theorem~\ref{thm:angular-screen}.

As the observation radius tends to infinity, the boundary of the ball
approaches a plane. Keeping the resulting flux term improves the
estimate for bounded systems. For example, if $N\ge2$ and the support
has diameter $d$, Corollary~\ref{cor:diameter} gives
\[
 d\int\rho^{4/3}\le107
 \quad\Longrightarrow\quad
 -E_{\rm ind}(\mathbb P)<1.45\int\rho^{4/3}.
\]

\subsection{Relation to previous bounds}

\paragraph{Smearing and allocation.}
The smearing argument goes back to Onsager~\cite{Ons39}.
We use the form developed by Lieb and Narnhofer~\cite{LN75}
and Lieb and Oxford~\cite{LO81}. Lieb's original upper bound
$8.52$~\cite{Lie79} was reduced to $1.68$ by Lieb and Oxford,
who also proved $C_*>1.23$. Numerical optimization gave
$1.6358$ for Chan and Handy~\cite{CH99} and $1.5765$ for Lewin,
Lieb and Seiringer~\cite[eq.~(79)]{LLS22}. Ye Li's multichannel
construction gives $1.5342$ with a computer verifier~\cite{Li}.
In the Physics Commons problem PC-591, Han~\cite{Han} obtained
$1.533854377386614$. Tunguz~\cite{Tunguz} improved this to
$1.532813006302011$ and Zhang~\cite{Zhang} to $1.531448133830534$.
These shell certificates passed the task checker. To identify
Zhang's allocation in our notation, use the probability profile
$\mu$ on the grid of 98 radii and take $\nu-\mu$ together with
the 16 explicit channels as the neutral measures $z_k$. The
matrix $W$ and the cube $(27\pi/2)D^2 A$ in Section~\ref{sec:allocation}
then agree with the certificate. Zhang also reports a dual lower
bound of $1.531010259322251710$ for the allocation problem with
those measures fixed. That restriction is essential.

For finitely many shells and neutral channels, Generalised
Superintelligence~\cite[Proposition~7]{GSI} obtained the lower
bound $C_{\rm alloc}\ge C_0$ by testing equal scales.
Theorem~\ref{thm:floor} extends this bound to general radial
profiles and countably many channels. The periodic test in
Theorem~\ref{thm:strict-allocation-floor} makes the bound strict
even for the uniform ball.

Appendix~\ref{app:certificates} considers directional channels.
For a finite shell profile we identify the optimal shell allocation cost
with a maximum over measures on pairs of scales. At any finite upper
cutoff, allowing neutral directional channels with a common orientation
leaves this cost unchanged (Theorem~\ref{thm:cutoff-duality}).
Section~\ref{app:examples} gives an explicit ball allocation with
coefficient at most $1.6067$. For both the ball and exchange kernels
of~\cite{LLS22}, a local perturbation strictly lowers the cost of the
greedy height (Proposition~\ref{prop:greedy}). This concerns optimality
of the construction and leaves the upper bounds intact.
The exact solutions show where the greedy rule must be replaced
by reflection.

\paragraph{Constant backgrounds and screening.}
For a density constant on its support, the classical
coefficient $1.451$~\cite{LLS22,LN75} can be reduced to
$1.448178733$ using the jellium minorant of Generalised
Superintelligence~\cite[Result~2]{GSI}. Section~\ref{sec:fourfold}
explains the transfer to fluctuating counts and gives a coefficient
below $1.44811$. For general densities the estimate with coefficient
$1.451$ and a gradient correction is due to~\cite{BBL12}.
To compare unconditional bounds write
$C_*\le (4\pi/3)^{1/3}(.9-\delta)$. A larger $\delta$ gives a
smaller upper bound.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Source & Main ingredient & Decrement $\delta$\\
\midrule
P\'alsson~\cite[Thms.~2 and S17]{Palsson} & Observation-centered screening & $3\cdot10^{-23}$\\
Yong Li~\cite[Thm.~1]{YLi} & Quantitative screening & $6\cdot10^{-7}$\\
Kolli~\cite[Cor.~2]{Kolli} & Weighted cells & $6.095\cdot10^{-7}$\\
\midrule
Theorem~\ref{thm:angular-screen} & Variance and packing & $2.52\cdot10^{-8}$\\
Theorem~\ref{thm:tangent-radius} & Bisector estimate & $1.21\cdot10^{-6}$\\
Theorem~\ref{thm:priced-overlap} & Full overlap estimate & $1.44\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}
The first refinement isolates the roles of variance and packing.
The last two use the inequalities stated in
Section~\ref{sec:screen-imports}. We use these preprint results as
mathematical inputs. Both preprints are available on Hexagon.
The arithmetic certificate checks our finite
estimates and does not verify the cited proofs.
A density cutoff adapted to each bisector crossing controls all
rays with a single integral. Keeping the background interaction
on those rays gives the final improvement.

\paragraph{The optimal constant.}
The lower bound
$C_*\ge-e_{\rm BCC}=1.4442\ldots$ comes from the body-centered cubic
crystal~\cite{LLS19,CP19,LLS22}. Whether $C_*$ equals the negative
energy per particle of the uniform electron gas, conjecturally
$1.4442\ldots$, remains open~\cite{LP93,OC07,RPCP09,LLS22}.
For optimizers at fixed particle number see~\cite{DML26,Ros26}.

\subsection{Structure of the argument}

After the definitions in Section~\ref{sec:allocation}, the three
parts can be read independently. Appendices~\ref{app:variance}
and~\ref{app:packing} contain the technical estimates for the
first screening proof. In Part~I, $J$ denotes the exchange cost and
$g$ the greedy height. Part~II starts afresh with the averaging
deficit $J$ and the screening profile $g$. Part~III returns to
physical units and uses Fourier minorants.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}p{.64\linewidth}@{}}
\toprule
Question & Route through the proof\\
\midrule
Where is the loss? & For the separation alone, read
Section~\ref{sec:allocation} through Section~\ref{sec:annuli}.
The rest of Section~\ref{sec:floor} gives an analytical alternative.\\[3pt]
What is the best height? & Sections~\ref{app:examples}--\ref{sec:exact-ball}
treat fixed kernels. Appendix~\ref{app:certificates} gives shell duality.\\[3pt]
What uses only P\'alsson's estimates? &
Sections~\ref{sec:screen}--\ref{sec:packing} and
Appendices~\ref{app:variance}--\ref{app:packing} give the first refinement.\\[3pt]
What gives the strongest universal bound? &
From Section~\ref{sec:screen-identity} go to
Sections~\ref{sec:tangent-radius}--\ref{sec:priced-overlap}.\\[3pt]
When can we go below $1.45$? & Section~\ref{sec:fourfold} uses the density
range alone. Sections~\ref{sec:diameter}, \ref{sec:obstructions}
and~\ref{sec:midpoint-budget} study geometric conditions.\\
\bottomrule
\end{tabular}
\end{center}

\part{The limits of allocation}
\section{Radial allocation}\label{sec:allocation}

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Notation in Part I & Meaning\\
\midrule
$\mu,\ z_k$ & Probability cloud and neutral channels\\
$a,b$ & Pair distance in the two local units of length\\
$h,\ A(h)$ & Endpoint height and its integrated cost\\
$f(a)=a^3h(a)/2$ & Height after symmetrizing the constraint\\
$d,\ g$ & Diagonal lower bound and greedy height for a fixed kernel\\
\bottomrule
\end{tabular}
\end{center}

At a fixed separation the interaction between two clouds depends
on their two scales. An allocation bounds this function of two
variables by a sum of endpoint costs. The advantage is that each
cost can then be integrated in spherical coordinates about its own
endpoint. We first describe the construction for finite mixtures of
shells, where neutrality amounts to a row-sum identity.

Let $\sigma_r$ denote the centered uniform probability on the sphere of
radius $r$, with $\sigma_0=\delta_0$. Start with finitely many positive
radii and finitely many channels. Put $\mu=\sum_i p_i\sigma_{r_i}$ with $p_i\ge0$ and
$\sum_i p_i=1$, and $z_k=\sum_i z_{ki}\sigma_{r_i}$ with
$\sum_i z_{ki}=0$. Write
\[
 W_{ij}=p_i p_j-\sum_k z_{ki}z_{kj},\qquad
 \sum_i W_{ij}=p_j,\qquad \sum_{ij}W_{ij}=1.
\]
Let $e$ be a unit vector. Define the unit-separation shell deficit
$\delta(R,S)=1-\iint|e+x-y|^{-1}\,d\sigma_R(x)d\sigma_S(y)$, and put
\[
 K(a,b)=\sum_{ij} W_{ij}\delta(r_i/a,r_j/b),\qquad
 D=D(\mu)=\sum_{ij}\frac{p_i p_j}{2\max(r_i,r_j)}.
\]
The last equality is Newton's theorem. At unit separation the two-shell deficit is
\[
\delta(X,Y)=
\begin{cases}
0,&X+Y\le1,\\
1-1/\max(X,Y),&|X-Y|\ge1,\\
(X+Y-1)^2/(4XY),&\text{otherwise}.
\end{cases}
\]
This follows by Newton's shell theorem, integrating
\(\min(1/t,1/Y)\,t\,dt/(2X)\) from \(|1-X|\) to \(1+X\) for the mutual potential. In particular \(0\le\delta\le1\) and \(\delta\) increases in \(X,Y\).

\begin{theorem}[From an allocation to the Lieb--Oxford inequality]\label{thm:smear}
Suppose $h:(0,\infty)\to[0,\infty)$ is measurable,
$A=A(h)=\int_0^\infty h(a)\,da/a^2<\infty$, and
\begin{equation}
 2K(a,b)\le \frac{h(a)}{b^3}+\frac{h(b)}{a^3}
                 \qquad(a,b>0).                              \label{eq:alloc}
\end{equation}
Then $C_*^3\le (27/2)\pi D^2 A$. The same implication holds for every radial
probability profile $\mu$ of finite self-energy $D(\mu)<\infty$, with radial
neutral channels satisfying $\sum_k\|z_k\|_{\rm TV}^2<\infty$, the shell sums being read as
integrals against the radial measures; in particular for the uniform
ball.
\end{theorem}
\begin{proof}
We give the symmetric-profile specialization of the smearing method
of~\cite{LLS22,Li}. Fix $\lambda>0$. At every $x$ with $\rho(x)>0$,
scale the profile radii by $1/(\lambda\rho(x)^{1/3})$ and translate the
result to $x$. Denote the resulting measures by $\mu_x,z_{k,x}$.
Almost surely every particle lies in the positive-density set. The difference
of independent centered radial displacements is radial. Therefore Newton's
theorem gives $2D(\mu_x,\mu_y)\le |x-y|^{-1}$ for distinct centers.
Define $\bar\mu=\int\rho(x)\mu_x\,dx$ and analogously $\bar z_k$.
Positivity of the Coulomb quadratic form, applied to the fluctuation of
$\sum_i\mu_{x_i}$ about its mean, gives
\[
 \mathbb E\sum_{i<j}|x_i-x_j|^{-1}
 \ge D(\bar\mu)-\int\rho(x)D(\mu_x)\,dx.
\]
Here $D(\mu_x)=\lambda\rho(x)^{1/3}D$. Each $D(\bar z_k)$ is nonnegative.
All averaged signed forms exist: the variation profiles have bounded mass
and their radial pair potentials are bounded by that mass product times
$|x-y|^{-1}$. Thus the absolute channel contributions sum to at most
$D(\rho)\sum_k\|z_k\|_{\rm TV}^2$. The expected self-energy is finite. It suffices to treat
laws with finite expected point-pair energy.

Set $r=|x-y|$, $a=\lambda r\rho(x)^{1/3}$ and
$b=\lambda r\rho(y)^{1/3}$. Expanding the signed forms gives the identity
\[
 D(\rho)-D(\bar\mu)+\sum_kD(\bar z_k)
 =\frac12\iint_{\rho(x)\rho(y)>0}
        \frac{\rho(x)\rho(y)}r K(a,b)\,dx\,dy.
\]
Multiply \eqref{eq:alloc} by $\rho(x)\rho(y)/(4r)$ and integrate.
Symmetry makes the two terms equal. Since $h\ge0$ we may extend the
remaining $y$ integration over all of $\mathbb R^3$. Radial integration
about $x$ then bounds the right side of the identity by
\[
 \frac1{2\lambda^3}\int\rho(x)
       \int_{\mathbb R^3}\frac{h(\lambda|x-y|\rho(x)^{1/3})}{|x-y|^4}
                          \,dy\,dx
 =\frac{2\pi A}{\lambda^2}\int\rho^{4/3}.
\]
Thus $-E_{\rm ind}(\mathbb P)\le (\lambda D+2\pi A/\lambda^2)
\int\rho^{4/3}$ for every $N$ and $\mathbb P$.
Taking $\lambda=(4\pi A/D)^{1/3}$ proves the assertion for $A>0$,
and the case $A=0$ follows by taking $\lambda\downarrow0$.
The argument uses only radial averaging, bilinearity and finite energies,
so it applies to the dilated radial profiles as well.
\end{proof}

\begin{proposition}[Two floors for every feasible height]\label{prop:floors}
Let $h\ge0$ satisfy~\eqref{eq:alloc} for a profile with $q(a)=K(a,a)$ and
$L_0(a)=2a^3\sum_ip_i(1-a/r_i)_+$. Then $h(a)\ge a^3q(a)$ for every $a>0$, and
$\liminf_{b\to\infty}h(b)\ge\max_{a>0}L_0(a)$.
\end{proposition}
\begin{proof}
Taking $b=a$ in~\eqref{eq:alloc} gives the first claim. Multiplying
\eqref{eq:alloc} by $a^3$ gives $h(b)\ge2a^3K(a,b)-(a/b)^3h(a)$. Fix $a$ and
let $b\to\infty$. Then, with $X_i=r_i/a$, $Y_j=r_j/b\to0$ and $\delta(X_i,Y_j)\to(1-1/X_i)_+$
(at $X_i=1$ both sides tend to $0$), so $K(a,b)\to\sum_{ij}W_{ij}(1-a/r_i)_+
=\sum_ip_i(1-a/r_i)_+=L_0(a)/(2a^3)$ by the row sums $\sum_jW_{ij}=p_i$.
Hence $\liminf_{b\to\infty}h(b)\ge L_0(a)$ for every $a$. For the finite
shells here, $L_0$ extends continuously by zero at the origin, is positive
for small positive $a$ and vanishes beyond the largest radius.
\end{proof}

\section{Stability and the strict lower bound}\label{sec:floor}

The proof of Theorem~\ref{thm:smear} drops the expected fluctuation
energy $D(\sum_i\mu_{x_i}-\bar\mu)$ and the difference between the
point and cloud pair energies. What is the best coefficient one
could obtain after this step? We first show that constant densities
alone force a cost of at least $C_0$. We then take the supremum
over all test densities and show that the cost is strictly higher.

\subsection{The cost at equal scales}\label{sec:diag}

\begin{lemma}[Diagonal cost]\label{lem:diagcost}
For $r,s>0$, $\int_0^\infty a\,\delta(r/a,s/a)\,da=(r^2+s^2)/6$.
Consequently, for every profile with finitely many shells and finitely many
channels, with weights $W_{ij}=p_ip_j-\sum_kz_{ki}z_{kj}$
(or the two-measure weights of~\cite{LLS22}) whose rows sum to $p_i$,
\[
 \int_0^\infty a\,q(a)\,da=\frac13\sum_ip_ir_i^2=\frac13 M_2(\mu),
\]
independently of the channels.
\end{lemma}
\begin{proof}
Let $r\ge s$ and $d=r-s$. By the shell formula, $\delta(r/a,s/a)$ equals
$1-a/r$ for $a\le d$, $(r+s-a)^2/(4rs)$ for $d\le a\le r+s$, and $0$ beyond.
Hence the integral is
$d^2/2-d^3/(3r)+\int_0^{2s}(r+s-u)u^2\,du/(4rs)$, which equals
$(r^3+rs^2)/(6r)=(r^2+s^2)/6$. Summing against $W_{ij}$ and using
$\sum_jW_{ij}=p_i$ and the symmetry of $W$ gives
$\frac16\sum_{ij}W_{ij}(r_i^2+r_j^2)=\frac13\sum_ip_ir_i^2$.
\end{proof}

\begin{lemma}[Ball inequality]\label{lem:ball}
For every radial probability measure $\mu$ with finite second moment,
either $D(\mu)=\infty$ or $D(\mu)^2M_2(\mu)\ge27/125$.
The uniform ball attains equality.
\end{lemma}
\begin{proof}
Assume $D(\mu)<\infty$. Then $M_2>0$, since zero moment would force
$\mu=\delta_0$. For radial measures, $\frac1{\max(r,s)}=\int_0^\infty\mathbf 1_{t>r}\mathbf
1_{t>s}\,t^{-2}dt$, so $2D(\mu)=\int_0^\infty G(t)^2t^{-2}dt$ with
$G(t)=\mu(\{|x|<t\})$. Let $H(t)=\min(1,t^3/R^3)$, the distribution function of
the uniform ball of radius $R$. From $(G-H)^2\ge0$,
\[
 2D(\mu)\ \ge\ 2\int_0^\infty GH\,t^{-2}dt-\int_0^\infty H^2t^{-2}dt
 =2\int u_R\,d\mu-\frac{6}{5R},
\]
where $u_R(r)=\int_r^\infty H(t)t^{-2}dt$ is the potential of the ball:
$u_R(r)=\frac{3}{2R}-\frac{r^2}{2R^3}$ for $r\le R$ and $1/r$ for $r\ge R$. Since
$1/r\ge\frac3{2R}-\frac{r^2}{2R^3}$ for $r\ge R$, $u_R(r)\ge\frac3{2R}-\frac{r^2}{2R^3}$
for all $r$, so $D(\mu)\ge\frac{9}{10R}-\frac{M_2}{2R^3}$ for every $R>0$. The
choice $R^2=\frac53M_2$ gives $D(\mu)\ge\frac35\big(\frac{3}{5M_2}\big)^{1/2}$.
The uniform ball has $D=3/(5R)$ and $M_2=3R^2/5$.
\end{proof}

\begin{theorem}[Ion-sphere floor for radial allocation]
\label{thm:floor}
Let $\mu\ne\delta_0$ be any radial probability profile with finite second
moment and finite self-energy, $z_k$ neutral radial channels of finite total
variation whose squared total variations are summable in $k$, and $h\ge0$ any measurable
height satisfying~\eqref{eq:alloc}. Then
\[
 \tfrac{27}{2}\pi D(\mu)^2A(h)\ \ge\ \tfrac92\pi D(\mu)^2M_2(\mu)\ \ge\
 \tfrac{243}{250}\pi ,
\]
so the constant given by the certificate is at least
$\big(\tfrac{243\pi}{250}\big)^{1/3}=\tfrac9{10}\big(\tfrac{4\pi}3\big)^{1/3}
=C_0$, the Lieb--Narnhofer jellium constant~\cite[eq.~(A.4)]{LN75}.
This includes the two-measure bound of~\cite{LLS22} and radial
spreadings satisfying the same hypotheses.
\end{theorem}
\begin{proof}
It suffices to show $A(h)\ge M_2/3$; then multiply by $\frac{27}{2}\pi D^2$
and apply Lemma~\ref{lem:ball}. For finitely many shells and channels this
is Proposition~\ref{prop:floors}, $h(a)\ge a^3q(a)$, together with
Lemma~\ref{lem:diagcost}. In general no moment of the channels is needed.
In the proof of Theorem~\ref{thm:smear}, the identity, $D(\bar z_k)\ge0$ and
the allocation bound give, for every $\lambda>0$ and every bounded density
$\rho$ of compact support,
\[
 D(\rho)-D(\bar\mu)\le\frac{2\pi A(h)}{\lambda^2}\int\rho^{4/3},
\]
in which the channels no longer appear. Take $\rho=\rho_0\mathbf 1_B$ with $B$ a
ball of radius $L$. All points have the same scale $s=1/(\lambda\rho_0^{1/3})$,
so $\bar\mu=\rho*\mu_s$ with $\mu_s$ the profile scaled by $s$, and
\[
 D(\rho)-D(\bar\mu)=\frac{\rho_0^2}2\int k(z)\,|B\cap(B+z)|\,dz,\qquad
 k(z)=\frac1{|z|}-\Big(\mu_s*\mu_s*\frac1{|\cdot|}\Big)(z).
\]
By Newton's theorem $k\ge0$, and for a radial probability measure $\nu$,
$\int[|z|^{-1}-(\nu*|\cdot|^{-1})(z)]\,dz=\frac{2\pi}3\int|y|^2d\nu(y)$ (for a
sphere of radius $r$ the integrand is $(|z|^{-1}-r^{-1})_+$, with integral
$\frac{2\pi}3r^2$); since $\mu_s*\mu_s$ has second moment $2M_2s^2$,
$\int k=\frac{4\pi}3M_2s^2$. As $L\to\infty$, $|B\cap(B+z)|/|B|$ increases to
$1$, so by monotone convergence
\[
 \frac{D(\rho)-D(\bar\mu)}{\int\rho^{4/3}}\longrightarrow
 \frac{\rho_0^{2/3}}2\cdot\frac{4\pi}3M_2s^2=\frac{2\pi M_2}{3\lambda^2}.
\]
Hence $2\pi A(h)\ge\frac{2\pi}3M_2$. For the two-measure formula take
$z=\nu-\mu$, so that $\mu\otimes\mu-z\otimes z
=\mu\otimes\nu+\nu\otimes\mu-\nu\otimes\nu$.
\end{proof}

\paragraph{Relation to earlier work.}
Lieb and Oxford state, after their equation (26) and without proof, that in
their scheme (one profile, the test point as second measure) a variational
argument shows that the optimal profile would be the uniform ball, with the
constant $1.451$, if the positive part $[\partial F/\partial a]_+$ in their estimate
were replaced by $\partial F/\partial a$~\cite[p.~433]{LO81}.
Benguria, Bley and Loss repeat the remark~\cite[Remarks~1.2(iii)]{BBL12}.
For the finite-shell result of~\cite[Proposition~7]{GSI}, the
identity above absorbs the signed measure $\nu$ of mass one
into a single neutral channel $\nu-\mu$. In the general case the
large-ball test avoids imposing moments on the individual channels.

\subsection{Testing the energy difference directly}\label{sec:beyond}

The constant-density argument suggests a way to test all channels
at once. We can choose any density in the direct-energy estimate,
even when we know nothing about its optimal particle law.
For every certificate $(\mu,z,h)$ of the family, every $\lambda>0$ and every
test density $\rho$, the identity of Theorem~\ref{thm:smear}, positivity of
$D(\bar z_k)$ and the allocation bound give
\[
 \frac{2\pi A(h)}{\lambda^2}\ \ge\ \frac{F_\lambda(\rho)}{\int\rho^{4/3}},\qquad
 F_\lambda(\rho)=D(\rho)-D(\bar\mu_{\lambda,\rho}).
\]
Take the supremum over all nonzero nonnegative $\rho\in L^1\cap L^{4/3}$
of arbitrary mass. Since $F_1(\lambda^3\rho)=\lambda^6 F_\lambda(\rho)$
and $\int(\lambda^3\rho)^{4/3}=\lambda^4\int\rho^{4/3}$,
\[
 S(\mu)=\sup_\rho\frac{\lambda^2 F_\lambda(\rho)}{\int\rho^{4/3}}
\]
is independent of $\lambda$. Thus every coefficient $C$ obtained from
Theorem~\ref{thm:smear} satisfies
$C^3\ge\frac{27}{4}D(\mu)^2S(\mu)$. The large balls in the proof of
Theorem~\ref{thm:floor} give $S(\mu)\ge\frac{2\pi}3 M_2(\mu)$.

To see why $S(\mu)$ locates the loss, bypass the endpoint costs
altogether. The best bound of the form
$F_\lambda(\rho)\le S(\mu)\lambda^{-2}\int\rho^{4/3}$ gives the
coefficient
\[
 \inf_{\lambda>0}\{\lambda D(\mu)+S(\mu)/\lambda^2\}
 =\left(\tfrac{27}4D(\mu)^2S(\mu)\right)^{1/3}.
\]
It is this quantity that we bound from below in
Theorem~\ref{thm:annular-floor}.

\subsection{Convexity in reciprocal radii}
Let $X(s)$ be the reciprocal of the radius quantile on $0<s<1$.
Finite energy excludes an atom at the origin. Write $X,Y$ also for
independent draws from this nonincreasing function with uniform arguments.
Newton's theorem gives
\[
 D(X)=\tfrac12\mathbb E\min(X,Y)=\int_0^1 sX(s)\,ds,
 \qquad M_2=\mathbb E X^{-2}.
\]
Conversely every nonincreasing function positive and finite almost
everywhere defines a radial law this way. For two distinct points
$z,w$ of positive density put
$a=|z-w|\rho(z)^{1/3}$, $b=|z-w|\rho(w)^{1/3}$.
Write $I_\rho=\int\rho^{4/3}$. Let $P_\rho$ be the image of
$\rho(z)\rho(w)\,dz\,dw/(8\pi I_\rho|z-w|)$ by this pair of scales.
Then
\[
 \frac{F_1(\rho)}{2\pi I_\rho}=F_{P_\rho}(X),\qquad
 F_P(X)=2\int\mathbb E\psi(aX,bY)\,dP(a,b).
\]
Here $\psi(p,q)=\delta(1/p,1/q)$ is the shell deficit at unit
separation. Averaging over one shell by Newton and integrating over
the other gives
\[
 \psi(p,q)=
 \begin{cases}
 0,&1/p+1/q\le1,\\
 1-p,&1/p\ge1+1/q,\\
 1-q,&1/q\ge1+1/p,\\
 (p+q-pq)^2/(4pq),&\text{otherwise}.
 \end{cases}
\]
In the last, strict overlap region, its Hessian has diagonal entries
$q/(2p^3),p/(2q^3)$ and determinant
\[
 \tfrac1{16}\left(4/(pq)^2-(1-p^{-2}-q^{-2})^2\right)>0
\]
by the strict triangle inequalities for $1,1/p,1/q$. The gradients
match those of the affine pieces at each boundary. Restriction to
lines therefore proves convexity. The function extends continuously
and convexly to the axes by the value one, since
$1-\min(p,q)\le\psi\le1$. In particular each $F_P$ is convex
under pointwise interpolation of reciprocal quantiles.

\subsection{A supporting-plane criterion}

Fix a test density $\rho$ and write $\Phi(X)=F_{P_\rho}(X)$.
A tangent to $\Phi$ at one reference cloud gives a lower bound for
every cloud. To compare its linear term with the self-energy, it
suffices to test indicators of initial intervals. Indeed these are
the superlevel sets of every decreasing reciprocal quantile.

\begin{lemma}[Supporting plane]\label{lem:quantile-plane}
Suppose $A>0$, $L>0$ and a nonnegative measurable function $w$ satisfy
\[
 \Phi(X)\ge A-\int_0^1 w(s)X(s)\,ds,\qquad
 2\int_0^u w(s)\,ds\le Lu^2\quad(0\le u\le1)
\]
for all reciprocal quantiles of finite energy. Then
$\Phi(X)\ge A-LD(X)$ for every such quantile.
\end{lemma}
\begin{proof}
For $X=\mathbf1_{(0,u)}$ the second inequality reads
$\int wX\le L\int sX(s)\,ds$. Integrating this comparison over
the superlevel sets of any $X$ gives $\int wX\le LD(X)$ by
Tonelli's theorem. In particular the supporting integral is finite.
\end{proof}

\begin{corollary}[Optimization over dilations]\label{cor:quantile-scale}
Under the hypotheses of Lemma~\ref{lem:quantile-plane}, every radial
probability $\mu$ of finite self-energy satisfies
\[
 \tfrac{27}4D(\mu)^2S(\mu)\ge 2\pi A^3/L^2 .
\]
\end{corollary}
\begin{proof}
Since $S(\mu)\ge2\pi\Phi(X)$, the left side is at least
$(27\pi/2)D^2(A-LD)$. Dilating the cloud preserves $D^2S$,
since $S$ scales as length squared. We may therefore choose
$D=2A/(3L)$, which maximizes the cubic.
\end{proof}

\subsection{A single annular test for all clouds}\label{sec:annuli}

\begin{theorem}[Annular lower bound]\label{thm:annular-floor}
For every radial probability $\mu$ of finite self-energy,
\[
 \left(\tfrac{27}4D(\mu)^2S(\mu)\right)^{1/3}>1.52707 .
\]
\end{theorem}
\begin{proof}
Use the radial test $\rho=c(r)^3$ on the sixty annuli specified by
\texttt{EDGES} in \path{floor/annuli.py}, with reciprocal heights
$1/c$ given by \texttt{SCALES} in the same integer units. Set $c=0$
elsewhere. With $I=\int_0^\infty r^2c(r)^4\,dr$ we have
$\Phi(X)=F_1(c^3)/(8\pi^2 I)$.

We compute the tangent at a reference cloud built from six uniform
balls. Its cumulative mass is
$F_0(t)=\sum p_j\min(1,(t/\beta_j)^3)$ for $t\ge0$, where
\begin{align*}
 100\beta&=(45,57,69,80,93,105),\\
 10^7p&=(-176896,-957116,1440668,1644326,1755349,6293669).
\end{align*}
The tail sums $\sum_{j\ge i}p_j/\beta_j^3$ are strictly positive,
so this is a probability with strictly increasing cumulative mass
up to its last radius. Write $Q_0$ for its quantile.
Write $X_0=1/Q_0$.

Extend $c$ evenly, write $a=1/c(r)$, $b=1/c(y)$ on the occupied
intervals, and use independent $U,V$ on $[-1,1]$ with respective densities $1/2$
and $3(1-v^2)/4$. These are the projections of a uniform unit
shell and a uniform unit ball.
For a first shell of radius $t$ and a second reference draw put
\[
 g_t(d)=\sum_j p_j\mathbb E|d+atU+b\beta_jV|-|d|,\qquad
 B(t)=\frac{t}{I}\int_{r>0,\,y\in\mathbb R}
 \frac{ry}{(ab)^3}g_t(r-y)\,dr\,dy .
\]
Indeed at separation $l$ and fixed displacement length $h$ the
radial deficit is $1/l-1/\max(l,h)$. Multiplication by $l$ gives
the derivative in $l$ of $l-\mathbb E|l+hU|$. Angular integration
runs from $|r-y|$ to $r+y$ with weight $l/(2ry)$ for positive
$r,y$. The displacement projection has the indicated law, and
reflection accounts for the upper endpoint. Thus
\[
 F=\Phi(X_0)=\tfrac12\int B(t)/t\,dF_0(t),\qquad
 \ell(t)=tB'(t)-B(t),\qquad G=\int\ell(t)/t\,dF_0(t).
\]
By joint convexity in reciprocal radii, the two equal first variations
cancel the half and give slope $-\ell(t)$ at $X_0(F_0(t))$.
Indeed, for fixed positive radii the shell deficit has a continuous
first derivative in reciprocal radius, bounded by the pair scale
by the displayed formula for $\psi$. This cancels the Coulomb
singularity and permits differentiation for the bounded test of
compact support. Its derivative is nonpositive, so $\ell\ge0$.
Integrating the pointwise tangent inequality therefore gives
\[
 \Phi(X)\ge F+G-\int_0^1 w(s)X(s)\,ds,
 \qquad w(s)=\ell(Q_0(s)).
\]
In particular $G=\int wX_0$. The exact calculation in
Appendix~\ref{app:annular-check} gives, with $L=.75930$,
\[
 2\int_0^t\ell\,dF_0\le LF_0(t)^2,\qquad
 F>.22909088,\qquad G>.45968219 .
\]
As $F_0(t)$ runs from zero to one this is precisely the initial
interval condition. Corollary~\ref{cor:quantile-scale} with
$A=F+G$ gives the asserted bound.
\end{proof}

\subsection{An independent analytical obstruction}\label{sec:strict-floor}

We can see why equality at $C_0$ fails without using the annular
certificate. The constant-density test forces a nearly optimal
cloud to resemble a ball. A periodic perturbation of the density
then raises the cost uniformly for all such clouds. This argument
gives a weaker numerical bound and a sharp stability estimate
for the constant-density test.

\subsubsection{Sharp stability of the ball}

A dilation preserves $D^2 M_2$. We therefore measure the distance
to the whole family of uniform balls. In radial quantiles this family
is a ray in $L^2(0,1)$, so finding the nearest ball requires only an
orthogonal projection.

\begin{theorem}[Sharp stability modulo dilation]\label{prop:transport-stability}
Let $\mu$ be a radial probability on $\mathbb R^3$ of finite Coulomb
self-energy $D$ and finite second moment $M_2$. Write $B_R$ for the
uniform probability on the ball of radius $R$ centered at the origin,
$m=3/5$, and $\eta^2=M_2^{-1}\min_{R>0} W_2^2(\mu,B_R)$, where $W_2^2$
is the least mean squared displacement over couplings. Then $0\le \eta<1$ and
\[
 D^2 M_2\ge \frac{m^3}{1-\eta^2}.
\]
The right side is the infimum at every fixed $\eta$. Equality is possible
only for a ball.
\end{theorem}
\begin{proof}
Let $Q(s)$ be the radius quantile of $\mu$ and $t=s^{1/3}$, with all
integrals in this proof over $0<s<1$ against $ds$. Then
\[
 M_2=\int Q^2,\qquad D=\int s/Q,\qquad W_2^2(\mu,B_R)=\int(Q-Rt)^2.
\]
Indeed Newton's formula for $2D$ uses the maximum of two independent
radii, distributed as $Q$ of the maximum of two independent uniform
variables, even at atoms. This maximum of uniforms has density $2s$.
Finite energy implies $Q>0$ almost everywhere.
Projecting onto radii decreases distances. Pairing equal quantiles
maximizes the product integral of the two radii since each pair of
upper level sets then has the largest possible intersection. Giving
the paired radii a common independent uniform direction realizes the
radial cost in space.

Put $B=\int tQ>0$. Since $\int t^2=m$, minimizing gives
$R=B/m$ and $1-\eta^2=B^2/(m M_2)$. The exact identity
\[
 D-\frac{m^2}{B}=\int\frac tQ\left(t-\frac mB Q\right)^2
\]
proves the inequality and its equality statement. At $M_2=m$ another
useful identity, with $W=W_2(\mu,B_1)$, is
\begin{equation}\label{eq:transport-cost}
 D-m=\int (Q-t)^2\left(\frac12+\frac tQ\right)\ge W^2/2 .
\end{equation}

For sharpness fix $a=\sqrt{1-\eta^2}\in(0,1)$ and impose $M_2=m$.
Take $Q=bt$ for $s<1-\tau$ and
$Q=\sqrt{m(1-b^2(1-\tau)^{5/3})/\tau}$ otherwise. For $b$ in
a closed interval inside $(0,1)$ containing $a$ in its interior and
$\tau$ sufficiently small this is nondecreasing. Uniformly there
$B\to bm$ and $D\to m/b$ as $\tau\downarrow0$. Continuity gives
$b=b_\tau$ with $B=am$ exactly, necessarily $b_\tau\to a$.
These profiles have the prescribed distance and approach the claimed
infimum. The escaping outer shell accounts for nonattainment.
\end{proof}

\subsubsection{A periodic test near the ball}

Once the second
moment is fixed, the transport cost controls the error made by
replacing the profile by the ball. We use this control to estimate
the first Fourier coefficient of a smeared periodic density.

\begin{figure}[!b]
\centering
\includegraphics[width=\linewidth]{output/figures/radial-test.png}
\caption{Two tests at $M_2=3/5$. Left, the vertical separation of
the radius quantiles $s^{1/3}$ and $3s/\sqrt5$ at $s=1/4$ illustrates
the displacement in~\eqref{eq:transport-cost}. Right, the density
$u(x)=1+0.1\cos(2x)$ and the dilation $u(x)^{-1/3}$ vary in opposite
directions. The curves are drawn from these formulas. The uniform
gain is proved in Theorem~\ref{thm:strict-allocation-floor}.}
\label{fig:radial}
\end{figure}

\begin{lemma}[Periodic density test]\label{lem:periodic-wave}
Under the hypotheses of Theorem~\ref{prop:transport-stability},
let $u$ be positive, continuous and $P$-periodic on the line. Denote
period averages by $\langle\cdot\rangle$ and averages over the radius
quantile $Q$ by $\mathbb E$. Put $\ell=u^{-1/3}$,
$q_n=2\pi n/P$ and $j(x)=\sin(x)/x$ with $j(0)=1$. Set
\[
 \varphi_x(q)=\mathbb E j(q\ell(x)Q),\qquad
 \widehat u_n=\langle u(x)e^{-iq_nx}\rangle,\qquad
 w_n=\langle u(x)e^{-iq_nx}\varphi_x(q_n)\rangle .
\]
Then
\begin{equation}\label{eq:periodic-wave}
 \frac{S(\mu)}{2\pi}\langle u^{4/3}\rangle
 \ge \frac{M_2}3\langle u\rangle\langle u^{1/3}\rangle
 +\sum_{n\ne0}\frac{|\widehat u_n|^2-|w_n|^2}{q_n^2}.
\end{equation}
\end{lemma}
\begin{proof}
First suppose the radii are bounded. Set $\lambda=1$ and test
$F_1$ on $u(x_1)$ restricted to cubes of side $NP$. By the shell
formula the pair deficit vanishes beyond $2\|Q\|_\infty\|\ell\|_\infty$
and is bounded by the Coulomb kernel. Thus replacing the inner
integration by the full periodic environment costs $O(N^2)$, from
the boundary layer alone. Dividing by volume and letting $N\to\infty$
leaves the mean over one period.

Fix first coordinates $x,y$ of the two centers, and let $R$ be the
length of the difference of two independent displacements with profile
$\mu$ scaled by $\ell(x),\ell(y)$ respectively. This difference is
radial. By Newton's theorem the transverse integral of the deficit at
longitudinal separation $s=y-x$ is
\[
 2\pi\mathbb E\int_{|s|}^\infty
       \left(1-\frac r{\max(r,R)}\right)dr
 =2\pi\mathbb E\frac{(R-|s|)_+^2}{2R}
 =2\pi g_{x,y}(s),
\]
with zero contribution at $R=0$. Here $g_{x,y}(s)=\mathbb E|s+Z|-|s|$,
where $Z$ is the first coordinate of the difference, uniform on
$[-R,R]$ conditional on $R$, with characteristic function
$\varphi_x\varphi_y$ before conditioning.

For fixed phases $x,y$, periodize this compactly supported continuous
function of $s$. Since $g_{x,y}''=2(\mathcal L(Z)-\delta_0)$ in
distributions, its periodization has Fourier coefficient
$2(1-\varphi_x(q_n)\varphi_y(q_n))/(Pq_n^2)$ for $n\ne0$.
The zero coefficient is $\mathbb E Z^2/P=M_2(\ell(x)^2+\ell(y)^2)/(3P)$
by continuity of the Fourier transform at zero. The series converges
absolutely and uniformly by the bound $4/(Pq_n^2)$. The limiting
energy difference per unit volume is
\[
 \frac\pi P\int_0^P\!\!\int_0^P u(x)u(y)
       \sum_{k\in\mathbb Z}g_{x,y}(y-x+kP)\,dy\,dx .
\]
Inserting the series and separating the $x,y$ integrals gives
$2\pi$ times the right side of~\eqref{eq:periodic-wave}.

For general radii replace $Q$ by $\min(Q,L)$. The shell deficit
increases in each radius, so each truncated test still bounds $S(\mu)$
from below. The moments converge and dominated convergence applies to
the series, whose terms are bounded by $2\|u\|_\infty^2/q_n^2$.
\end{proof}

\subsubsection{Combining the two tests}

\begin{theorem}[Strict floor for radial allocation]
\label{thm:strict-allocation-floor}
For every radial probability $\mu$ of finite self-energy $D$,
\[
 \frac{27}4 D^2 S(\mu) > (1.450801)^3 .
\]
In particular every coefficient supplied by Theorem~\ref{thm:smear}
exceeds $1.450801$, independently of the neutral channels.
\end{theorem}
\begin{proof}
If $M_2(\mu)=\infty$, truncating the radii and applying the constant-density
test gives $S(\mu)=\infty$. Otherwise normalize $M_2=m=3/5$.
Dilation by $R$ divides $D$ by $R$ and multiplies $S$ by $R^2$,
as seen by replacing $\lambda$ by $\lambda/R$ in the smearing.
The uniform test gives $S/(2\pi)\ge m/3=1/5$. If $W=W_2(\mu,B_1)\ge 0.005$,
then by~\eqref{eq:transport-cost}
\[
 \frac{27 D^2 S}{4C_0^3}\ge(D/m)^2\ge 1+0.005^2/m.
\]

Suppose $W<0.005$. Set $u=1+\varepsilon\cos\theta$,
$\theta=2x$, $\varepsilon=1/10$ and $I=\langle u^{4/3}\rangle$.
Use the quantiles $Q(s)$ and $t=s^{1/3}$ of the normalized profile
and $B_1$ respectively. For $n\ge1$ put
\[
 f_n(z)=z\,\mathbb E j(2nQz^{-1/3}),\qquad
 w_n=\langle f_n(u)\cos(n\theta)\rangle .
\]
Both signs of each frequency contribute equally in
Lemma~\ref{lem:periodic-wave}. Thus
\begin{equation}\label{eq:transport-lamella}
 \frac{I S}{2\pi}-\frac I5
 \ge \frac{\varepsilon^2}8-\frac{I-\langle u^{1/3}\rangle}5
       -\frac12\sum_{n\ge1}\frac{w_n^2}{n^2}.
\end{equation}

The input density has just one nonconstant harmonic. In the smeared
density only $w_1$ has a term linear in $\varepsilon$. We estimate
that term accurately at the ball and use a common quadratic bound
for all higher harmonics.

\emph{The first harmonic.}
Put $H=(4j-\cos)/3$ and $X=2nQz^{-1/3}$. Then
$f_n'(z)=\mathbb E H(X)$, $|H'|\le1$, $|H''|\le7/9$ by
$j(x)=\int_0^1\cos(rx)\,dr$. For $0<x\le2$,
\[
 -0.63\le\frac{4H'(x)}x
 =\frac43\sum_{k\ge0}(-1)^k
 \left(1-\frac4{2k+3}\right)\frac{x^{2k}}{(2k+1)!}\le-0.44 .
\]
The tail from $k=1$ alternates with decreasing magnitudes, so the first
two terms give a lower bound and the first term an upper bound. Hence
$|2H'(2t)+0.54t|\le 0.1t$. The ball average is
$\mathbb E H(2t)=\sin(2)/4-3\cos(2)/2\in(0.8515,0.8516)$
by integration against $3t^2\,dt$ and alternating Taylor bounds
through degrees $13$ and $12$, respectively.
Since $\mathbb E[t(Q-t)]=-W^2/2$, Taylor expansion at $2t$ gives
\[
 |f_1'(1)-\mathbb E H(2t)|
 \le 0.1\sqrt m\,W+(0.27+14/9)W^2<0.00044 .
\]
On $0.9\le z\le1.1$, differentiation under the integral is justified by
the second moment, and
\[
 |f_n''(z)|\le \frac{2n\sqrt m}{3z^{4/3}},\qquad
 |f_1'''(z)|\le
 \frac{8\sqrt m\,z^{-1/3}+(28/9)m z^{-2/3}}{9z^2}<1.2 .
\]
Here $\sqrt m<0.775$ and $0.9^{-1/3}<1.036$ suffice.
For $n=1$, the quadratic Taylor term integrates to zero against
$\cos\theta$. Using $\langle\cos^4\theta\rangle=3/8$ yields
$2|w_1|/\varepsilon\le 0.8516+0.00044+1.2\varepsilon^2/8<0.8536$.

\emph{The remaining harmonics.}
For $n\ge2$ integrate by parts and remove the constant derivative
by orthogonality. This gives
\[
 |w_n|=\frac\varepsilon n
 \left|\left\langle \sin\theta\sin(n\theta)
             (f_n'(u)-f_n'(1))\right\rangle\right|
 \le\frac{2\sqrt m\,\varepsilon^2}{3\pi(0.9)^{4/3}}<0.2\varepsilon^2
\]
since $\langle|\sin\theta\cos\theta|\rangle=1/\pi$.
Finally $I-\langle u^{1/3}\rangle=\varepsilon\langle\cos\theta\,u^{1/3}\rangle
\le\varepsilon^2/6+\varepsilon^4/32$, since the absolute third derivative
of $z^{1/3}$ on this interval is below $1/2$. Inserting these estimates
and $\sum_{n\ge2}n^{-2}=\pi^2/6-1<0.65$ in~\eqref{eq:transport-lamella} gives
\[
 \frac{IS}{2\pi}-\frac I5
 \ge\frac{\varepsilon^2}8
 \left(1-0.8536^2-\frac4{15}-
        \left(4(0.2)^2(0.65)+0.05\right)\varepsilon^2\right)>0.0000039.
\]
As $I\le1.1^{1/3}<1.04$ and $D\ge m$, the ratio $27 D^2 S/(4C_0^3)$
is at least $1+5(0.0000039)/1.04$ in both cases. Multiplying by
$C_0^3=243\pi/250$ and using $\pi>3.1415926$ proves the claim.
\end{proof}

\paragraph{The limitations of a single periodic test.}
For the ball alone one can try a much larger oscillation.
Take $u=1+.988\cos(1.376x)$ and denote the right side of
\eqref{eq:periodic-wave} divided by $\langle u^{4/3}\rangle$ by $R$.
The excess is $R-1/5$ and the corresponding test coefficient is
$C_{\rm test}=(27(3/5)^2\,2\pi R/4)^{1/3}$. Numerically we find
\[
% begin ball-wave
\text{excess}\simeq 0.00118795,\qquad C_{\rm test}\simeq 1.4536596.
% end ball-wave
\]
We used the ball transform $3(\sin z-z\cos z)/z^3$ at
$z=q_nu^{-1/3}$, with $8192$ equally spaced samples per period
and $128$ positive frequencies and their negatives. Halving both
counts leaves the displayed digits unchanged. The omitted terms
are nonpositive. This calculation gives no certified lower bound,
and extending it to nearby clouds would require control of the
higher harmonics where $u$ is small.

\section{Explicit allocation and the cost of a greedy choice}\label{app:examples}

The obstruction in Section~\ref{sec:floor} holds for every admissible
height. For a prescribed kernel, how much can one save by optimizing
the height itself? We begin with a concrete benchmark.

For the uniform ball we construct a feasible height from ten slope
bounds. Section~\ref{sec:greedy} gives a separate perturbation
argument that also applies to the exchange kernel.

\subsection{The ball kernel and its slopes}\label{sec:ball}

Take the uniform probability on the unit ball with no auxiliary
channels. Its radial law is $3r^2\,dr$ on $[0,1]$ and $D(\mu)=3/5$.
With $\Psi(a,b)=a^3b^3K(a,b)$ and $f(a)=a^3h(a)/2$,
\eqref{eq:alloc} and the cost become
\[
 \Psi(a,b)\le f(a)+f(b),\qquad A(h)=2\int_0^\infty f(a)a^{-5}\,da .
\]
Lewin, Lieb and Seiringer give this kernel for
$\mu=\nu=\mathcal B$ in~\cite[Section~5]{LLS22}. We derive the
polynomial pieces to track their derivatives. Write
\[
 \chi(b)=b^3-\tfrac32b^4+\tfrac12b^6,\qquad
 q(a)=1-\tfrac65a+\tfrac12a^3-\tfrac3{16}a^4+\tfrac1{160}a^6 .
\]
\begin{lemma}[Kernel of the ball]\label{lem:ballkernel}
$\Psi$ is symmetric, and for $0<b\le a$, with $u=a+b$, $v=ab$ and $w=u-v$,
\[
 \Psi(a,b)=
 \begin{cases}
 a^3\chi(b)+\frac3{10}ab^6,& b\le\frac a{1+a}\quad\hbox{\rm(region II)},\\[3pt]
 \frac1{160}\,w^4\big(v^2+4uv+30v-5u^2\big),& \frac a{1+a}\le b,\ w\ge0\quad\hbox{\rm(region III)},\\[3pt]
 0,& w\le0 .
 \end{cases}
\]
In particular $\Psi(a,a)=a^6q(a)$ for $a\le2$. The function $\Psi$ and its
derivatives $\Psi_a$, $\Psi_{aa}$, $\Psi_{ab}$ are continuous across
$b=a/(1+a)$ and across $w=0$.
\end{lemma}
\begin{proof}
Scaling the shell radii gives
\[
 \Psi(a,b)=9a^6b^6F(1/a,1/b),\qquad
 F(R,S)=\int_0^R\int_0^S X^2Y^2\delta(X,Y)\,dY\,dX.
\]
For $S\le R$
put $\sigma=R+S-1$ and $Q=30RS-6\sigma-5\sigma^2$. We claim
\[
 9F=
 \begin{cases}
 0,&\sigma\le0,\\
 R^3S^3-\tfrac32R^2S^3+\tfrac12S^3+\tfrac3{10}S^5,&R\ge S+1,\\
 \sigma^4 Q/160,&\text{otherwise}.
 \end{cases}
\]
Extend by symmetry. Differentiating once in each variable gives
$0$, $9RS^2(R-1)$ and $9RS\sigma^2/4$, respectively, precisely
$9R^2S^2\delta(R,S)$. The pieces match to second order. Indeed,
the last piece vanishes to fourth order at $\sigma=0$, and at
$R=S+1$ both adjoining pieces have value $9S^5/5+S^6$ and
$R$-derivative $3S^4+3S^5$. Differentiating these equalities along
the interface and using agreement of mixed derivatives gives the
remaining matches. The expression vanishes on both axes, proving
the claim by integration. For $b\le a$ use $R=1/b$, $S=1/a$ by
symmetry, so $\sigma=w/(ab)$ and $R\ge S+1$ means $b\le a/(1+a)$.
\end{proof}

Differentiating, with $p(b)=(1-b)(1-b-b^2)$ and
\[
 C(a,b)=(a+4)(a-1)^2b^3+2a(a-1)(a+4)b^2-a(7a^2+8a-10)b+4a^3,
\]
one finds
\begin{align}
 \Psi_{ab}&=\tfrac95b^2\big(5a^2p(b)+b^3\big)\ \hbox{(II)},&
 \Psi_{ab}&=\tfrac9{40}w^2C(a,b)\ \hbox{(III)},\label{eq:ballmixed}\\
 \Psi_{aaa}&=6\chi(b)\ \hbox{(II)},&
 \Psi_{aaa}&=\tfrac34(1-b)^2w\big[(b+5)w(3b-w)-6b^2\big]\ \hbox{(III)}.\label{eq:ballconvex}
\end{align}
For small scales we can meet the diagonal constraint with equality.
Beyond that range we increase the height fast enough to cover every
smaller partner.

\begin{lemma}[A height from the largest slope]\label{lem:slope}
Let $\Psi\ge0$ be symmetric and continuously differentiable on
$(0,\infty)^2$, with $\Psi_a(s,\cdot)$ locally absolutely continuous for every $s$, $a_0>0$, and
$\hat p$ a locally integrable function on $[a_0,\infty)$. Suppose
{\rm(i)} $\Psi_{ab}(a,b)\ge0$ for $0<b\le a\le a_0$, and
{\rm(ii)} $\Psi_a(s,b)\le\hat p(s)$ for $0<b\le s$ and $s\ge a_0$. Put
\[
 f(a)=\tfrac12\Psi(a,a)\ \ (a\le a_0),\qquad
 f(a)=\tfrac12\Psi(a_0,a_0)+\int_{a_0}^a\hat p(s)\,ds\ \ (a\ge a_0).
\]
Then $\Psi(a,b)\le f(a)+f(b)$ for all $a,b>0$.
\end{lemma}
\begin{proof}
By symmetry and (i), $f'(s)=\Psi_a(s,s)\ge\Psi_a(s,b)$ for
$b\le s<a_0$. Above $a_0$, (ii) gives $f'(s)\ge\Psi_a(s,b)$
for almost every $s\ge b$. Integrate first along the diagonal
and then at fixed $b$ to obtain, for $a\ge b$,
\[
 \Psi(a,b)\le\Psi(b,b)+f(a)-f(b)\le f(a)+f(b).
\]
\end{proof}

\subsection{A height from ten slope bounds}
For this profile the discretized optimization in~\cite[Table~1]{LLS22}
gave $1.6044$ numerically. We obtain the following bound by interpolation.

\begin{proposition}[The ball profile]\label{prop:ball}
$C_*\le1.6067$.
\end{proposition}
The proof in Appendix~\ref{app:ten-nodes} interpolates upper bounds
for the largest slope at ten nodes. Two estimates there are useful
also for the exact optimization. The mixed derivative is positive
for $0<b\le a\le8/9$ (Step~1), and $\Psi_a(a,b)\le3/20$ for
$1\le b\le a$ (Step~2).

\subsection{A local improvement of two greedy heights}\label{sec:greedy}

The ball kernel and the exchange kernel of Lewin, Lieb and Seiringer
admit the same local perturbation. Write $\Phi=\Psi$ on $E=[0,\infty)$
for the ball, extending by zero on the axes, or
$\Phi(a,b)=a^3b^3(1-a-b)$ on $E=[0,1]$ for exchange. Put
\[
 d(a)=\tfrac12\Phi(a,a)_+,\qquad
 g(a)=\max_{0\le b\le a}\{\Phi(a,b)-d(b)\}.
\]
The numerical evidence in~\cite[after (37), Remark~6 and Fig.~2]{LLS22}
suggests optimality of these heights. The following strict improvement
leaves the upper bounds obtained from $g$ valid.

\begin{proposition}[Strict suboptimality of the greedy height]\label{prop:greedy}
For each kernel the greedy height $g$ of~\cite[(36), (51)]{LLS22}
fails to minimize $4\pi\int_E f(a)a^{-5}\,da$ among continuous
$f\ge0$ satisfying $f(a)+f(b)\ge\Phi(a,b)$ on $E^2$.
\end{proposition}

The key is that near the first change of sign of $\Phi_{ab}$ on
the diagonal, the maximizing partner moves at one third the speed
in the opposite direction. We can lower $g$ on a whole interval
by raising it on a shorter one.

\begin{proof}
Taking $b=0,a$ gives $g\ge d$, so symmetry gives the pair constraints.
Writing $b=sa$, $0\le s\le1$, proves continuity. We have $g(a)\le a^6$
near zero. For the ball and $a\ge2$ a positive kernel requires
$b<a/(a-1)\le2$, so $g(a)\le8a^3$. Thus the cost is finite.

Let $M=\Phi_{ab}$. In both cases there is an interior point $r$ with
$M>0$ on $(0,r]^2$ except at $(r,r)$, where $M=0$ and $M_a<0$.
For exchange $M=3a^2b^2(3-4a-4b)$ and $r=3/8$. For the ball
take the unique root $r\in(8/9,1)$ of $P(x)=x^4+4x^3-8x^2-8x+10$.
Indeed $P(8/9)>0>P(.89)$ and $P'\le-8$ on $[0,1]$.
Step~1 of Proposition~\ref{prop:ball} extends to $a\le r$ since
$a/(1+a)<1/2$ and the chord from $C(a,0)>0$ to $C(a,a)=a^2P(a)$
is positive for $b<a$ in the concavity case. By~\eqref{eq:ballmixed},
$M(x,x)=\frac9{40}(2x-x^2)^2x^2P(x)$ near $r$, giving $M_a(r,r)<0$
by symmetry.

Put $H(a,b)=\Phi(a,b)-d(a)-d(b)$. The diagonal kernel is positive
on $(0,r]$, hence for $0\le b<r$,
\[
 H(r,b)=-\tfrac12\int_b^r\!\int_b^r M(x,y)\,dx\,dy<0.
\]
Near $(r,r)$ the kernel is smooth and
\[
 H_b(a,b)=(a-b)F(a,b),\qquad
 F(a,b)=\int_0^1 M(b+s(a-b),b)\,ds .
\]
At $(r,r)$, $F=0$ and $F_b=3F_a=\tfrac32 M_a<0$. The implicit
function theorem gives a zero $b=\beta(r+x)=r-x/3+O(x^2)$
for $a=r+x$. For small $x>0$ this is the unique maximizer over
$0\le b\le a$ of $H(a,b)$. Indeed on $[r-\eta,a]$ for sufficiently
small fixed $\eta>0$ and $0<x<\eta$, $F_b<0$, so $H$ increases
up to $\beta(a)$ and then decreases to $H(a,a)=0$. On $[0,r-\eta]$
the function $H(a,\cdot)$ remains strictly negative for small $x$
by compactness. In particular $g(a)>d(a)$.

For small $t>0$ the interval $R=[r+t,r+2t]$ has all its partners
$\beta(R)$ in the interior of $B=[r-5t/6,r-t/6]$. For $a\in R$
and $b\notin\operatorname{int} B$ the slack $g(a)+g(b)-\Phi(a,b)$
has a positive uniform lower bound for fixed $t$. For $b\le a$
this follows by uniqueness and compactness, and for $b\ge a$ the
slack is at least $\min_R(g-d)>0$.

Let $u$ equal one on $B$ and taper linearly to zero over length
$t/24$ outside each end. Let $v$ equal one on $R$ except for linear
tapers to zero of length $t/12$ inside each end. Extend both by zero.
Set $f=g+\varepsilon(u-v)$ with $2\varepsilon>0$ below the slack
bound. Only pairs meeting $R$ can lose height, and a partner in $B$
covers the entire loss. Thus all constraints hold, including those
with zero which give nonnegativity. Since $\int_E u=17t/24$ and
$\int_E v=11t/12$, while $a^{-5}=r^{-5}+O(t)$ on their supports,
the cost decreases strictly for small $t$.
\end{proof}

\subsection{How a reflection certifies optimality}\label{sec:reflection}

The two kernels admit the same construction. On small scales we
pay the diagonal cost. On large scales we pay the greedy height
and pair each scale with its maximizing partner. Between these
ranges we need a pairing that uses exactly the available mass on
both sides. In the coordinate $q=a^{-4}$ the cost measure
$dm=a^{-5}\,da$ becomes $|dq|/4$, so reflection does this exactly.

\begin{lemma}[Reflection and contact]\label{lem:reflection}
Let $E=(0,L)$, $0<L\le\infty$, $dm=a^{-5}\,da$. Let $\Phi$ be symmetric and
continuous on $E^2$. Fix $0<s<u<L$, with $\Phi$ continuously
differentiable near $[s,u]^2$. Set
\[
 2t^{-4}=s^{-4}+u^{-4},\qquad T(a)=(2t^{-4}-a^{-4})^{-1/4}\quad(s\le a\le u).
\]
Suppose a continuous height $f\ge0$ on $E$ has finite integral
against $m$ and satisfies $f(a)+f(b)\ge\Phi(a,b)$. Assume that
\begin{enumerate}
\item $2f(a)=\Phi(a,a)$ for $a\le s$,
\item $2f(t)=\Phi(t,t)$ and $f'(a)=\Phi_a(a,T(a))$ on $(s,u)$,
\item $f(a)+f(\beta(a))=\Phi(a,\beta(a))$ for $u<a<L$,
where $\beta:(u,L)\to(0,s)$ is continuously differentiable,
decreasing and satisfies $|\beta'(a)|\beta(a)^{-5}>a^{-5}$.
\end{enumerate}
Then $f$ minimizes $\int f\,dm$ among nonnegative measurable
heights satisfying the pair constraints pointwise. It is the
unique continuous minimizer.
\end{lemma}
\begin{proof}
The reflection is an involution and preserves the restriction
$m_0$ of $m$ to $[s,u]$. The derivative of
$f(a)+f(T(a))-\Phi(a,T(a))$ vanishes by symmetry and the second
hypothesis. At $t$ the difference is zero, so every reflected
pair is a contact.

Let $m_-$ and $m_+$ be the restrictions to $(0,s)$ and $(u,L)$.
At $b=\beta(a)$ the density of $\beta_\#m_+$ is
$a^{-5}/|\beta'(a)|<b^{-5}$. Outside the image it vanishes.
Define $\lambda$ by subtracting this density from that of $m_-$. With
$\mathrm{id}$ the identity map, put
\[
 \gamma=(\mathrm{id},T)_\#m_0
       +(\mathrm{id},\beta)_\#m_+
       +(\beta,\mathrm{id})_\#m_+
       +(\mathrm{id},\mathrm{id})_\#\lambda .
\]
Both marginals equal $m$. Every summand is carried by contacts.
Although the mass diverges near zero, $\Phi$ is nonnegative and
integrable on this coupling. Every competing height $h$ satisfies
\[
 2\int h\,dm=\iint(h(a)+h(b))\,d\gamma
 \ge\iint\Phi\,d\gamma=2\int f\,dm .
\]
For a continuous minimizer $h$, equality forces contact on the four
graphs by continuity and full support of their parameter measures.
The diagonal forces $h=f$ below $s$, and the high graph then gives
$h=f$ above $u$. For $x,y$ in the middle interval, contact and
the two constraints with partners interchanged give
\[
 \Phi(y,T(x))-\Phi(x,T(x))
 \le h(y)-h(x)\le
 \Phi(y,T(y))-\Phi(x,T(y)).
\]
Divide by $y-x$, reversing both inequalities when $y<x$, and let
$y\to x$. Thus $h'(x)=\Phi_a(x,T(x))=f'(x)$. Equality at $s$
fixes the integration constant.
\end{proof}

The lemma leaves two tasks for each kernel. We must find the
interval whose midpoint satisfies the matching equation, and
we must verify all pair inequalities away from the contact graphs.
The omitted finite endpoints have zero mass under the extension
of $m$ by zero. Continuity determines the height there.

\section{The exact exchange height}\label{sec:exact-exchange}

For the kernel $\Theta(a,b)=a^3b^3(1-a-b)$ we can go further and
solve the variational problem $J$ in equation (35) of Lewin, Lieb and
Seiringer~\cite{LLS22}, cited in Section~\ref{sec:greedy}. We use the same
$d,g$ as there, and write $r=3/8$ and $dm(a)=a^{-5}\,da$ on $(0,1]$.
In their continuous class the constraint at $(0,0)$ gives $f(0)\ge0$,
and finite cost forces $f(0)=0$. The pairs with zero then give $f\ge0$.
Thus $J$ is the infimum of $4\pi\int f\,dm$ over the admissible heights
of Section~\ref{sec:greedy}. The solution retains the greedy height
at large arguments and pairs the middle interval with itself by a
decreasing map preserving $m$.

The question here is the exact minimum within this construction.
For the exchange energy itself, Ye Li~\cite[(49)]{YeExchange}
obtains the upper bound $1.091840$ by a different method.

\begin{theorem}[Exact minimizer for the exchange problem]\label{thm:exact-exchange}
For $q\ge0$ put
\[
 U(q)=\frac{3(1+q+q^2)}{3+7q+7q^2+7q^3},\qquad
 B(q)=qU(q)\left(\frac{2}{1+q^4}\right)^{1/4}.
\]
There is a unique $p\in(0,1)$ with $B'(p)>0$ and $B(p)>r$ such that,
writing
\[
 s=pU(p),\qquad t=B(p),\qquad u=U(p),\qquad
 T(a)=(2t^{-4}-a^{-4})^{-1/4}\quad(s\le a\le u),
\]
we have
\begin{equation}\label{eq:exchange-match}
 d(s)+\int_s^t\Theta_a(x,T(x))\,dx=d(t).
\end{equation}
These parameters satisfy $0<s<r<t<u<1/2$. The unique continuous
minimizer is
\[
 f(a)=
 \begin{cases}
 d(a),&0\le a\le s,\\
 \displaystyle d(s)+\int_s^a\Theta_a(x,T(x))\,dx,&s\le a\le u,\\
 g(a),&u\le a\le1 .
 \end{cases}
\]
In particular $J=4\pi\int_0^1 f(a)a^{-5}\,da$ with the parameters
determined by the single scalar equation~\eqref{eq:exchange-match}.
\end{theorem}

\begin{proof}
\emph{The greedy partner.}
For $x,y\ge0$ with $x+y>0$ define
\[
 Q(x,y)=\frac{(x+y)(x^2+y^2)}{x^2+xy+y^2}
       =x+\frac{y^3}{x^2+xy+y^2}.
\]
This is the continuous extension of $(x^4-y^4)/(x^3-y^3)$, with
$Q(x,x)=4x/3$. It is symmetric and homogeneous of degree one, and
\[
 Q_x(x,y)=\frac{x^2(x^2+2xy+3y^2)}{(x^2+xy+y^2)^2}
         =1-\frac{y^3(2x+y)}{(x^2+xy+y^2)^2}.
\]
In particular $0<Q_x\le1$ for $x>0$, and likewise in the other variable.
For $0<b<1/2$ direct differentiation gives
\begin{equation}\label{eq:exchange-partner}
 \partial_b\big(\Theta(a,b)-d(b)\big)
 =b^2(a^3-b^3)\,[3-4b-3Q(a,b)] .
\end{equation}
At fixed $a>0$ the bracket strictly decreases with $b$. At $b=0$
it equals $3-3a$, and at $b=a$ it equals $3-8a$. For $a\le r$
the greedy maximum is therefore at $b=a$. For $r<a<1$ there is
a unique zero $b=\beta(a)$ in $(0,\min(a,1/2))$, since at $b=1/2$
the bracket is negative by $Q(a,1/2)\ge1/2$. This gives the maximum
on $[0,a]$, as $b\ge1/2$ with $b\le a$ gives $\Theta(a,b)\le0$.
At $a=1$ the maximum is zero at $\beta(1)=0$, and set $\beta(r)=r$.
Thus on $[r,1]$
\[
 g(a)=\Theta(a,\beta(a))-d(\beta(a)),\qquad
 a=U(q),\quad \beta(a)=qU(q),\quad 0\le q\le1 .
\]
Indeed substituting $b=qa$ into the vanishing bracket gives exactly
$a=3/(4q+3Q(1,q))=U(q)$. The denominator strictly increases,
so $U$ decreases from $1$ to $r$. Implicit differentiation gives
$\beta'=-3Q_x/(4+3Q_y)<0$ at $(a,\beta(a))$ on $(r,1)$.

\emph{The matching equation.}
Differentiating $B$ gives
\[
 B'(q)=\frac{3\big(2/(1+q^4)\big)^{1/4}}
                {(1+q^4)(3+7q+7q^2+7q^3)^2}
 \big(3+6q+9q^2-4q^5-8q^6-21q^7-14q^8-7q^9\big).
\]
The polynomial divided by $q^2$ decreases strictly from infinity to
minus infinity on $(0,\infty)$ and is negative at $1$. Thus $B$ has a
unique maximum at $q_*\in(0,1)$, with $B(q_*)>B(1)=r$.
There is a unique $q_0\in(0,q_*)$ with $B(q_0)=r$.
We have $q_0>2/3$ since
\[
 B(2/3)^4=\frac{162}{97}\left(\frac{114}{347}\right)^4
 <\left(\frac38\right)^4
\]
and $B\ge r$ on $[q_0,1]$. In particular for $p\in[q_0,q_*]$ we have
$u\le U(2/3)=171/347<1/2$ and $s=\beta(u)<r$. The identity
$2t^{-4}=s^{-4}+u^{-4}$ gives $s<t<u$. The map $T$ decreases from
$u$ to $s$, is its own inverse and fixes $t$. Differentiation gives
\[
 T'(a)=-\big(T(a)/a\big)^5,\qquad
 \partial_t T(a)=2\big(T(a)/t\big)^5 .
\]
In particular $a+T(a)$ decreases up to $t$ and increases thereafter,
so $a+T(a)\ge2t$.

For these trial parameters write
\[
 D_t(a)=d(s)+\int_s^a\Theta_a(x,T(x))\,dx-d(a)
 \qquad(s\le a\le u).
\]
By symmetry and~\eqref{eq:exchange-partner},
\[
 D_t'(a)=a^2\big(T(a)^3-a^3\big)
           [3-4a-3Q(T(a),a)] .
\]
Writing $q=a/T(a)$, the bracket equals $3(1-T(a)/U(q))$.
Since $t=T(a)q(2/(1+q^4))^{1/4}$, its sign is that of $B(q)-t$.
As $a$ increases from $s$ through $t$ to $u$, $q$ increases strictly
from $p$ through $1$ to $1/p$. Thus for $p=q_0$ one has $D_t'>0$
on $(s,t)$, whereas for $p=q_*$ one has $D_t'<0$ there. Since
$D_t(s)=0$, continuity gives an interior zero of $D_t(t)$ as $p$
varies. On the open increasing branch $q_0<p<q_*$ we may use $t$
as parameter. Differentiating $D_t(t)$ gives
\[
 \frac{d}{dt}D_t(t)=
 2\int_s^t \Theta_{ab}(x,T(x))\big(T(x)/t\big)^5\,dx<0 .
\]
The lower endpoint term vanishes by $D_t'(s)=0$, and the upper one
by $D_t'(t)=0$. The sign follows from
$\Theta_{ab}(x,y)=3x^2y^2(3-4x-4y)$ and $x+T(x)\ge2t>3/4$.
This proves uniqueness in~\eqref{eq:exchange-match}.

\emph{Diagonal bound and matching at the endpoints.}
Fix the root just found. On $(s,t)$ the sign of $D_t'$ changes
once from positive to negative, since $B$ first rises from $B(p)=t$
and then falls to $B(1)=r<t$. Thus $D_t\ge0$ there by the zero values
at both ends. On $(t,u)$ both $T(a)-a$ and $B(q)-t$ are negative,
so $D_t'>0$. Hence the middle formula for $f$ dominates $d$.
Using this formula at both arguments, the derivative of
$f(a)+f(T(a))-\Theta(a,T(a))$ vanishes by the chain rule, symmetry
and $T(T(a))=a$. Its value at $t$ is zero by~\eqref{eq:exchange-match}.
Consequently
\begin{equation}\label{eq:exchange-contact}
 f(a)+f(T(a))=\Theta(a,T(a))\qquad(s\le a\le u).
\end{equation}
In particular $f(u)=\Theta(u,s)-d(s)=g(u)$. The height is continuous,
dominates $d$ throughout, and has finite cost since it equals $d$
near zero.

\emph{All pair constraints.}
By symmetry let $0\le b\le a\le1$. If $a\ge u$, the constraint
follows from $f(a)=g(a)$ and $f(b)\ge d(b)$. If $a\le s$ it
follows from $g(a)=d(a)$. For $s\le a\le u$ and $b\le s$,
the bracket in~\eqref{eq:exchange-partner} is nonnegative, since it
decreases in both variables and vanishes at $(u,s)$. Thus
$\Theta(a,b)-d(b)\le\Theta(a,s)-d(s)$, reducing to $b=s$.

It remains to consider $s\le b\le a\le u$. Fix $b$ and set
$S(a)=f(a)+f(b)-\Theta(a,b)$. If $a\ge T(b)$ then $T(a)\le b$
and
\[
 S'(a)=\Theta_a(a,T(a))-\Theta_a(a,b)\ge0,
\]
since $\Theta_{ab}(a,y)<0$ for $y\ge T(a)$ by $a+T(a)\ge2t$.
This derivative argument applies on the whole interval $[T(b),u]$
even if $T(b)<b$. Equation~\eqref{eq:exchange-contact} gives
$S(T(b))=0$.

If $b<T(b)$, consider also $a\in[b,T(b)]$. The endpoints have
nonnegative slack by $f\ge d$ and~\eqref{eq:exchange-contact}.
At an interior minimum the derivative must vanish, and
\[
 S'(a)=a^2\big(T(a)^3-b^3\big)[3-4a-3Q(T(a),b)] .
\]
Here $T(a)>b$. If $a\ge t$, the derivative of the bracket is
$-4+3Q_x(T(a),b)(T(a)/a)^5\le-1$, so a stationary point there
is a strict local maximum. If $a<t$, the vanishing bracket implies
\[
 Q(a,b)\le\min\{Q(a,a),Q(T(a),b)\}
 =\min\{4a/3,1-4a/3\}\le1/2 .
\]
In this case diagonal payments suffice. Indeed the mean of $x$ on
$[b,a]$ with weight $x^2$ equals $3Q(a,b)/4$, so
\[
 2[d(a)+d(b)-\Theta(a,b)]
 =\int_b^a\!\!\int_b^a\Theta_{ab}(x,y)\,dx\,dy
 =3\left(\int_b^a x^2\,dx\right)^2(3-6Q(a,b))\ge0.
\]
This excludes a negative minimum and proves admissibility.

\emph{Optimality.}
The low diagonal and the reflected pairs are contacts. On $(u,1)$
the greedy partner $\beta$ decreases onto $(0,s)$ and gives
contact since $f(\beta(a))=d(\beta(a))$. For $a=U(q)$, $0<q<p$,
\[
 a^{-4}+\beta(a)^{-4}=2B(q)^{-4}.
\]
The right side has positive derivative in $a$ since $U'<0$ and
$B'>0$ there. Thus $|\beta'|\beta^{-5}>a^{-5}$.
Lemma~\ref{lem:reflection} gives optimality and uniqueness.
\end{proof}

\begin{corollary}[Uniqueness of the exchange coupling]
\label{cor:exchange-coupling}
Among positive Borel measures $\nu$ on $(0,1]^2$ with both marginals
bounded by $m$, the coupling $\gamma$ of Lemma~\ref{lem:reflection}
for the exchange parameters uniquely maximizes
$\iint\Theta\,d\nu$, with value $J/(2\pi)$. No symmetry constraint
is needed. No coupling induced by a single measurable map attains
this value.
\end{corollary}
\begin{proof}
Write $\nu_1,\nu_2$ for the marginals. The integral is absolutely
convergent since $|\Theta(a,b)|\le(a^6+b^6)/2$ and $\int a^6\,dm<\infty$.
The gap to the value attained by $\gamma$ is
\[
 2\int f\,dm-\iint\Theta\,d\nu
 =\sum_{i=1}^2\int f\,d(m-\nu_i)
  +\iint\big(f(a)+f(b)-\Theta(a,b)\big)\,d\nu .
\]
Here the differences of measures are defined by their densities
relative to $m$. All terms on the right are nonnegative. Moreover
$f>0$ on $(0,1)$, by the diagonal bound below $1/2$ and by
testing the greedy maximum with a sufficiently small positive
partner for $1/2\le a<1$. Thus equality requires both marginals
to equal $m$ and the slack to vanish $\nu$-almost everywhere.
Lines with either coordinate in $\{s,t,u,1\}$ have zero measure
under every competitor. The endpoint $0$ lies outside the domain
and would also have zero marginal mass under extension by zero.

To identify the remaining contacts, order the coordinates as
$0<b\le a<1$ using symmetry of the slack. For $a>u$, contact
requires $b=\beta(a)$ by uniqueness of the greedy maximizer.
For $a<s$ it requires $b=a$ by the same argument. For
$b<s<a<u$, the derivative in~\eqref{eq:exchange-partner} is
strictly positive up to $s$, so the slack exceeds its value at $b=s$.

Suppose $s<b\le a<u$. In the preceding proof $S'(a)>0$ for
$a>T(b)$ by strict negativity of $\Theta_{ab}(a,y)$ between
$T(a)$ and $b$. Thus no contact occurs there. For $a=b<T(b)$,
the slack is $2D_t(b)>0$ by the strict increase and then strict
decrease of $D_t$ between its zeros at $s,t$. For $b<a<T(b)$,
a contact would be an interior minimum of $S$. A stationary point
with $a\ge t$ is a strict local maximum as proved above. If $a<t$,
then $b<a<T(a)$ and stationarity gives
\[
 Q(a,b)<\min\{Q(a,a),Q(T(a),b)\}
 =\min\{4a/3,1-4a/3\}\le1/2 .
\]
The square integral for the diagonal payments is now strictly
positive, precluding contact. This leaves only $a=T(b)$ in the
middle interval, up to the discarded lines.

Consequently the first marginal on $(s,u)$ forces the graph of
$T$ with weight $m_0$. The first and second marginals on $(u,1)$
separately force the graph of $\beta$ and its transpose, each
parametrized by $m_+$. The remaining measure lies on the low
diagonal and must have marginal $\lambda$. This gives exactly
$\gamma$. Finally both $\beta_\#m_+$ and $\lambda$ have strictly
positive densities relative to $m_-$ on $(0,s)$. A map inducing
$\gamma$ would therefore have to equal both $\beta^{-1}(a)$
and $a$ for $m_-$-almost every $a$ there, which is impossible.
\end{proof}

\section{The exact height for the uniform ball}\label{sec:exact-ball}

Return to $\Psi$ of Lemma~\ref{lem:ballkernel}, $d,g$ of
Section~\ref{sec:greedy}, and $r\in(8/9,.89)$ of
Proposition~\ref{prop:greedy} for this kernel. Write
$dm(a)=a^{-5}\,da$ on $(0,\infty)$ and $\tau=(\sqrt5-1)/2$.
The same reflection in the variable $a^{-4}$ as for exchange gives
the exact solution. For the ball the greedy partners tend to $\tau$
at infinity, so the low diagonal carries the full marginal below
$\tau$. The proof uses finite rational polynomial inequalities,
specified below and replayed in \path{certificate/bisector.py}.

\begin{theorem}[Fixed uniform ball, exact computer-assisted result]
\label{thm:exact-ball}
For $a>r$ the equation $\Psi_b(a,b)=d'(b)$ has a unique solution
$b=\beta(a)$ in $(\tau,r)$. Put $\beta(r)=r$ and
\[
 B(a)=\left(\frac{2}{a^{-4}+\beta(a)^{-4}}\right)^{1/4}.
\]
There is a unique $u>r$ with $B'(u)<0$ and $t=B(u)>r$ such that,
putting $s=\beta(u)$ and $T(x)=(2t^{-4}-x^{-4})^{-1/4}$ on $[s,u]$,
\begin{equation}\label{eq:ball-match}
 d(s)+\int_s^t\Psi_a(x,T(x))\,dx=d(t).
\end{equation}
We have $.765<s<r<t<.92$ and $1.06<u<1.31$.
The unique continuous minimizer for the ball is
\[
 f(a)=
 \begin{cases}
 d(a),&0\le a\le s,\\
 \displaystyle d(s)+\int_s^a\Psi_a(x,T(x))\,dx,&s\le a\le u,\\
 g(a),&u\le a<\infty .
 \end{cases}
\]
The minimum cost in the notation of~\cite{LLS22} is
$I(\mathcal B,\mathcal B)=4\pi\int f\,dm=2\pi A(h)$. The same height attains
the minimum of $A(h)$ under the pointwise constraints~\eqref{eq:alloc}
with no auxiliary channels
via $h(a)=2f(a)/a^3$ for $a>0$.
\end{theorem}

\begin{proof}
We first show that each large scale has a unique greedy partner.
The resulting curve determines the possible reflections. We then
find the match and check the remaining pair constraints. The
polynomial signs used below are exact Bernstein coefficient tests
on the displayed rectangles, as detailed in
Appendix~\ref{app:arithmetic}.

\emph{A single change of sign at fixed smaller argument.}
Write $M=\Psi_{ab}$ and
$D(a,b)=\Psi_b(a,b)-d'(b)=\int_b^a M(x,b)\,dx$ for $0<b\le1$,
$a\ge b$. In region III with $b<1$ put $z=a(1-b)/b$, so
$1-b\le z\le1$. By equation~\eqref{eq:ballmixed}
the sign of $M$ is that of
\[
 W(z,b)=\frac{1-b}{b^2}C(a,b)
 =zb(b+4)(z^2-2z)-z(7b^2+8b-10)+4b(1-b).
\]
The coefficient checks give $W>0$ on $[.38,1]\times[0,.62]$,
and $W_z(1-b,b),W_z(1,b)<0$ for $.618\le b\le1$.
Since $W_z$ is convex in $z$, it is negative between the two
endpoints on this latter range. In region II the sign of $M$ is
that of $5a^2(1-2b+b^3)+b^3$. Thus for $b\le\tau$ we have $M>0$,
using $.618<\tau<.62$. For $\tau<b<r$, $M(b,b)>0$ and the two
successive sign tests decrease strictly in $a$, with matching signs
at the interface and eventual negativity. Consequently $D(a,b)$
first increases from zero, then decreases to minus infinity, with
$M<0$ at its sole zero in $a>b$. For $r\le b<1$, $M(b,b)\le0$
and $M(a,b)<0$ for $a>b$. At $b=1$ the same conclusion for $a>1$
follows from $C(a,1)=4-5a$. This also proves $g=d$ up to $r$,
since $M$ is positive in the interior of $(0,r)^2$.

\emph{The greedy partner and its range.}
Use the polynomial of region III extended algebraically to define
\[
 R(a,b)=\frac{\Psi_b(a,b)-\Psi_b(b,b)}{a-b},
 \qquad H(a,b)=a^5R_a-b^5R_b .
\]
The numerator vanishes on the diagonal, so $R$ is a polynomial.
In region II use $z=1/a$ and write $D(a,b)=3a^3b^2 V(z,b)$, where
\[
 V(z,b)=1-2b+b^3+\tfrac35 b^3 z^2
 -\tfrac1{80} b^3(2-b)^3(10+b-6b^2-b^3)z^3 .
\]
The coefficient tests are
\begin{align*}
 R_b&<0 &&\text{on }[8/9,2]\times[.618,.89],\\
 V_b&<0,\qquad V_z/z+z^2b^5V_b>0
 &&\text{on }[0,.62]\times[.618,2/3].
\end{align*}
The quotient $V_z/z$ is polynomial. For $r<a\le2$, $D(a,b)$
has opposite signs at $\tau$ and $r$. In region II on this range
of $b$ one has $b\le a/(1+a)\le2/3$ and
$1/a\le(1-b)/b\le\tau$. Hence each region has at most one zero,
with sign changing only from positive to negative as $b$ increases.
Continuity gives exactly one overall. At $a=2$,
$V(1/2,2/3)<0$. For $a>2$, negativity for $2/3\le b\le r$
persists by the preceding fixed-$b$ analysis, and $[\tau,2/3]$
lies wholly in region II. Thus $\beta$ exists for all $a>r$.
At its graph $D_b<0$ and $D_a=M<0$, so $\beta'=-D_a/D_b<0$
also through the interface, where the second derivatives match.
The limit at $r$ is $r$ by strict positivity of $D(r,b)$ for
$0<b<r$. At infinity $V(0,b)=1-2b+b^3$ gives limit $\tau$.

This root uniquely maximizes $\Psi(a,b)-d(b)$ for $0\le b\le\min(a,1)$.
For $1\le b\le a$, Step~2 of Proposition~\ref{prop:ball}
gives $\Psi_a(x,b)\le3/20$ for $x\ge b$ and $d'(x)\le3/20$
for $x\ge1$ (including $d=0$ beyond $2$). Hence
\[
 \Psi(a,b)-d(b)\le d(b)+\tfrac3{20}(a-b)
 \le d(1)+\tfrac3{20}(a-1)=\Psi(a,1)-d(1).
\]
This proves $g(a)=\Psi(a,\beta(a))-d(\beta(a))$ for $a\ge r$.

\emph{The turning point of $B$.}
The sign of $B'(a)$ is the sign of $a^{-5}+\beta^{-5}\beta'$.
On the root in region III this is the sign of $H(a,\beta(a))$
by $R_b<0$. In region II it is negative, since
$\beta'=z^2 V_z/V_b$ and $V_z/z+z^2b^5V_b>0$.
The following brackets $(l,h)$ for $\beta(a)$ follow by testing
$D(a,l)>0>D(a,h)$ directly.
\[
\begin{array}{c|cccccccc}
 a&1.06&1.07&1.1&1.3&1.31&1.6&1.8&2\\ \hline
 l&.835&.832&.82&.765&.765&.70&.68&.66\\
 h&.836&.833&.825&.77&.768&.71&.69&2/3
\end{array}
\]
On $[8/9,1.1]\times[.82,.89]$ the coefficients give
$H_a<0<H_b$. This covers the graph up to $1.1$, entirely in
region III. Thus $H(a,\beta(a))$ decreases strictly there.
At $a=1.06$ and $1.07$ the coefficients on their respective
brackets give $H>0$ and $H<0$. Finally $H<0$ on each rectangle
\[
\begin{array}{ll}
 [1.1,1.31]\times[.76,.825],&[1.3,1.6]\times[.7,.77],\\
 {}[1.6,1.8]\times[.68,.71],&[1.8,2]\times[.66,.69].
\end{array}
\]
These cover the rest of the graph through $2$ by monotonicity of
$\beta$. Therefore $B$ rises from $r$ to one maximum at
$a_*\in(1.06,1.07)$ and then decreases strictly. We have
$B(a_*)<.92$ and $B(1.31)<r$, since
\[
 1.07^{-4}+.836^{-4}>2(.92)^{-4},\qquad
 1.31^{-4}+.768^{-4}>2(8/9)^{-4}.
\]
Let $u_0\in(a_*,1.31)$ denote the unique point with $B(u_0)=r$.

\emph{Sign of the mixed derivative along a reflection.}
For any $u\in[a_*,u_0]$ define $s,t,T$ as in the theorem.
The brackets imply $s>.765$. The whole square $[s,u]^2$ lies in
region III, since $1.31/(1+1.31)<.765$ and $1.31<2$.
As in Lemma~\ref{lem:reflection}, $T$ is a decreasing
involution with fixed point $t$, and $T'(x)=-(T(x)/x)^5$.
On $[.76,1.31]\times[.76,.92]$ the coefficient tests give
\[
 M_a<0,\qquad M_b<0,\qquad
 \frac{a^5 M_a-b^5 M_b}{a-b}<0 ,
\]
using the polynomial extension of the last quotient by symmetry.
On $[.92,1.31]^2$ they give $M<0$. For $a>t$,
the derivative of $M(a,T(a))$ is
$(a^5 M_a-T(a)^5M_b)/a^5<0$. Thus by reflection
$M(a,T(a))\le M(t,t)\le0$, strictly negative except possibly
at $a=t=r$. Moreover $M(a,y)<0$ for $T(a)<y\le u$,
by the derivative signs and symmetry while at least one argument
is at most $.92$, and the square test thereafter.

\emph{Existence and uniqueness of the match.}
For the trial parameters put
\[
 E_t(a)=d(s)+\int_s^a\Psi_a(x,T(x))\,dx-d(a).
\]
For $s<a<r$ we have $E_t'(a)=D(T(a),a)$. By the fixed-$b$
analysis this is positive exactly when $T(a)<\beta^{-1}(a)$,
or equivalently $t<B(\beta^{-1}(a))$, with reversed signs for
the opposite inequalities. As $a$ increases from $s$ to $r$,
$\beta^{-1}(a)$ decreases from $u$ to $r$. For $r\le a<t$,
$E_t'(a)<0$ by the same fixed-$b$ analysis. Thus $E_t(t)>0$
at $u=u_0$ and $E_t(t)<0$ at $u=a_*$. For interior trial
parameters $B'(u)<0$, so we can differentiate with respect to $t$.
The endpoint terms vanish since $E_t'(s)=E_t'(t)=0$, giving
\[
 \frac{d}{dt}E_t(t)=2\int_s^t M(x,T(x))(T(x)/t)^5\,dx<0 .
\]
Continuity and strict monotonicity prove the claimed unique match.
At this match $E_t'$ changes sign once from positive to negative
between $s$ and $t$, by the unique maximum of $B$. For $a>t$,
$E_t'(a)=-\int_{T(a)}^a M(a,y)\,dy>0$. Hence $E_t>0$ on
$(s,t)\cup(t,u]$. Differentiation as for exchange gives
$f(a)+f(T(a))=\Psi(a,T(a))$ throughout the middle interval,
since equality holds at $t$. At $u$ this matches $g(u)$.
The resulting height is continuous, dominates $d$, and has finite
cost by the estimates of Section~\ref{sec:greedy}.

\emph{All pair constraints.}
Order the arguments as $b\le a$. For $a\le s$ or $a\ge u$ the
greedy formula suffices. For $s<a<u$ and $b<s$, $D(a,b)>0$
for $0<b\le s$ by the partner analysis, so it suffices to check
$b=s$. Fix $b\in[s,u]$ and let $S(a)=f(a)+f(b)-\Psi(a,b)$ on
$[s,u]$. We have $S(T(b))=0$ and $S'(a)>0$ for $a>T(b)$
since $M(a,y)<0$ for $T(a)<y\le b$. If $b<T(b)$, on $[b,T(b)]$
the endpoints have nonnegative slack. At any interior minimum
\[
 0=S'(a)=(T(a)-b)F(a),\qquad
 F(a)=\int_0^1 M(a,b+v(T(a)-b))\,dv .
\]
If $a<t$, the integrand strictly decreases in $v$ since $a<.92$.
The average of $M(a,y)$ on $[b,a]$ is therefore strictly positive
as $b<a<T(a)$. Decreasing the first argument also increases $M$
on $[b,a]^2$. Thus
\[
 2[d(a)+d(b)-\Psi(a,b)]=\int_b^a\!\!\int_b^a M(x,y)\,dx\,dy>0 .
\]
If $a\ge t$, use consecutive cuts $8/9,.92,.95,1,1.1,1.31$.
For each adjacent pair $l,h$, let $P$ be the largest coefficient
of $M_a$ and $Q$ the smallest coefficient of $M_b$ on
$[l,h]\times[.765,.92]$. The rational tests give
$2P<\min(1,(.92/l)^5)Q$ on each rectangle. For $a\in[l,h]$
the second argument in $F$ lies between $b$ and $T(a)\le t<.92$.
Hence
\[
 F'(a)\le P-\tfrac12\min(1,(.92/l)^5)Q<0 ,
\]
by $T'(a)=-(T(a)/a)^5$ and $\int_0^1v\,dv=1/2$.
At a zero of $F$ this makes $S''(a)<0$, excluding a minimum.
This proves admissibility and rules out any additional interior
contacts off the diagonal and reflection.

\emph{Sharpness and uniqueness.}
The diagonal, reflection and greedy graph give the three contacts
of Lemma~\ref{lem:reflection}. On $(u,\infty)$ we have
$a^{-5}+\beta^{-5}\beta'<0$ since $B'<0$. This proves the
derivative condition, so the lemma gives optimality among measurable
heights and uniqueness among continuous ones. Here the greedy
partners cover only $(\tau,s)$, leaving the entire marginal below
$\tau$ on the diagonal.

The coupling is also the unique maximizer among measures with
both marginals bounded by $m$. Indeed $f>0$ on $(0,\infty)$
by the positive diagonal below $2$ and the greedy formula above
it (test a sufficiently small positive partner). Thus optimality
forces full marginals and contact almost everywhere as in
Corollary~\ref{cor:exchange-coupling}. The strict signs above and
$E_t>0$ away from $s,t$ leave just the four graphs up to null
endpoint lines. Their weights are forced by the marginals.
\end{proof}

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Size of the gain.}
For comparison, the following are numerical evaluations of
Theorems~\ref{thm:exact-exchange} and~\ref{thm:exact-ball}.
The costs use the normalization of each theorem.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Kernel and cost & $s$ & $t$ & $u$ & Minimum & Greedy\\
\midrule
% begin heights
Exchange ($J$) & 0.347035 & 0.382619 & 0.450065 & 0.28864996 & 0.28865285 \\
Ball ($A$) & 0.811932 & 0.911834 & 1.139991 & 0.27045572 & 0.27045741 \\
% end heights
\bottomrule
\end{tabular}
\end{center}
We solved the two matching equations by bracketing the upper
endpoint $u$. On $[s,u]$, invariance of $dm$ under $T$ lets us
integrate half the contact value $\Phi(a,T(a))$ in place of $f(a)$,
where $\Phi$ is the relevant kernel. On the greedy tail we used
$1/a$ as integration variable. The relative savings are about
$10^{-5}$ and $6.3\cdot10^{-6}$, respectively. What changes in
both cases is the pairing on an entire interval.
\end{minipage}

\part{Screening and the geometry of cells}
\section{Screening and charge levels}\label{sec:screen}

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Notation in Part II & Meaning\\
\midrule
$c,\ d\nu=c^3dx$ & Length conversion and volume with $\nu(B(y,r))=r^3$\\
$Q(y,r),\ r_t(y)$ & Mass of an observation ball and radius enclosing charge $t$\\
$B(t),\ J$ & Scalar energy at charge $t$ and averaging deficit\\
$M(t),\ W(t)$ & Linear expression in $B$ and its integration weight\\
$\phi_i,\ p_*$ & Residual potential of site $i$ and maximum over sites\\
$L_i,\ \mathcal L_i$ & Gradient cost and full overlap cost outside the cell of $i$\\
$s_i,\ w_i=1/s_i$ & Local length and energy units in the cell estimates\\
\bottomrule
\end{tabular}
\end{center}

The allocation estimate discarded the difference between the
point and cloud interactions. Screening estimates the cost of nearby
particles by centering balls at observation points. At each center,
grow a ball until its expected particle count reaches a prescribed
charge. Two effects can now improve the ion-sphere estimate. The
radius may vary appreciably with the center, or the ball may contain
several particles at once.

\begin{theorem}[Screening bound]\label{thm:angular-screen}
For the laws in~\eqref{eq:constant},
\[
 C_*\le (4\pi/3)^{1/3}\big(9/10-2.52\cdot10^{-8}\big).
\]
\end{theorem}

We first use P\'alsson's screening identity to put both effects
in the same inequality. The main difficulty is that averaging over
charges introduces a variance with the wrong sign. We compare the
derivative of the field at each charge with an average over higher
charges. Lemma~\ref{lem:riccati} then leaves a positive multiple of
the squared gradient of the inverse radius at any one charge
sufficiently close to one.

Section~\ref{sec:packing} completes the proof. If the gradient
and overlap terms were both small, balls at the chosen charge
would rarely contain more than one particle, in a weighted sense.
A packing inequality limits the contribution of well separated sites.
An angular test directed towards a nearest neighbor forces enough
overlap at the remaining sites to give a contradiction.

\subsection{The screening identity}\label{sec:screen-identity}

Use P\'alsson's coordinates~\cite{Palsson}, with
$c=(3/(4\pi))^{1/3}$, $x_{\rm phys}=cx$, $d\nu=c^3\,dx$ and
$\rho(x)=\rho_{\rm phys}(cx)$. Then $\nu(B(y,r))=r^3$.
The density integral $I=\int\rho^{4/3}d\nu$ is unchanged, while
the Hartree energy $D$ and expected pair energy $V$ are $c$ times
their physical values. We work first with a strictly positive
Schwartz density and finite $V$. All finite decimals in the
estimates denote exact rationals.

Write $Q(y,r)=\int_{B(y,r)}\rho\,d\nu$. At charge $0<t<1$
we use the following notation, with gradients in the center $y$.
\[
\begin{array}{ll}
 Q(y,r_t(y))=t,\quad q_t=1/r_t
    &\text{radius and inverse radius},\\
 \bar\rho_t,\quad S_t=\bar\rho_t(1-|\nabla r_t|^2)
    &\text{surface mean of }\rho\text{ at }r_t\text{ and its correction},\\
 A_t=\int q_t^4\,d\nu,\quad E_t=\int|\nabla q_t|^2\,d\nu
    &\text{fourth moment and gradient energy}.
\end{array}
\]
To compare different charges, define the scalar energy $B$ and the
averaging deficit $J$ by
\begin{align*}
 B(t)&=\tfrac49\int_0^\infty \frac{dr}{r^5}
  \int[Q(y,r)^2-(Q(y,r)-t)_+^2]\,d\nu(y),\\
 J&=\tfrac38\int_0^1(t^{-4/3}-1)(It^{2/3}-B(t))\,dt .
\end{align*}

The charge distribution has cumulative function
$F(t)=(3t^{1/3}-t)/2$ on $[0,1]$ and $F(t)=1$ for $t>1$.
Write $\bar F=1-F$. For a configuration of distinct sites $x_i$ set
\[
 s_i(y)=Q(y,|x_i-y|),\qquad \phi_i(y)=\bar F(s_i(y))/|x_i-y|.
\]
At $y$ off the sites let $i(y)$ maximize the residual potential
$\phi_i(y)$, breaking ties by lowest index. Call this site the owner.
We retain only the following part of the overlap energy,
\[
 L=\tfrac16\int\sum_{i\ne i(y)}|\nabla\phi_i(y)|^2\,d\nu(y).
\]

\begin{proposition}[Screening estimates of P\'alsson]\label{prop:screen-inputs}
The radii $r_t$ are smooth with $|\nabla r_t|<1$. There is an
$L^2(d\nu)$ vector field $Z(t)$ with $Z'(t)=(2/3)\nabla q_t$ such
that its variance $\mathcal V$ under the charge distribution $dF$
satisfies
\begin{equation}\label{eq:screen-start}
 D-V\le 0.9I-J+\tfrac38\mathcal V-\mathbb E L .
\end{equation}
For $0<t<1$ the scalar energy satisfies
\begin{equation}\label{eq:level-moments}
\begin{gathered}
 \int r_t^2\bar\rho_t S_t\,d\nu\le B(t)\le It^{2/3},\qquad
 B'=\tfrac23\int q_t S_t\,d\nu,\quad B''=-\tfrac29 A_t,\\
 B'''=\tfrac8{27}\int q_t^7/\bar\rho_t\,d\nu\ge B'^3/B^2,\qquad
 -2B''-B'^2/B\ge\tfrac49 E_t.
\end{gathered}
\end{equation}
\end{proposition}
\begin{proof}
These are the estimates of~\cite[Lemmas S1--S4]{Palsson}.
In particular, combine the trial estimate in S2(iv) with the
configuration identity in S3, dropping the nonnegative remaining
field energy and the nonnegative background contribution to the
overlap energy. The moment identities are from S2(iii) and S4.
\end{proof}

\subsection{Controlling a single charge by the averaging deficit}

P\'alsson~\cite[Lemmas S5--S6 and Proposition S8]{Palsson}
introduced the monotone ratio for the variance estimate, the
weight $W$ below and the split reserving $1/200$ of the deficit.
We keep the weight and the split. Completing a square gives a
linear expression $M$ for which the weighted integral represents
the deficit exactly, including its endpoint term
in~\eqref{eq:variance-weight}.

When $B(t)$ is proportional to $t^{2/3}$, its logarithmic slope
$x=tB'/B$ is $2/3$. Adding the square of this slope error to the
last estimate of~\eqref{eq:level-moments} gives a quantity linear in
$B$ and its derivatives,
\[
 M=-2B''-\frac{B'^2}{B}+\frac{B}{t^2}(x-2/3)^2
   =-2B''-\frac{4B'}{3t}+\frac{4B}{9t^2}.
\]
It dominates $4E_t/9$ and will also control the change in the field
from one charge to the next.

\begin{lemma}[Fourth moment and gradient at fixed charge]\label{lem:complete}
For $0<t<1$,
\[
 t^{4/3}A_t\ge I-\tfrac{1078}9J,\qquad t^{4/3}E_t\le462J .
\]
More precisely, $M(t)t^{-2/3}$ is nonincreasing and
\begin{equation}\label{eq:level-weight}
 M(t)\le \tfrac{616}{3}t^{-4/3}J .
\end{equation}
\end{lemma}
\begin{proof}
Differentiation and~\eqref{eq:level-moments} give the monotonicity,
\begin{equation}\label{eq:level-monotone}
 M'-\frac{2M}{3t}=-2B'''+\frac{8B'}{3t^2}-\frac{32B}{27t^3}
 \le-\frac{2B}{t^3}(x-2/3)^2(x+4/3)\le0 .
\end{equation}
To express $J$ in terms of $M$, put $\Delta(t)=I-t^{-2/3}B(t)$.
Then $(t^2\Delta')'=t^{4/3}M/2$, with $t^2\Delta'\to0$ at zero
since $0\le tB'\le B$ by concavity. Thus $\Delta$ increases
from a finite nonnegative limit $\Delta_0$. Integrating twice gives
\[
 \Delta(t)=\Delta_0+\tfrac12\int_0^t s^{1/3}(1-s/t)M(s)\,ds .
\]
Tonelli's theorem now gives
\begin{equation}\label{eq:variance-weight}
 J=\tfrac38\int_0^1(t^{-2/3}-t^{2/3})\Delta(t)\,dt
   =\tfrac9{10}\Delta_0+\tfrac38\int_0^1 W(s)M(s)\,ds ,
\end{equation}
where $W(s)=\tfrac12s^{1/3}\int_s^1(t^{-2/3}-t^{2/3})(1-s/t)\,dt$.
Integrating the powers of $t$ and setting $s=z^3$ gives
\[
 W(z^3)=\tfrac3{20}z(1-z)^3(8+9z+3z^2),\qquad
 \int_0^1 W(s)s^{2/3}\,ds=1/77.
\]
Since $W(s)/s^{1/3}$ decreases, scaling by $t$ gives
$\int_0^t W(s)s^{2/3}ds\ge t^2/77$. On this interval
$M(s)s^{-2/3}\ge M(t)t^{-2/3}$, proving~\eqref{eq:level-weight}
and hence the gradient estimate.

For the fourth moment, use
\[
 \Delta+3t\Delta'=\Delta_0+\tfrac12\int_0^t s^{1/3}(1+2s/t)M(s)\,ds .
\]
Relative to $W(s)s^{2/3}ds$ on $(0,t)$ the two factors
$s^{1/3}(1+2s/t)/W(s)$ and $M(s)/s^{2/3}$ are oppositely ordered.
Their covariance is nonpositive by integrating the product of their
pairwise differences. Thus the integral is at most
\[
 \frac{\int_0^t s(1+2s/t)\,ds}{t^2/77}\int_0^t WM
 =\frac{7\cdot77}{6}\int_0^t WM .
\]
Equation~\eqref{eq:variance-weight} gives
$\Delta+3t\Delta'\le(1078/9)J$. The conclusion follows from
$t^{4/3}A_t=I-\Delta-3t\Delta'+(9/4)t^{4/3}M$.
\end{proof}

\subsection{Comparing each charge with all higher charges}

We must control the variance in~\eqref{eq:screen-start} while
retaining enough of $J$ to estimate overlap. The decreasing function
$M(t)t^{-2/3}$ offers two ways to do this. Its value controls the
field derivative, and its rate of decrease controls the error in
replacing later derivatives by the current one.

\begin{lemma}[Integrated variance estimate]\label{lem:riccati}
For $0.995^3\le u<1$, in the smooth setting above,
\[
 D-V\le 0.9I-J/200-0.000240\,u^{-2/3} E_u-\mathbb E L .
\]
\end{lemma}
Here is why the estimate can leave a gradient term at a prescribed
charge. Put $V_0(t)=M(t)t^{-2/3}$. Its decrease bounds the cost of
comparing the field derivative at $t$ with its values at larger
charges. Retaining the boundary term at the chosen charge
leaves an endpoint contribution proportional to $V_0(u)$, which
dominates $4E_u/(9u^{2/3})$. Appendix~\ref{app:variance} gives
the weighted comparison and evaluates its constants.

\section{Packing, overlap and the universal estimate}\label{sec:packing}

We continue in the normalized coordinates of Section~\ref{sec:screen}
with a strictly positive Schwartz density and finite expected pair energy.
A ball of charge $u$ contains $u$ sites in expectation. How often must it contain two or more? The screening estimate
controls this excess count from above. Packing will bound it from below.

\subsection{From overlap energy to the excess count}

A large charge $u$ strengthens the packing constraint, but the
energy per excess site will be proportional to $(1-u)^2$.
We choose $u=0.987$ in the range of Lemma~\ref{lem:riccati}
to balance these effects. We keep this charge fixed throughout
the section and suppress its subscript in the following quantities.
\[
\begin{array}{ll}
 q=q_u=1/r_u & \text{inverse observation radius},\\
 A=A_u=\int q^4\,d\nu & \text{weight of all centers},\\
 E=E_u=\int|\nabla q|^2\,d\nu,\quad \sigma^2=E/A
    & \text{gradient energy and its normalized value}.
\end{array}
\]
Put $\lambda=1-u$, $b=1.02$ and $\delta=2.52\cdot10^{-8}$.
Define the count and its weighted excess by
\[
 N_u(y)=\#\{i: |y-x_i|<r_u(y)\},\qquad
 H=\mathbb E\int q^4(N_u-1)_+\,d\nu .
\]
By the marginal identity $\mathbb E N_u(y)=u$ at each center.
The factor $b$ allows a small loss when we replace gradients of the
potentials by integer counts.

\begin{lemma}[Cost of excess sites]\label{lem:shell-overlap}
Let $\mathcal B=J/200+0.000242 E+\mathbb E L$. Then
\begin{equation}\label{eq:screen-budget}
 \mathcal B\ge\lambda^2 H/(6b)+0.000244 E.
\end{equation}
If $\mathcal B<\delta I$, then
$A>1.0169I$, $\sigma<0.010$ and $80H/(uA)<0.073$.
\end{lemma}
To see where the factor $\lambda^2$ comes from, take a constant
density and a site at distance $d$ from the observation point.
If the ball of radius $d$ has charge $t<1$, then
$d^2|\nabla\phi|=1-t$. Each counted site other than the nearest
one has $d\le1/q$ and $t\le u$, so its squared gradient is at
least $\lambda^2q^4$. For a varying density the discrepancy costs
part of $J$. Appendix~\ref{app:excess} estimates it by integrating
over charge shells.

\subsection{Combining packing and screening}
\begin{proposition}[Overlap forced by packing]\label{prop:forced-overlap}
If $\sigma<0.010$ and $80H/(uA)<0.073$, then
\[
 \frac{80H}{uA}\ge m_0-12.55\sigma,\qquad
 m_0=0.96038-\frac{1}{1.21710u}.
\]
\end{proposition}

The error in this lower bound is linear in $\sigma$. The screening
estimate pays for it with a positive multiple of $\sigma^2$, so we
can finish the proof of the theorem before proving the proposition.

\begin{proof}[Proof of Theorem~\ref{thm:angular-screen} assuming
Proposition~\ref{prop:forced-overlap}]
Lemma~\ref{lem:riccati} gives $D-V\le0.9I-\mathcal B$ since
$0.000240 u^{-2/3}>0.000242$. Suppose $\mathcal B<\delta I$.
Lemma~\ref{lem:shell-overlap} gives both hypotheses of the proposition.
With $v=u\lambda^2/(480b)$, equation~\eqref{eq:screen-budget} yields
\[
 \frac{\mathcal B}{A}\ge
 v(m_0-12.55\sigma)+0.000244\sigma^2
 \ge vm_0-\frac{(12.55v)^2}{4\cdot0.000244}.
\]
Multiplying the last expression by $1.0169$ gives more than $\delta$,
contradicting $A>1.0169I$ and $\mathcal B<\delta I$.
Theorem S17 of~\cite{Palsson} extends the bound from strictly positive
Schwartz densities to the stated class after division by $c$.
\end{proof}

The proof of Proposition~\ref{prop:forced-overlap} has three steps.
First we construct a packing weight for sites separated by at least
two. To apply it at the local scale $r_u(y)$ we must shrink it
near close pairs. Second we integrate the weight by a divergence
identity. The variation of the scale costs a term proportional to
$\sigma$. Third we recover the volume lost in shrinking the weight
by counting centers beyond the nearest-neighbor bisector
(Figure~\ref{fig:screening}). This is where $H$ enters the estimate.

The proof is in Appendix~\ref{app:packing}. In the figure, $t$ is
distance from the first site in units of the observation radius,
$m$ is half the scaled separation and $z$ is the cosine toward the
second site.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/screening.png}
\caption{A planar section with the radius fixed at one. Take
$x_i=(0,0)$, $x_j=(1.12,0)$ and $y=(0.81,0.16)$. Left, the ball
about $y$ counts both sites. Right, the cap $t<1$, $tz>m=0.56$
consists of centers for which $x_j$ is closer than $x_i$.
The sector $z>0.963$ shows where the angular weight is positive
inside the disk. Its intersection with the cap detects excess counts.}
\label{fig:screening}
\end{figure}

\section{The terminal flux and a diameter bound}\label{sec:diameter}

The large spheres in the screening argument approach half-spaces.
The energy carried by this limit gives a further correction in
terms of the widths of one-dimensional projections.
The natural parameter is the product of the support diameter and
the density integral. Under dilation the first scales as length and
the second as inverse length.

\begin{corollary}[Bounded support]\label{cor:diameter}
Let $C_{\rm scr}$ be the physical coefficient of
Theorem~\ref{thm:angular-screen}. In physical coordinates suppose
$N\ge2$ and $\rho$ is supported on a set of diameter $d<\infty$.
With $I=\int\rho^{4/3}\,dx$ one has
\[
 -E_{\rm ind}(\mathbb P)\le C_{\rm scr} I
 -\frac{2}{d-(N-2)^2/D(\rho)}
       \left(\frac{9(2+\sqrt3)\pi}{512}\right)^2 .
\]
The denominator is positive. In particular $-E_{\rm ind}(\mathbb P)<1.45 I$
whenever
\[
 d I\le107+\frac{(N-2)^2}{C_0 N^{2/3}} .
\]
\end{corollary}

The diameter can be replaced by a width that ignores gaps in a
projection and discards a prescribed amount of mass at either end.
In physical coordinates let $d\omega$ be uniform probability on $S^2$
and put
\[
 m_\omega(s)=\int_{\omega\cdot x>s}\rho(x)\,dx,\qquad
 p_\omega=-m_\omega',\qquad
 w(v)=\int_v^1\left(\frac{u^{-2/3}-1}{2}\right)^2du
 \quad(0<v<1),
\]
with $w=0$ elsewhere.

\begin{corollary}[Width of the central projected mass]\label{cor:projected-width}
Suppose $N\ge2$. For $0\le a<1$ define the mean length
\[
 L_a=\int_{S^2}
 \big|\{s:p_\omega(s)>0,\ a<m_\omega(s)<N-a\}\big|\,d\omega .
\]
If $L_a<\infty$, then $L_a>(N-2)^2/D(\rho)$ and
\[
 -E_{\rm ind}(\mathbb P)\le C_{\rm scr} I
 -\frac{2\left(\int_a^1\sqrt{w(v)}\,dv\right)^2}
 {L_a-(N-2)^2/D(\rho)} .
\]
For $a>0$ the width is finite even for densities of unbounded support.
\end{corollary}

\begin{proof}[Proof of both corollaries]
Assume finite expected pair energy. First use normalized coordinates
and a strictly positive Schwartz density. In the trial energy
of~\cite[Lemma~S2(iii)--(iv)]{Palsson} leading to~\eqref{eq:screen-start},
the replacement of the flux
$H_{\rm flux}(u)=\int r_u^2\bar\rho_u S_u\,d\nu$ by $B(u)$
costs exactly $\frac32\int_0^1 f_0^2(B-H_{\rm flux})\,du$, where
$f_0(u)=(u^{-2/3}-1)/2$. Retaining this difference leaves the
variance and overlap estimates of Theorem~\ref{thm:angular-screen}
unchanged. For smooth $0\le\varphi\le f_0^2$ supported compactly
in $(0,1)$ put $\zeta(v)=\int_v^\infty\varphi(u)\,du$ and
$\Phi(v)=\int_0^v\sqrt{\zeta(w)}\,dw$. With
$Q(y,t)=\int_{B(y,t)}\rho\,d\nu$ the additional saving is at least
\[
 \frac32\int_0^1\varphi(B-H_{\rm flux})\,du
 =\lim_{T\to\infty}\frac1{3T^2}
 \int\zeta(Q)\frac{Q_t^2+|\nabla_y Q|^2}{2}\bigg|_{t=T}d\nu(y).
\]
Indeed, keep the terminal term in~\cite[Lemma~S2, Steps~5 and~8]{Palsson}.
The initial term vanishes, and the substitution $u=Q(y,t)$ gives
$\frac92\int_0^1(\zeta B'-\varphi H_{\rm flux})\,du$ before division
by three. Integrate by parts using $B(0+)=0$. Rescaling $\zeta$
to have supremum at most one is harmless by linearity.

Use the same notation $m_\omega,p_\omega$ for the projections of
the marginal measure $\mu$ in these coordinates. Set $y=(T+s)\omega$.
The volume element is $3(T+s)^2\,ds\,d\omega$ and
$Q_t\ge|\nabla_y Q|$. Hence the last limit dominates
\[
 \int_{S^2}\int_{\mathbb R}
 |\partial_s \Phi(m_\omega(s))|^2\,ds\,d\omega
 =\int_{S^2}\int_{\mathbb R}\zeta(m_\omega)p_\omega^2\,ds\,d\omega .
\]
Indeed on each bounded $s$-interval the factor $(1+s/T)^2$ tends
uniformly to one, and $Q((T+s)\omega,T)\to m_\omega(s)$ by dominated
convergence off the limiting plane. Apply lower semicontinuity of the
squared derivative norm under local $L^2$ convergence of the bounded
compositions with $\Phi$, then exhaust the line.

Apply the approximation in the proof of~\cite[Theorem~S17]{Palsson}.
Conditioning on bounded configurations gives convergence of the
expected pair energy. Independent Gaussian smoothing can only lower it
by Newton's theorem. At each limiting step the densities converge
in $L^1\cap L^{4/3}$, giving convergence of $D$ and $I$ and uniform
convergence of the half-space masses. Thus the same lower
semicontinuity preserves the saving at both steps.
It scales as energy since $m_\omega(s)=m_{\omega,{\rm phys}}(cs)$.
Return to physical coordinates and take $\varphi\uparrow f_0^2$.
The limiting weight is $w$, with the value at zero immaterial since
$p_\omega=0$ almost everywhere there.

For $a>0$ choose a ball about the origin with exterior mass below
$a$. The offsets counted in $L_a$ lie between the two extreme
projections of this ball. For support of diameter $d$ we have $L_0\le d$.

Write $m=m_\omega(s)$, $p=p_\omega(s)$ and integrate over $ds\,d\omega$.
One has $\int p^2\le D(\rho)$. Indeed for the centered interval
average $p_h$ of radius $h$, uniformity of $\omega\cdot(x-y)$ on
$[-|x-y|,|x-y|]$ gives
$\int pp_h=\iint d\mu(x)\,d\mu(y)/(2\max(h,|x-y|))\le D(\rho)$.
Apply Lebesgue differentiation and Fatou's lemma.
On $\{p>0,\ 1\le m\le N-1\}$ the integral of $p$ is $N-2$ by
substitution. Cauchy--Schwarz bounds the measure of this central set
below by $(N-2)^2/D(\rho)$. Removing it from $\{p>0,\ a<m<N-a\}$
leaves two tails of combined measure $|A|\le L_a-(N-2)^2/D(\rho)$,
where $A$ denotes their union. Since $\int_A p=2(1-a)$, this measure
is positive. The two weights below have disjoint positive sets and
exchange roles under $(\omega,s)\mapsto(-\omega,-s)$. Thus
\[
 2\int_a^1\sqrt{w(v)}\,dv
 =\int_A p\big(\sqrt{w(m)}+\sqrt{w(N-m)}\big)
 \le\left(2|A|\int w(m)p^2\right)^{1/2}.
\]
This proves Corollary~\ref{cor:projected-width}. Take $a=0$ and use
$L_0\le d$. We have $w(z^3)=(1-z)^3(z+3)/(4z)$ for $0<z<1$. The chord
$\sqrt{3+z}\ge(1-z)\sqrt3+2z$ and symmetry give
\[
 \int_0^1\sqrt{w(v)}\,dv\ge
 \frac{3(2+\sqrt3)}4\int_0^1[z(1-z)]^{3/2}\,dz
 =\frac{9(2+\sqrt3)\pi}{512}.
\]
Apply Theorem~\ref{thm:angular-screen} to one particle of density
$\rho/N$ to get $D(\rho)\le C_0N^{2/3}I$. The criterion follows from
$C_0<1.450793$ and $2(9(2+\sqrt3)\pi/512)^2>107(0.000793)$,
using $3.14159<\pi<355/113$.
\end{proof}

\paragraph{Example.}
For a density of mass $N$ constant on a ball of radius $R$ and zero
outside, $d=2R$ and $I=N^{4/3}(4\pi/3)^{-1/3}/R$. Thus
$dI=2(3/(4\pi))^{1/3}N^{4/3}$. Already the simpler condition
$dI\le107$ covers every $2\le N\le28$, independently of $R$.

\section{A universal bound using the bisector radius}
\label{sec:tangent-radius}

\begin{theorem}[Computer-assisted screening bound]\label{thm:tangent-radius}
For the laws in~\eqref{eq:constant},
\[
 C_*\le C_{\rm bis}:=(4\pi/3)^{1/3}\big(0.9-1.21\cdot10^{-6}\big)
       <1.450790809 .
\]
Consequently $C_{\rm alloc}-C_*>0.0762791$ for every
certificate of Theorem~\ref{thm:smear}. In
Corollary~\ref{cor:diameter} one may replace $C_{\rm scr}$ by
$C_{\rm bis}$.
\end{theorem}

We return to the screening identity of Section~\ref{sec:screen}.
Here we use the variance, oscillation and cell estimates of
Yong Li and Kolli~\cite{YLi,Kolli}. The new estimates concern
the energy outside the ordinary Voronoi cell of a site.
A ray crosses a bisector at a radius $r$ in units of the site's
density scale. Only the mass within distance $2r$ of the site
can affect the potential at that crossing. We truncate the
density at a level adapted to $r$. A single integral at the
site controls the excess over the cutoff for every possible $r$.
We also retain a cubic term in the estimate of the squared
derivative of the screening profile.

\subsection{Inputs and normalization}\label{sec:screen-imports}
Theorems~\ref{thm:tangent-radius}, \ref{thm:priced-overlap}
and~\ref{thm:universal} use the following results in the form
given by Kolli~\cite{Kolli}, building on Yong Li~\cite{YLi}.
We specify the split of the variance remainder, the two oscillation
bounds and the packing inequality here. The integrated excess
estimate from~\cite[Section~5]{Kolli} is used in the next subsection.
These are the only additional screening inputs beyond the first route.
Fix $N\ge1$ and assume finite expected pair energy and a strictly
positive Schwartz density. Use the coordinates of
Section~\ref{sec:screen}, writing $h(x)=\rho_{\rm phys}(cx)$
for the normalized density, $c=(3/(4\pi))^{1/3}$,
$d\nu=c^3dx$ and $I=\int h^{4/3}d\nu$. In this section we use
the notation of~\cite[Sections~2--7]{Kolli} for the local estimates.
For $s_x=h(x)^{-1/3}$ put $z_x(u)=h(x+s_xu)/h(x)$.
Denote the rescaled sites by $X_i$.
Set $s_i=s_{X_i}$, $w_i=1/s_i$,
\[
 \beta_i=\min\{1,\min_{j\ne i}|X_i-X_j|/(2s_i)\},
 \qquad b_i=(1-\beta_i^3)/3 ,
\]
where a missing neighbor gives $\beta_i=1$.
Write $\mathcal R=J-\tfrac38\mathcal V$ in~\eqref{eq:screen-start}.
Let $L_i$ be one sixth of the integral of $|\nabla\phi_i|^2$ in
$d\nu$ outside the ordinary Voronoi cell of $X_i$, where
\[
 \phi_i(y)=\frac{g(Q(y,|y-X_i|))}{|y-X_i|},\qquad
 Q(y,R)=\int_{B(y,R)} h\,d\nu,\qquad
 g(q)=(1-\tfrac32 q^{1/3}+\tfrac12q)\mathbf1_{q<1}.
\]
A strictly closer site has larger potential wherever $\phi_i>0$,
since the charge increases with the radius. On the zero set
of $\phi_i$ its gradient vanishes almost everywhere. Consequently
$\sum_i L_i\le L$ as in~\cite[Section~7]{Kolli}, and
\begin{equation}\label{eq:bisector-screen}
 c(D_{\rm phys}-V_{\rm phys})
 \le 0.9I-\mathcal R-\mathbb E\sum_i L_i .
\end{equation}

Put $\tau=4/7$, $\eta=(7\tau^3-3\tau^7)/4$,
$V(L)=105L^4/(4\eta)$ and
\[
 P_L^\pm(x)=\int_{|u|<L}
   [\min(z_x(u),L^3/|u|^3)-1]_\pm^2\,\frac{d\nu(u)}{|u|}.
\]
Here $[v]_\pm=\max(\pm v,0)$. By~\cite[Section~4]{Kolli}
there are $j,k\ge0$ with $j+k\le\mathcal R$ and
$\int h^{4/3}P_L^\pm\,d\nu\le V(L)j$ for $L\ge5/4$.
Specifically, with $\mathcal A$ denoting the average over
$B(y,at)$, put $u_t=\min(t^3 h,1)$ and
\[
 K_t(y;a)=(1-\mathcal A u_t)^2-(1-\mathcal A(t^3h))_+^2,\qquad
 k=\int_0^\tau\int_0^\infty\int
       \frac{1-a^4}{2t^5} K_t(y;a)\,d\nu(y)\,dt\,da.
\]
For each configuration of distinct sites, the packing estimate
of~\cite[Sections~2 and~6]{Kolli} gives cell integrals $C_i$
with $\sum_i C_i\le I$ and
\begin{equation}\label{eq:tangent-cell}
 C_i\ge w_i\big((1-3b_i)/\kappa-\sqrt{3p(X_i)}\big),\qquad
 p=P_{5/4}^-,\quad\kappa=.78 .
\end{equation}
These cells compare distances divided by $\beta_i s_i$ and are
truncated at radius $\sqrt{3/2}\,\beta_i s_i$. They are
multiplicatively weighted Voronoi cells and may differ from
the ordinary cells used in $L_i$.

\subsection{One integral for a continuum of tangent balls}

The tangent ball at a crossing of radius $r$ lies within distance
$2r$ of the site in local units. We split its density at
$(B/(2r))^3$. Below this cutoff, $P_B^+$ controls the positive
deviation and we absorb the resulting linear error $.366z$ into
$D_0+Az^2$. Above it, the same integral $k_x$ will control the
excess whenever the crossing contributes to our lower bound.
We choose $H$ large enough for this estimate and for the final
sum of the density errors. Take
\[
 B=2.7,\; A=3.6,\; D_0=.366^2/(4A),\; H=25000,\;
 z=\sqrt{P_B^+(x)},\qquad S=1.89 P_{2.36}^-(x).
\]
With $s=s_x$ define
\begin{align*}
 k_x&=\int_0^\tau\int_0^1
 \frac{(1-a^4)s^{-3}}{2\theta^8(B-a)^3}
 \int_{B(x,(B-a)\theta s)}K_{\theta s}(y;a)\,d\nu(y)\,d\theta\,da ,\\
 \delta(x)&=D_0+Az^2+Hk_x+S .
\end{align*}
Then $\int h^{4/3} k_x\,d\nu(x)\le k$ by the exchange in
\cite[Section 5]{Kolli}. Indeed $s^{-7}\theta^{-8}d\theta=t^{-8}dt$
for $t=s\theta$. At fixed $t,y,a$ the admissible $x$ have volume
at most $(B-a)^3t^3$. All integrands are nonnegative.

\begin{lemma}\label{lem:tangent-charge}
For $0<r<1$, put $h_0=(1-r^3)/3$ and
\[
 e=\int_{|u|<2r}(z_x(u)-(B/(2r))^3)_+\,d\nu(u).
\]
Whenever $h_0>\delta(x)$, one has $4e/9\le Hk_x$.
\end{lemma}
\begin{proof}
Put $t_0=2r/B$ and $t=s\theta$. Use only the part $\theta\ge t_0$ of $k_x$.
In units of $s$ about $x$, the averaging ball has radius $a\theta$
and center of norm at most $(B-a)\theta$. Its mean of $|u|$ is
at most $\theta\sqrt{(B-a)^2+3a^2/5}\le\theta(B-.85a)$.
Since $|u|\le B\theta$ in this ball, Cauchy--Schwarz with weight
$1/|u|$ gives
\[
 1-\mathcal A u_t\ge G:=
 (1-\theta^3-\theta^2\sqrt{(B-.85a)/a^3}\,z)_+ .
\]
Indeed the excess above $\theta^3$ is bounded by $\theta^3$
times the positive deviation in $P_B^+$, and the ball volume in
these units is $(a\theta)^3$.

Let $\xi$ be the density $(h-h(x)(B/(2r))^3)_+$ restricted to
$B(x,2rs)$, of mass $e$. We may take $e>0$. Then
$p_0=t^3\mathcal A\xi\le\mathcal A(t^3h-u_t)$ and
$p_0\le e/a^3$. For $0\le l\le1$,
\[
 K_t\ge p_0(2lG-l^2e/a^3).
\]
This follows from $\gamma^2-(\gamma-p_0)_+^2
=\max_{0\le v\le p_0}(2v\gamma-v^2)$ with
$\gamma=1-\mathcal A u_t$. Define
\[
 E=\tau^3(1-t_0^3-3t_0^2z)_+ .
\]
Since $(B-.85\tau)/\tau^3>9$, we have $a^3G\le E$.
Take $l=a^3G/\max(e,E)$ to get
$K_t\ge p_0 a^3 G^2/\max(e,E)$.

Let $f(d;u,v)$ be the fraction of a radius-$v$ ball inside a
radius-$u$ ball at center distance $d$, for $u\ge v>0$.
Fubini gives
\[
 s^{-3}\int_{B(x,(B-a)t)}p_0\,d\nu(y)
 \ge e\theta^3 f(2r;(B-a)\theta,a\theta)
\]
by monotonicity in the distance. Thus
\[
 k_x\ge\frac{e}{\max(e,E)}F_r(z),\qquad
 F_r(z)=\int_0^\tau\int_0^1
 \frac{(1-a^4)a^3 f(2r;(B-a)\theta,a\theta)}{2\theta^5(B-a)^3}
 G^2\,d\theta\,da .
\]
The integrand vanishes below $t_0$. The rational check in Appendix~\ref{app:bisector-arithmetic} gives
\begin{equation}\label{eq:tangent-rectangle}
 H F_r(z)\ge\max\{h_0-D_0-Az^2,4E/9\}
 \qquad(D_0+Az^2<h_0).
\end{equation}
If $e\ge E$ the first bound contradicts $h_0>\delta(x)$.
For $0<e<E$ use the second bound. No summation over radii occurs.
\end{proof}

Appendix~\ref{app:bisector-arithmetic} verifies
\eqref{eq:tangent-rectangle} by covering the two parameters $r,z$
with rectangles and bounding the integral on each by a rational
lower sum. The same integral thus controls every crossing radius.

\subsection{Radial energy and return to arbitrary laws}
\begin{proof}[Proof of Theorem~\ref{thm:tangent-radius}]
We show
\begin{equation}\label{eq:tangent-cap}
 s_i L_i\ge(9/64)(b_i-\delta(X_i))_+^4 .
\end{equation}
Set $x=X_i$, write $\delta=\delta(x)$ and take $m=b_i-\delta>0$.
In particular $\beta_i<1$. In a direction $\omega$ of cosine
$\xi>1-m$ with a nearest neighbor, the bisector lies at
$r=\beta_i/\xi<1$ in units of $s_i$, since $m\le b_i\le1-\beta_i$.
Then $h_0\ge b_i-(1-\xi)>\delta$, since
$b_i-h_0=r^3(1-\xi^3)/3\le1-\xi$.

Use the moving tangent ball as in \cite[Section 7]{Kolli}, writing
$Q(t)=\int_{B(t^{1/3}\omega,t^{1/3})} z_x(u)\,d\nu(u)$,
$p_0(t)=Q'(t)$ and $R=1.18$. Then
\[
 Q(r^3)\le r^3+\sqrt{6/5}\,r^2 z+e,\;
 Q(R^3)\ge R^3-\sqrt{6/5}\,R^2\sqrt{S/1.89}>1,\quad
 \int_0^{R^3}(1-p_0(t))_+^2\,dt\le S.
\]
Indeed the first radial moment of the tangent ball at radius $r$
is $6r^4/5$ by polar integration. In the first Cauchy--Schwarz
bound the truncation in $P_B^+$ is at least $(B/(2r))^3$ on
the ball. The second uses $S<1/3$. For the last bound $p_0$
is the average of $z_x$ at $t^{1/3}(\omega+n)$ with measure
$(1+\omega\cdot n)d\omega_n$, where $d\omega_n$ is uniform
probability on the sphere, by normal velocity. The mean radius
is $8t^{1/3}/5\le1.89$. Apply weighted Cauchy--Schwarz to the
negative deviation and integrate the moving boundary to recover
the volume integral, contained in the ball of radius $2.36$.

Put $Y=h_0-\delta$, $v=(1-Q(r^3))/3$ and $w=v-3S/4$.
Since $.366z\le D_0+Az^2$, Lemma~\ref{lem:tangent-charge} gives
\[
 v\ge h_0-.366r^2 z-e/3
   \ge h_0-\max(r^2,3/4)(\delta-S).
\]
Thus $v-S\ge Y>0$ and $w\ge h_0-\max(r^2,3/4)\delta$.
Choose $R_0\in(r,R)$ with $Q(R_0^3)=1$.

Write $a=(1-Q(t))/3$ and $G(u)=g(Q(u^3))$ on the ray.
Since $-g'(1-3a)\ge a+5a^2/2$ by the binomial series,
$g'(Q(t))^2\ge a^2+5a^3$. For $j=2,3$, using
$p_0^2\ge3p_0/4-9(1-p_0)_+^2/16$ gives
\[
 \int_{r^3}^{R_0^3} a^j p_0^2\,dt
 \ge\frac{9v^{j+1}}{4(j+1)}-\frac9{16}v^j S .
\]
Consequently the radial integral satisfies
\begin{align*}
 \int_r^{R_0}u^2|(G(u)/u)'|^2\,du
 &=G(r)^2/r+\int_r^{R_0}|G'(u)|^2\,du\\
 &\ge\tfrac94\big[v^4/r+r^2(v^2w+\tfrac{15}4v^3(v-S))\big]\\
 &\ge\tfrac94\big[w^4/r+r^2(w^3+\tfrac{15}4w^3Y)\big]
 \ge\tfrac94Y^3 .
\end{align*}
Here $G(r)\ge3v^2/2$ and the derivative integral has weight
$3t^{2/3}\ge3r^2$ after substitution.

For the last inequality put $t=Y/h_0\in(0,1]$. If $r^2\le3/4$,
$w/h_0\ge q=(1+3t)/4$. Then $q^4\ge t^3$ by arithmetic and
geometric means and $q^3/t^2\ge243/256$ by minimization at $2/3$.
After division by $Y^3$ it suffices to have
$r^3-r+h_0(1+3.5r^3)\ge0$. This holds on $[0,.87]$ by evaluating
positive factors at their lower bounds and the negative term at
its lower bound on each interval of width $.001$ in the replay.
For $r^2>3/4$ use $w/Y\ge1+(1-r^2)(1-t)/t$, giving
\[
 r^2(w/Y)^3(1+3.75Y)
 \ge r^2+3r^2(1-r^2)(1-t)+3.75r^2 h_0 t\ge1
\]
since $h_0/(1-r^2)=(1+r+r^2)/(3(1+r))\ge4/9$.

Outside the bisector the competitor is closer than $x$.
Integrating with $Y\ge m-1+\xi$ over the cap gives
\eqref{eq:tangent-cap}, since the radial volume, gradient coefficient
and cosine law give $3/(6\cdot2)=1/4$ and the cubic integrates
to $m^4/4$. The case $m\le0$ is immediate.

Finally set $T=19$. The two scalar inequalities used for summation are
\[
 \frac\kappa3\sqrt{3p}\le Tp+\frac{\kappa^2}{12T},
 \qquad u\le(3/(4H))^{1/3}+H(9/64)u^4\qquad(u\ge0).
\]
The second follows by maximizing the difference.
Apply them in~\eqref{eq:tangent-cell} and~\eqref{eq:tangent-cap}.
Since $\mathbb E\sum_i w_i F(X_i)=\int h^{4/3}F\,d\nu$ and
$24963<A V(B)+1.89V(2.36)+T V(5/4)<24964<H$, we have
$\int h^{4/3}(\delta+Tp)\,d\nu\le D_0 I+H(j+k)$.
Summation and the cell budget give
\[
 H\left(\mathcal R+\mathbb E\sum_i L_i\right)
 \ge \left(\frac{1-\kappa}3-D_0-\frac{\kappa^2}{12T}
                  -(3/(4H))^{1/3}\right) I
 \ge H\cdot1.21\cdot10^{-6}I .
\]
The last scalar comparison follows by moving the cube root to
the right and cubing the two positive sides. Substitute the
saving into~\eqref{eq:bisector-screen} and apply
\cite[Theorem~S17]{Palsson} at each fixed $N\ge1$ to pass to
general laws and physical coordinates. Cubing and using
$\pi<3.141592654$ gives $C_{\rm bis}<1.450790809$. Subtraction
from the strict allocation floor in
Theorem~\ref{thm:annular-floor} proves the separation.

For the diameter statement, the proof of
Corollary~\ref{cor:diameter} retains the difference between
$B(u)$ and $H_{\rm flux}(u)$ in~\eqref{eq:screen-start}.
This is the same difference denoted $B-m_0$ in
\cite[Section~3]{Kolli}, since
$q_u^4(1-|\nabla r_u|^2)(q_u^3/\bar\rho_u)^{-2}
=r_u^2\bar\rho_u S_u$. Keeping this nonnegative term leaves
$\mathcal R=J-\tfrac38\mathcal V$ and all $L_i$ unchanged.
Thus the terminal flux saving carries through
\eqref{eq:bisector-screen} in addition to the decrement just
proved. The projection estimates and approximation argument of
Corollary~\ref{cor:diameter} apply without change.
\end{proof}

\paragraph{Limit of the two scalar inequalities.}
Take equal weights $w_i=s_i=1$, $C_i=1$, $I=N$,
$\mathcal R=j=k=p=z=S=k_x=0$ and $b_i=11/150$.
Even strengthening the error $\delta$ to zero in
\eqref{eq:tangent-cap}, the scalar constraints
\eqref{eq:tangent-cell} and \eqref{eq:tangent-cap} admit
$L_i=(9/64)(11/150)^4<4.07\cdot10^{-6}$. Thus no summation
of these constraints alone can prove a larger decrement.
The scalar example omits the geometry of neighboring cells
and makes no assertion about realizable particle laws.

\section{Full overlap and the residual field}
\label{sec:priced-overlap}

The bisector estimate used only the gradient of each losing
potential. We now retain its interaction with the background as
well. Both contributions are controlled by the same local density
error. This leaves the entire residual field available for the
geometric tests in Section~\ref{sec:midpoint-budget}.

We keep the scales and notation of Section~\ref{sec:tangent-radius},
including $h=\rho$ for the normalized density.
Start with a positive Schwartz density and finite expected
repulsion. Write $\mathcal L_i$ for the \emph{full} nonowner cost
of site $i$ in \cite[Lemma S3]{Palsson}, including the background,
and set
\[
 p_*=\max_i\phi_i,\qquad
 W=\sum_i|\cdot-X_i|^{-1}-V_\beta-p_*,\qquad
 R_*=\frac{1}{8\pi}\int|\nabla W|^2\,dy .
\]
Here $\beta=\int_0^1 S_t\,dF(t)$ is the screening background,
$\mathcal L_i=\int_{\{i(y)\ne i\}}(\beta\phi_i+|\nabla\phi_i|^2/6)\,d\nu$,
and $V_\beta$ is the Coulomb potential of $\beta\,d\nu$.
The measure $dy$ denotes ordinary volume.
Thus~\eqref{eq:bisector-screen} holds with
$\mathbb E(\sum_i\mathcal L_i+R_*)$ in place of
$\mathbb E\sum_i L_i$. Ties on the zero set cost nothing.

\subsection{The background in local units}
Fix a site and put $\zeta(u)=z_{X_i}(u)$, $\psi_\pm=(\zeta-1)_\pm$,
$Q_y(t)=\int_{B(y,t)} \zeta\,d\nu$ and $f=F'$. In the following
lemma $\beta(y)$ denotes $\beta(X_i+s_i y)/h(X_i)$.

\begin{lemma}[Local background estimate]\label{lem:background}
For $0<a<U<1$ define
$D_{a,U}(v)=(\max(a,v)^{-2}-1)1_{\{v<U\}}$. Then
\[
 \beta(y)\ge F(U^3)-a-
 \int D_{a,U}(|u-y|)\big(\psi_-(u)+\tfrac12\psi_+(u)\big)\,d\nu(u).
\]
\end{lemma}
\begin{proof}
With $x=t^3$, denote spherical averages at $y$ and radius $t$
by overbars, and let $n$ be the outward unit normal. The definition
of the level background in \cite[Lemma S2]{Palsson} gives
\[
 \beta(y)=\int_0^\infty f(Q_y(t))
        \left(\bar \zeta^{\,2}-|\overline{\zeta n}|^2\right)\,dx .
\]
Indeed $dQ_y=\bar \zeta\,dx$ and the gradient of the implicit radius
is $-\overline{\zeta n}/\bar \zeta$. The two factors of density in the
integrand and the change of volume leave the single factor
$h(X_i)$ already removed from $\beta$.
The parenthesis is the double angular average of
$\zeta(y+tn)\zeta(y+tn')(1-n\cdot n')$. Truncate each $\zeta$ at one from above,
expand the product and drop the nonnegative product of deficits.
This gives a lower bound $1-2\overline{\psi_-}$, as well as zero.

Write $P(x)=\int_{B(y,x^{1/3})}\psi_+\,d\nu$ and
$f_a(x)=f(\max(x,a^3))$. Since $Q_y(t)\le x+P(x)$,
the integrand is at least
$f_a(x+P(x))-2\overline{\psi_-} f_a(x)$.
For the first term use the primitive $F_a$ of $f_a$ vanishing
at zero. Absolute continuity and $P'\ge0$ give
\[
 \begin{aligned}
 \int_0^{U^3} f_a(x+P(x))\,dx
 &=F_a(U^3+P(U^3))-\int_0^{U^3} f_a(x+P(x))P'(x)\,dx\\
 &\ge F(U^3)-a-\int_0^{U^3} f_a(x)\overline{\psi_+}\,dx .
 \end{aligned}
\]
Here $F(a^3)-a^3 f(a^3)=a$. Dropping the tail of the original
nonnegative integral and using $2f_a(t^3)=D_{a,U}(t)$ for $t<U$
proves the claim.
\end{proof}

\subsection{Summing the overlap}
Return to global coordinates for the statement. The quantity $P_i$
below is the part of the full cost used for the universal bound.
\begin{theorem}[Full overlap and residual field energy]\label{thm:priced-overlap}
Set $m_i=(b_i-\delta(X_i))_+$ and
$P_i=w_i(m_i-.02536)_+/25000$. Then $\mathcal L_i\ge P_i$ and
\[
 c(D_{\rm phys}-V_{\rm phys})
 \le (.9-1.44\cdot10^{-6})I
    -\mathbb E\left[R_*+\sum_i(\mathcal L_i-P_i)\right].
\]
Dropping the square bracket gives $C_*<1.450790438$ for all laws.
\end{theorem}

The estimate will follow from a bound on a single site.
In site units the required inequality is
$m_i-25000s_i\mathcal L_i\le .02536$. A quartic lower bound on
the overlap will reduce this to a one-variable maximization. We first
bound the gradient and the background along a ray. We then
integrate over the directions that cross a bisector while the
potential is still positive.

\subsection{The gain on a ray}
Fix a site and use its units of length $s_i$ and energy $w_i$.
Write $\phi$ for the residual potential in these units and
$\beta$ for the rescaled background. Suppress the site index
on $m_i$ and put $x=X_i$. To recall the quantities in
Section~\ref{sec:tangent-radius}, take $(B,A,H)=(2.7,3.6,25000)$ and write
\[
 z=\sqrt{P_B^+(x)},\quad S=1.89P_{2.36}^-(x),\quad
 \delta=D_0+Az^2+Hk_x+S.
\]
Here $z$ is a scalar, whereas $z_x$ is the local density profile.
As in Section~\ref{sec:tangent-radius}, $\beta_i$ is the capped
half-distance to the nearest neighbor in site units. The function
$\beta$ denotes the background.
For a ray of cosine $\xi>0$ with a nearest neighbor set
\[
 r=\beta_i/\xi,\qquad \eta(r)=(1-r^3)/3,\qquad Y=\eta(r)-\delta .
\]
Thus $r$ locates the bisector and $Y$ measures the remaining
charge allowance. We only use rays with $Y>0$.

\begin{lemma}[Radial gradient on a losing ray]\label{lem:losing-ray}
Suppose $0<m\le .054$ and $Y>0$. Let $R_0$ be the first radius
at which the moving tangent ball encloses unit mass. Then
\[
 \int_r^{R_0}u^2|\phi'(u)|^2\,du\ge
 \begin{cases}
  3\cdot .9Y^3(1+Y/2),&\delta<.138,\\
  \tfrac94Y^3,&\delta\ge .138 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
The radial argument in Section~\ref{sec:tangent-radius} uses
only $r<1$ and $Y>0$ after the choice of direction. It gives
the existence of $R_0$ and the bound $\tfrac94Y^3$ in both cases.
Suppose $\delta<.138$. Then $r^3\ge 1-3(m+\delta)>.75^3$.

Write $Q(t)$ for the mass in the tangent ball of radius
$u=t^{1/3}$ along this ray. Put $p_0=Q'(t)$, $a=(1-Q(t))/3$
and $v=(1-Q(r^3))/3$. Put $k=\min(1-r^2,.1)$.
The charge estimate acts on $\delta-S$, so
\[
 v\ge \eta(r)-\max(r^2,3/4)(\delta-S)
 \ge Y+k\delta+(1-k)S,\qquad
 \int_{r^3}^{R_0^3}(1-p_0)_+^2dt\le S .
\]
In particular $v-.9S\ge Y+k\delta$ and $v-S\ge Y$.
For $0<\lambda<1$ complete a square to get
$p_0^2\ge\lambda p_0-\lambda^2(1-p_0)_+^2/(4(1-\lambda))$.
Put $q=S/v<1$. Since $\int a^2p_0\,dt=v^3$ and $a\le v$,
taking $\lambda=.9$ for $q\le1/8$ gives
\[
 \int a^2p_0^2\,dt\ge .9v^3(1-9q/4)\ge .9(v-.9S)^3 .
\]
Indeed $2.7-3(.9)^2/8>9/4$. For $q\ge1/8$, take
$\lambda=.75$. Then
\[
 \int a^2p_0^2\,dt\ge .75v^3(1-.75q)\ge .9(v-.9S)^3
\]
since $.9(1-.9/8)^2<.75$ and $1-.75q\ge1-.9q$.
Also $\int a^3 p_0^2dt\ge(9/16)v^3(v-S)$ by the same
choice $.75$. All integrals here are from $r^3$ to $R_0^3$.

As in Section~\ref{sec:tangent-radius}, retain the boundary square and use
$g'(Q)^2\ge a^2+5a^3$. Dividing the radial integral by three gives
at least
\[
 .9 r^2(Y+k\delta)^3+
       \left(\frac{45}{16}r^2+\frac{.75}{r}\right)Y^4 .
\]
Here $3r^2 k/Y\ge(1-r^2)/\eta(r)$ by $Y\le\min(\eta(r),.054)$,
since $3r^2>1$ and $3r^2(.1)/.054>3\ge(1-r^2)/\eta(r)$.
Moreover
\[
 \frac{45}{16}r^2+\frac{.75}{r}
 \ge .9\left(\frac{3(1+r)}{1+r+r^2}+\frac12\right)
\]
by monotonicity on $[.75,1]$ and evaluation at $.75$.
Expand the cube through first order and use $Y+\delta=\eta(r)$
to obtain the improvement.

\end{proof}

\begin{lemma}[Background on the same ray]\label{lem:ray-background}
Under the hypotheses of Lemma~\ref{lem:losing-ray}, if
$\delta<.099$, then in the direction $\omega$ of the ray
\[
  \int_r^{(1-3\delta)^{1/3}}3s^2\beta(s\omega)\phi(s)\,ds
  \ge \tfrac32(.375-\tfrac{27}8\delta)Y^3 .
\]
\end{lemma}
\begin{proof}
Since $r^3\ge1-3(m+\delta)$, we have $r>U=.812$. At each radius $s\ge r$
with $\eta(s)>\delta$, apply Lemma~\ref{lem:background} with
$a=1/2$ and this $U$. Its kernel lies in $B(0,2s)$.
Truncate the positive deviation at density $(B/(2s))^3$.
The remaining mass costs at most $3e/2\le(27/8)Hk_x$ by
Lemma~\ref{lem:tangent-charge} at $s$.
For the other terms weighted Cauchy--Schwarz gives a cost
at most $\sqrt{K(S+Az^2)}$, where
\[
 K=(1+U^2/3)\left(\frac1{1.89}+\frac1{4A}\right)
 \left[\frac98+3\left(2-\frac1U-2(U-.5)+\frac{U^3-.125}3\right)\right].
\]
The last bracket integrates $D_{1/2,U}^2$ in $d\nu$. The spherical mean
of the radial weight $|u|$ at distance $t\le U$ from $s\omega$
is $s+t^2/(3s)\le1+U^2/3$. Thus with $\gamma=27/8$,
\[
 \beta(s\omega)\ge F(U^3)-.5-K/(4\gamma)-\gamma(\delta-D_0)
 >.375-\gamma\delta .
\]
The tangent charge bound at $s$ also gives
$\phi(s)\ge 3(\eta(s)-\delta)^2/(2s)$.
Since $d\eta=-s^2ds$ and $s\le1$, integrating $3s^2\beta\phi$
from $r$ until $\eta=\delta$ adds at least
$(3/2)(.375-\gamma\delta)Y^3$ per direction. These are simultaneous
pointwise bounds with the same $\delta$, charged once at the site.

\end{proof}

\subsection{From rays to a site}
\begin{lemma}[Angular integration]\label{lem:ray-integration}
If $0<m\le .054$, then
\[
 s_i\mathcal L_i\ge\frac9{64}\,1.70\,m^4(1+2.45m).
\]
\end{lemma}
\begin{proof}
On a losing ray the gradient contributes at least half the radial
integral of Lemma~\ref{lem:losing-ray}, since $d\nu$ has radial
factor $3u^2$ and the gradient cost has factor $1/6$.
Lemma~\ref{lem:ray-background} supplies the background contribution
on the same ray whenever $\delta<.099$.

Put $A_0=1-3\delta$ and $t=m/A_0\in(0,1/3)$. Then
\[
 \int_{Y>0}Y^3\,d\xi=A_0^3 J_{\rm ang}(t),\qquad
 J_{\rm ang}(t)=\int_{(1-3t)^{1/3}}^1
      \left(\frac{1-(1-3t)/\xi^3}{3}\right)^3d\xi .
\]
The value and the first three derivatives vanish at zero.
Differentiating under the moving endpoint gives
$J_{\rm ang}^{(4)}(t)=6(1-3t)^{-11/3}\ge6(1+11t)$, whence
$J_{\rm ang}(t)\ge t^4(1+11t/5)/4$. The same integrand before cubing
is at least $t-1+\xi$ on $[1-t,1]$, giving
$\int_{Y>0}Y^4d\xi\ge m^5/(5A_0)$.

For $\delta<.138$ put $\gamma=27/8$. The coefficient of $(3/2)Y^3$ in the directional
energy is at least $1.275 A_0$. Indeed use $.9+.375-\gamma\delta$
for $\delta<.099$ and $.9$ for $.099\le\delta<.138$. The coefficient of $(3/2)Y^4$
is at least $.45$. Integrating with angular weight $d\xi/2$ gives
\[
 s_i\mathcal L_i\ge\frac9{64}\,1.70\,m^4(1+2.45m).
\]
Here $(.45/.75)(4/5)>.25\cdot1.70$. For $\delta\ge.138$
the original radial estimate gives the same conclusion since
$1/A_0>1.70$ and $2.2/A_0>2.45$.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:priced-overlap}]
For $m=0$ the cost $P_i$ vanishes. For $m>.054$ use
\eqref{eq:tangent-cap} since $m-H(9/64)m^4$ decreases from
less than $.02536$ on this range. For $0<m\le .054$ multiply
the polynomial in Lemma~\ref{lem:ray-integration} by $H$ to
obtain $P(m)$. It is
convex, and at $x=.033599$ one has $P'(x)>1$ and
$xP'(x)-P(x)<.02536$. The tangent proves the site bound.
Now repeat the summation of~\eqref{eq:tangent-cell}, using
only $P_i$ from each full overlap. The remaining scalar margin is
\[
 \frac{11}{150}-D_0-\frac{.78^2}{12\cdot19}-.02536
    > H\cdot1.44\cdot10^{-6}.
\]
This proves the claimed remainder. After discarding it use the
fixed-count approximation of \cite[Theorem S17]{Palsson} and
$\pi<3.141592654$ as in Section~\ref{sec:tangent-radius}.
\end{proof}

\section{Two geometric obstructions}\label{sec:obstructions}

Keep the normalization of Theorem~\ref{thm:priced-overlap}.

How much can be saved if one simply drops $R_*$? Let
$w_{X_i}=|\cdot-X_i|^{-1}-\phi_i$ and put
\[
 U=D((\rho-\beta)d\nu)+\mathbb E\sum_i\int\left(\beta\phi_i+
           \tfrac16|\nabla w_{X_i}|^2\right)d\nu .
\]
By~\cite[Lemmas S2--S4]{Palsson} the exact identity is
$c(D_{\rm phys}-V_{\rm phys})=U-\mathbb E(\sum_i\mathcal L_i+R_*)$
and $U\le .9I$. We first test this identity on a sequence of laws,
then test a proposed local inequality at a single site.

\begin{proposition}[Face-centered cubic packing]\label{prop:fcc-screen}
There are smooth finite laws for which
$(U-\mathbb E\sum_i\mathcal L_i)/(cI)$ tends to a limit
greater than $1.45018$.
\end{proposition}
\begin{proof}
Work first in a bulk of unit density in normalized coordinates.
Write $\phi(r)=1/r-3/2+r^2/2$ on the unit ball. A neighbor at
distance $2h$ removes the cap beyond its bisector. Its contribution is
\[
 \ell_0(h)=\frac32\int_h^1r(r-h)
   \left(\phi+\frac{(\phi')^2}{6}\right)dr
 =\frac{(1-h)^4(5+8h+2h^2)}{40h}\quad (0<h<1).
\]
The slice factor comes from the solid angle $2\pi(1-h/r)$.
Disjoint caps at one site can be summed.

For FCC with cell volume one in $\nu$, the conventional cube has
side $2\sqrt2 h$ and four sites, so $h^3=\pi/(3\sqrt2)$.
The twelve first neighbors have distinct unit directions with
pairwise inner product at most $1/2$. As $h>\sqrt3/2$, the caps
are disjoint, and the next half-distance is $\sqrt2 h>1$.
Hence the original overlap per site is exactly $12\ell_0(h)$.

With $.90469989<h<.90469991$ we get
$(.9-12\ell_0(h))/c>1.45018$ by cubing.

We give the finite-law passage to specify the scope of the barrier.
Adapt the common-shift construction of~\cite[Supplement, Sec.~S2.9]{Palsson}.
Take the lattice sites of a growing cube and the union of their
Voronoi cells. Translate them all by the same uniform point in the
centered cell and then by a common Gaussian of width $\sigma$.
The density is the smoothed indicator of the union, at most one,
and $I\to N$ as $\sigma\downarrow0$ for fixed cube.
All but $O(N^{2/3})$ sites start at least eight from the boundary.
The uniform shift has length at most $\sqrt2 h<1.3$ (the six axial
and twelve diagonal bisectors bound the cell). On Gaussian shifts
shorter than $1/2$, the density on the four-ball about each such
shifted site tends uniformly to one with its first derivatives.
A ball tangent at the site of radius at least two contains the
tangent two-ball along the same direction. Thus the residual vanishes
beyond two. Inside two, the radii of levels through one converge to
their uniform values, the backgrounds converge to one by the
surface-mean formula, and the screened gradients converge almost
everywhere. Near zero use the smooth ball mean, and on the remaining
annulus the derivatives are uniformly bounded.
The nearest site owns wherever the residual is positive.
Consequently the interior overlap terms converge by domination
to their cap sums.

For the original screen the one-site cost
$-E_1=\int\beta\phi_i\,d\nu+\|\nabla w_{X_i}\|_2^2/6$
converges there to $.9$, by the same argument and the exact Coulomb
tail outside two. Since
$\mathbb E\sum(-E_1)\le U\le .9I$ and $-E_1\ge0$, the cost of the
other sites and exceptional shifts is $O(N^{2/3})$ in the limit.
This also controls their original overlap by
$\mathcal L_i\le2(-E_1)+1/h$, using the squared gradient inequality outside
distance $h$ on nonowners. Choose $\sigma$ for each cube so the
interior and mass errors per site are below $1/N$ and the remaining
cost is $O(N^{2/3})$. Thus $U/N\to.9$ and
$\mathbb E\sum_i\mathcal L_i/N\to12\ell_0(h)$.
\end{proof}

\begin{proposition}[An icosahedral neighborhood]\label{prop:icosahedral-ceiling}
Let $v_i$ be the volume in $d\nu$ of the ordinary Voronoi cell in
site units, possibly clipped at any fixed radius. If for some
$\mu\ge0$ the inequality
\[
 s_i\mathcal L_i+\mu(v_i-1)\ge d
\]
holds at every site almost surely for all smooth positive Schwartz
densities and finite-repulsion laws of every fixed count, then
$d\le12\ell_0(569/625)<.000297$.
\end{proposition}
\begin{proof}
Put $b=569/625$.
Take one site at the origin and twelve at radius $2b$ along the
vertices of a regular icosahedron. Distinct unit directions have
dot product at most $1/\sqrt5$, so the twelve neighbors are
pairwise farther apart than $2b$. Take $\rho=1$ on a large ball about
the cluster. All thirteen scales are one and all nearest distances
are $2b$. The central cell lies in the regular dodecahedron of inradius $b$ cut
out by the twelve ordinary bisectors.

For unit inradius each face has apothem
$\tan(\tfrac12\arccos(1/\sqrt5))=(\sqrt5-1)/2$.
The face area is five times the squared apothem times $\tan(\pi/5)$.
Summing the pyramid volumes and normalizing gives
\[
 D=\frac{15(3-\sqrt5)\sqrt{5-2\sqrt5}}{2\pi},
 \qquad D b^3<1 .
\]
For the last inequality use $\sqrt5>2.2360679$,
$\sqrt{5-2\sqrt5}<.726543$ and $\pi>3.14159$.
Thus the packing contribution is nonpositive.

On the unit ball about the central particle the background is one
and the potential at radius $t$ is $1/t-3/2+t^2/2$. It vanishes
outside by nesting of the tangent balls. By the union bound, the
fraction of directions lost to the twelve sites is at most twelve
times $(1-b/t)_+/2$. For one such cap, direct integration gives
\[
 \begin{aligned}
 \frac14\int_b^1(1-b/t)(t^{-2}-2t+t^4)\,dt
   &=\frac{(1-b)^4(b^2+4b+10)}{80b},\\
 \frac32\int_b^1(t-b)(1-3t/2+t^3/2)\,dt
   &=\frac{3(1-b)^4(4+b)}{80}.
 \end{aligned}
\]
These are respectively the gradient and background contributions.

To realize the test under actual laws, dilate a positive Schwartz
function equal to one near zero so its integral against $\nu$ is
an integer $N$ tending to infinity. Sample the $N$ sites
independently with common law $\rho\,d\nu/N$. This gives the prescribed
density and finite mean repulsion. Require the first thirteen sites
to lie in small open balls around the specified positions and all
others outside radius five. The event has positive probability.
The twelve half-spaces remain uniformly bounded in intersection,
and their intersection volume is continuous by dominated convergence
off the limiting faces. Thus $v_i<1$ persists and the upper bounds
for the caps converge to $12\ell_0(b)$ as the open balls shrink.
Other sites only reduce the cell and cannot beat the central
potential in its unit ball. This proves the claimed ceiling.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{output/figures/shared-faces.png}
\caption{Why test the field at a face? In site units, (a) a
coordinate plane of the face-centered cubic packing cuts four
of the twelve disjoint caps at $h=(\pi/(3\sqrt2))^{1/3}$.
(b) A central section of the twelve icosahedral half-spaces at
$b=569/625$ crosses the unit circle, although the cell has volume
below one in $d\nu$. (c) At $h=.91$ the test cylinder straddles
the face (solid vertical segment) where the nearest site changes.
The sections are drawn from the formulas in
Propositions~\ref{prop:fcc-screen} and~\ref{prop:icosahedral-ceiling}
and Theorem~\ref{thm:midpoint-budget}. The examples give no
population estimate for general laws.}
\label{fig:shared-faces}
\end{figure}

The FCC example bounds the saving from overlap averaged over
actual configurations. The icosahedral example bounds a pointwise
test at a single site. Both leave the field energy $R_*$ available.

\section{Recovering field energy at shared faces}
\label{sec:midpoint-budget}

Figure~\ref{fig:shared-faces}(c) shows the region we will use.
The residual field has a surface charge where the nearest site
changes. A compact test detects it whatever the electric field
outside the test region. We combine the recovered energy with a
volume estimate so that no lower bound on the number of neighbors
is assumed.

\begin{theorem}[Field recovery at shared faces]\label{thm:midpoint-budget}
In the smooth setting of Theorem~\ref{thm:priced-overlap} use
coordinates $u=(y-X_i)/s_i$ separately at each site and
$z_i(u)=s_i^3\rho(X_i+s_i u)$. Call $i$ eligible if
\begin{enumerate}
\item all sites in $B(0,4)$ in these coordinates have pairwise
distances at least $1.8$,
\item $|z_i-1|\le\varepsilon=.00002$ on $B(0,2.5)$.
\end{enumerate}
Let $v_i$ be the $\nu$-volume of the ordinary Voronoi cell in these
coordinates clipped at radius $T=1.067$. Let $n_i$ count
neighbors within distance $1.822$ in those units. Define
\[
 G_i=.992\max\{.00051-.01015(v_i-1),\ .000086 n_i\}
            -\frac{(m_i-.02536)_+}{25000}.
\]
Replace negative $G_i$ by zero.
Then
\begin{equation}\label{eq:midpoint-return}
 c(D_{\rm phys}-V_{\rm phys})
 \le (.9-1.44\cdot10^{-6})I
      -\mathbb E\sum_{i\ {\rm eligible}} w_i G_i .
\end{equation}
In particular, if the expected sum of $w_i$ over eligible sites
with $v_i\le1$ is at least $.98 I$, the physical coefficient is
strictly below $1.45$. Alternatively it suffices to have expected
weight $.49 I$ or more with $n_i\ge12$ among eligible sites.
\end{theorem}

\noindent
The population conditions are diagnostic. For instance, the first
requires at least $98\%$ of the expected weight on small eligible
cells, with relative density variation at most $2\cdot10^{-5}$
throughout each specified neighborhood. We have no such estimate
for general laws.

\begin{proof}
For an eligible site consider each neighbor at distance $2h$,
$.9\le h\le T$. Work in the site's units. We first give a
directed cost for $h\le .96$.

\paragraph{A cylinder at the midpoint.}
Take cylindrical coordinates $(r,\theta,z)$ about the midpoint
with the two sites on the axis at $\pm h$. Put
\[
 u=1-h^2,\quad
 Q=\begin{cases}.367& h\le .93,\\ \sqrt u& .93<h\le .96,\end{cases}
 \qquad a=2Q/3,\quad
 f=(1-r^2/Q^2)_+(1-|z|/a)_+ .
\]
The support lies in the midpoint ball of radius $.45$.
No third site is within one of this cylinder. Indeed a third
site in the four-ball is at distance at least
$\sqrt{1.8^2-h^2}>1.45$ from the midpoint by averaging squared
distances. Sites outside the four-ball are farther still.
The nearer endpoint has distance $d=\sqrt{(h-|z|)^2+r^2}$
between $.655$ and one.

The cylinders for different unordered pairs have disjoint interiors,
even at different scales. If two intersect, work in the larger
scale. Their midpoints are within $.9$, so all four endpoints
lie within $.96+.9+.96<4$ of the eligible site at that scale.
If the pairs share an endpoint, the other two endpoints give
midpoint separation at least $.9$. Otherwise averaging the four
squared cross distances yields separation squared at least
$1.8^2-2(.96)^2>.9^2$. Charge each directed test half the
field integral on its cylinder. The two orientations of a single
pair may overlap, but their weights then sum to at most one.

Write $W$ in local potential units, so the normalized field energy
on this cylinder is multiplied by $w_i$ on returning to the
original coordinates. Set
\[
 M=\pi^{-1}\int\nabla W\cdot\nabla f\,dy,\qquad
 J=\pi^{-1}\int|\nabla f|^2\,dy=\frac{2Q^2}{3a}+\frac{4a}{3}
    =\frac{17Q}{9}.
\]
Cauchy--Schwarz gives a directed credit of $M^2/(16J)$.
For constant density one throughout the indicated ball, the
background is one and $p_*=\phi_0(d)=1/d-3/2+d^2/2$.
Inside each half-cylinder the Laplacians of the two potentials
in $W$ cancel. The jump of the normal derivative gives
\[
 -\Delta W=2h\big((h^2+r^2)^{-3/2}-1\big)\,dA_{\{z=0\}} .
\]
In particular the ideal pairing is
\[
 M_0=2h\int_0^{Q^2}(1-x/Q^2)
                  \big((h^2+x)^{-3/2}-1\big)\,dx .
\]
Taylor expansion in $u-x\ge0$ through degree two in the first
range and three in the second gives $M_0\ge I_h$, where
\[
 I_h=\begin{cases}
 3hQ^2(u/2-Q^2/6)+
 (15hQ^2/4)(u^2/2-uQ^2/3+Q^4/12),&h\le.93,\\
 hu^2(1+15u/16+7u^2/8),&h>.93.
 \end{cases}
\]
Both expressions exceed $.0057$ by $Q^2\le u$ and the endpoint
bounds in their respective ranges.

For the actual density, all balls of charge below one centered in
the cylinder have radius below $1.001$, so they lie in $B(0,2.5)$.
The background is at most $1+\varepsilon$ by the surface mean
formula of \cite[Lemma S2]{Palsson}. By comparing ball masses,
$p_*$ lies between the constant-density profiles for
$k=1\pm\varepsilon$. Their derivative in $k$ is
$-(k^{-2/3}-d^2)_+/2$, of magnitude below $.29$.
In the site-free cylinder
\[
 \pi M=-3\int\beta f\,dy+\int p_*\,d(\Delta f).
\]
Direct integration gives $\int f\,dy=\pi aQ^2/2$ and
$\|\Delta f\|_{\rm TV}/\pi=8a+2Q^2/a$ by including the wall,
middle disk and both end disks. Integration by parts follows by
smoothing $f$ since the potentials are locally Lipschitz there.
Thus $M\ge M_0-\varepsilon$ since
$3aQ^2/2+.29(8a+2Q^2/a)<1$.
The directed field credit is at least $.992 E_h$, with
\[
 E_h=\frac{I_h^2}{16J_h},\qquad
 J_h=\begin{cases}
   17Q/9,&h\le.93,\\
   17(u+.35^2)/(9\cdot .70),&h>.93 ,
 \end{cases}
\]
using $J_h\ge J$ and $(1-\varepsilon/.0057)^2>.992$.

\paragraph{Overlap on the same pair.}
For each direction crossing the bisector at radius $r_0<1/\alpha$,
where $\alpha=(1+\varepsilon)^{1/3}$, use the segment
$[r_0,1/\alpha]$. The losing potential $\phi$ is at least
$v(r)=\alpha\phi_0(\alpha r)$ by ball comparison. The level
background is at least $1-\varepsilon-\varepsilon^2/(1-\varepsilon)$
since its surface mean is at least $1-\varepsilon$ and the
norm of the first angular moment is at most $\varepsilon$.
These balls again lie inside $B(0,2.5)$. Hence the ray cost is
at least $(1-3\varepsilon)$ times
\[
 \int_{r_0}^{1/\alpha}
       \left(r^2\phi'^2/2+3(1+\varepsilon)r^2\phi\right)\,dr .
\]
Replacing $\phi$ by $v$ only decreases this expression. Expand
the square and integrate by parts using
$(r^2v')'=3(1+\varepsilon)r^2$, $v'(1/\alpha)=0$ and
$-r_0^2v'(r_0)(\phi-v)(r_0)\ge0$.
Different losing caps are disjoint since three sites in a unit
ball have some mutual distance at most $\sqrt3$ by the centroid
identity. Thus the directed overlap is at least
\[
 (1-3\varepsilon)\alpha L_{\alpha h}\ge .992 L_h,\qquad
 L_h=\frac{(1-h)^4(5+8h+2h^2)}{40h},
\]
by the cap integral of Proposition~\ref{prop:fcc-screen} and
$(1-\alpha h)/(1-h)\ge1-8\varepsilon$ for $h\le .96$.
For $.96<h\le T$ put $E_h=L_h=0$.

\paragraph{How many pairs must contribute.}
Write $\mu=.01015$, $V_h=(T-h)^2(2T+h)/4$ and
\[
 x_h=.5013-.587(h-.936)-1.5(h-.936)^2,\qquad
 A_h=x_h^2/4-x_h^4/48 .
\]
The removed volume at a single plane is $V_h$, giving
$v_i\ge T^3-\sum V_h$. Also $\sum A_h\le1$.
To see this take two neighbor directions of half-distances $h,k$,
$m=(h+k)/2$, $z=(h-k)^2/4<.007$. By the cosine law their
half-angle is at least
\[
 f(m,z)=\arcsin\sqrt{\frac{.45^2-z}{m^2-z}} .
\]
Here $|\partial_z f|=\sqrt{m^2-.45^2}/
(2(m^2-z)\sqrt{.45^2-z})<1.5$ using $m^2-z=hk\ge.81$.
The function $f(m,0)$ is convex with value above $.5014$
at $.936$ and slope there between $-.587$ and $-.585$
by the fifth-degree sine upper bound and squaring. Its tangent
dominates $.5013-.587(m-.936)$ on $[.9,T]$.
Hence $f(m,z)\ge(x_h+x_k)/2$. The disjoint angular caps of
radii $x_h$ have normalized areas $(1-\cos x_h)/2\ge A_h$.

The one-variable comparison is
\[
 B_h+L_h+E_h\ge0,\qquad
 B_h=\big(\mu(T^3-1)-.00051\big)A_h-\mu V_h .
\]
After clearing positive denominators, the three ranges of $h$
give polynomial inequalities. The coefficient bounds in
Appendix~\ref{app:face-arithmetic} verify all three, including
the one-sided limits at the breakpoints.

Summation gives $\sum(L_h+E_h)\ge .00051-\mu(v_i-1)$
since $\mu(T^3-1)>.00051$. On $[.9,.911]$ one also has
$E_h>.000063$ and $L_h>.000023$. For $I_h$ use $.9$ in the
prefactor and $1-.911^2$ in place of $u$ inside the Taylor
integral. For $L_h$ use the decreasing cap integral at $.911$.
Take the larger of the two lower bounds. Debit $P_i$ as in
Theorem~\ref{thm:priced-overlap}. The unspent overlap and the
directed field shares are separately nonnegative, so clipping
at zero is valid. This proves~\eqref{eq:midpoint-return}.
For $v_i\le1$, use $m_i\le(1-.9^3)/3$ to obtain $G_i>.000502$.
For $n_i\ge12$ the same comparison gives $G_i>.001019$.
Finally $1.44\cdot10^{-6}+\min(.98\cdot .000502,.49\cdot .001019)>.000492$
and $(.9-.000492)/c<1.45$ by cubing.
\end{proof}

In the sequence of Proposition~\ref{prop:fcc-screen} the interior
sites on the good shifts are eligible for sufficiently small $\sigma$.
Their twelve nearest neighbors have scaled distance tending to
$2h<1.822$ and the eligible weight with $n_i\ge12$, divided by $I$,
tends to one. Hence the physical coefficient is eventually below
$1.45$ although dropping the field fails even in the limit.

The central site in Proposition~\ref{prop:icosahedral-ceiling}
meets the volume test. For a realization with the four-ball
clearance one can keep all other sites outside radius five.
No compensation from distant sites is needed for this center.
The population condition in Theorem~\ref{thm:midpoint-budget}
is only sufficient. For instance, an isolated site has no
qualifying pairs and its clipped volume is $T^3$. Such cases
need other sources of saving.

\part{Fourier minorants for bounded density ranges}
\section{From constant backgrounds to fourfold variation}\label{sec:fourfold}

We return to the physical normalization of~\eqref{eq:energy}.
Here the count can fluctuate, with the same definition of indirect
energy using the expected sum over unordered pairs. We use a
positive definite minorant of the Coulomb kernel. This allows
scale choices that depend on the range of the density and a
comparison of differences at distinct spatial points.
The distinction from Section~\ref{sec:allocation} is that we keep
differences of density levels at two points together. Their signs
are correlated, a fact lost when the two endpoints are charged
separately. The argument is independent of the cell estimates.

\subsection{One scale}

The pointwise minorant and Fourier positivity conditions below
also underlie the jellium calculation of Generalised
Superintelligence~\cite[Theorem~1 and Result~2]{GSI}. At density one
they obtain $e_{\rm Jel}\ge-1.448178733$ in the thermodynamic
limit. Their finite-configuration estimate contains a boundary
term. For the expected indirect energy one can instead use the
same minorant directly, even when the particle count fluctuates.

Indeed, normalize $\rho$ to the indicator of a set of finite
measure. For a bounded continuous positive definite minorant
$f$ of $1/r$ with integrable deficit $w=1/r-f$, positivity
applied to the empirical measure minus its mean gives
\[
 -E_{\rm ind}\le \tfrac12 f(0)\int\rho
     +\tfrac12\int \rho(w*\rho)
 \le \tfrac12\left(f(0)+\int w\right)\int\rho^{4/3}.
\]
The diagonal has expectation $f(0)\int\rho$ before division by
two. With finite expected pair energy, the off-diagonal sum for
$f$ is integrable since it is bounded below by minus the diagonal
and above by the Coulomb sum. The second inequality uses
$0\le\rho\le1$ and $w\ge0$. In the notation of~\cite{GSI},
$(f(0)+\int w)/2=J(u)$ with $f=|\cdot|^{-1}*u$. Their certificate
expresses $u$ as a sum of convolution squares of signed radial
shell measures, so $f$ is positive definite by Coulomb positivity.
The shells have positive radii, hence $f$ is bounded and continuous,
and $w$ has compact support by Newton's theorem. Result~2
of~\cite{GSI} thus gives the coefficient $1.448178733$ for any
shape of the occupied set.

For $f=|\cdot|^{-1}*u$ with $u$ a radial signed measure of mass one
and finite second moment, $\widehat u\ge0$, $f(0)$ finite and
$w\ge0$, the same authors bound this coefficient from below by
$1.44800699488$~\cite[Theorem~4 and Result~5]{GSI}. The next
proposition improves the upper estimate by more than
$0.0000687$ within this family.

\begin{proposition}[Flat densities]\label{prop:flat-laguerre}
For a law on finite configurations with finite mean count
and nonzero intensity constant on its occupied set,
$-E_{\rm ind}<1.44811\int \rho^{4/3}$.
\end{proposition}
\begin{proof}
Normalize the density to one on the set. In this proof use Fourier
characters with $2\pi$ and put $x=\pi r^2$ on either side.
Use polynomials
\[
 D=105+840x+840x^2+224x^3+16x^4,\qquad
 U=558+740x+216x^2+16x^3 .
\]
For $T$ of gamma law with shape $1/2$ and rate one,
$D(-T)$ is orthogonal to cubics and
$U(x)=\mathbb E[(D(x)-D(-T))/(x+T)]$ by the gamma moments. Thus
\[
 \sqrt{\pi/x}\,e^x\operatorname{erfc}(\sqrt x)
 =\mathbb E( x+T)^{-1}
 =U(x)/D(x)+\mathbb E[D(-T)^2/(x+T)]/D(x)^2 .
\]
The first identity follows by Laplace integration.

Take $P=\sum_{j=0}^{19}a_j L_j^{1/2}(2x)$ and $Q$ given by
replacing $a_j$ with $(-1)^ja_j$. The verifier \path{certificate/laguerre.py}
solves the twenty rational equations imposing double zeros of
$U-DP$ and $1+xQ$ at $41/10,11,16,25,37$. Division by the
product of the five squared factors gives strictly positive
coefficients in both quotients. It also checks the transform of
$e^{-x}P$ directly using $-x\partial_x^2-\tfrac32\partial_x$
for multiplication by $\pi r^2$. Therefore
\[
 f(r)=\operatorname{erf}(\sqrt x)/r+e^{-x}P(x)\le 1/r,\qquad
 \widehat f=e^{-x}(1/x+Q(x))\ge0 .
\]
In particular $\widehat u=x\widehat f=e^{-x}(1+xQ(x))$ is radial,
nonnegative and Schwartz, with $\widehat u(0)=1$. Its inverse
transform therefore satisfies the moment assumptions above.
The first term of $f$ is the potential of a Gaussian. Thus
$f(0)=2+P(0)$ and $\int w=1-Q(0)$ by the transform at zero.
The preceding comparison gives the coefficient
$(3+P(0)-Q(0))/2<1.44811$ by exact arithmetic.
For a variable density the convolution estimate instead gives
$\int\rho(w*\rho)\le(\int w)\int\rho^2$.
\end{proof}

\subsection{Allowing a fourfold range of densities}

A single length scale gives the term $\int\rho^2$ above. We now
vary the scale, assigning to each site a convex combination of
two neighboring profiles. The mixed kernels must obey two different
positivity conditions. The first is pointwise in position space.
The second concerns a matrix in Fourier space and uses the order
of the density levels.

\begin{lemma}[Gaussian increments]\label{lem:gaussian-increments}
Let $u_i$ be finitely many nondecreasing real functions for which
$u_i(\rho)\in L^2$, and write $z=T^\top u(\rho)$ for a real matrix
$T$. Let $M$ be real symmetric and $\widehat W$ a bounded Hermitian
matrix function. Suppose that for $x=\pi|\xi|^2$ almost everywhere
\[
 B(x)=T(M-\widehat W(\xi))T^\top
      -\sum_\lambda H_\lambda(1-e^{-\lambda x})\succeq0 ,
\]
where the sum is finite, $\lambda>0$ and the symmetric matrices
$H_\lambda$ are entrywise nonnegative. Then
\[
 \int\widehat z^*\widehat W\widehat z\,d\xi\le\int z^\top Mz .
\]
\end{lemma}
\begin{proof}
Integrate the quadratic form of $B$ against the transform of
$u(\rho)$. Each term subtracted in $B$ has nonnegative integral.
Indeed, let $\gamma_\lambda$ be the Gaussian probability density
with transform $e^{-\lambda x}$ and
abbreviate $u_i(\rho)$ to $u_i$. Plancherel gives
\[
 \int (1-e^{-\lambda x})\overline{\widehat u_i}\widehat u_j\,d\xi
 =\tfrac12\iint \gamma_\lambda(y)
 (u_i(y+w)-u_i(w))(u_j(y+w)-u_j(w))\,dy\,dw\ge0 .
\]
Both differences have the sign of the same density increment
whenever they are nonzero. Multiplying by the entries of
$H_\lambda$ and summing proves the comparison.
\end{proof}

\begin{theorem}[Fourfold density range]\label{thm:fourfold}
Let a law on finite configurations have finite mean count and
intensity $\rho$, with $I=\int\rho^{4/3}>0$. If for some $a>0$
\[
 \rho(x)\in\{0\}\cup[a,4a]\quad\text{almost everywhere},
 \qquad\text{then}\qquad
 -E_{\rm ind}<1.449902 I .
\]
There is no condition on the geometry of the occupied set.
\end{theorem}
\begin{proof}
Dilation reduces to $a=1$. Assume finite expected pair energy.
Use seven knots $p_i$ and lengths $l_i$ given in increasing order
of density by
\begin{align*}
 10^5p&=(100000,125992,158740,200000,251984,317480,400000),\\
 10^5/l&=(103407,110445,117963,125992,134568,143727,153510).
\end{align*}
Define $z(p_i)=p_i e_i$, $z(0)=0$ and interpolate linearly.
With $p_0=0$ let the $i$th row of $T$ be the slope on
$[p_{i-1},p_i]$. Thus $z(p)=T^\top u(p)$ with
$u_i(p)=\min((p-p_{i-1})_+,p_i-p_{i-1})$. At a site of density
$p$ use weights $z(p)/p$. These are nonnegative and sum to one.
Sites in the vacuum occur with probability zero.

To apply the lemma we need a matrix of kernels $f_{ij}\le 1/r$
with positive semidefinite Fourier transform. We must also control
the cost of replacing the remaining interaction $W_{ij}=1/r-f_{ij}$
by a local quadratic form.

\paragraph{A common Gram matrix.}
Use $P,Q,D,U$ from Proposition~\ref{prop:flat-laguerre}. Let
$d(y)=\prod_h(1-y/h)$ over the five interpolation nodes $h$.
Choose a positive definite real symmetric matrix $G$ on indices
$0,\ldots,10$, vanishing between indices of opposite parity, with
\[
 d(y)^2\sum_{k,l=0}^{10}G_{kl}y^{(k+l)/2}=1+yQ(y).
\]
Appendix~\ref{app:fourfold} specifies $G$ and verifies positivity.
At $x=\pi|\xi|^2>0$ define
\[
 \widehat f_{ij}(\xi)=x^{-1}b_i(x)^\top G b_j(x),\qquad
 b_{i,k}(x)=e^{-l_i^2x/2}d(l_i^2x)(l_i\sqrt x)^k .
\]
This matrix is positive semidefinite and integrable in frequency.
For each pair put $t=(l_i^2+l_j^2)/2$, $Y=tx$ and write
$\widehat f_{ij}=e^{-Y}c_{ij}(Y)/x$. Here $c_{ij}$ is a polynomial
of degree at most twenty with constant term one. Set $y=\pi r^2/t$.
Fourier inversion gives
\[
 f_{ij}(r)=\frac{\operatorname{erf}(\sqrt y)}r+
 t^{-1/2}e^{-y}P_{ij}(y).
\]
Indeed the Gaussian polynomial paired with $P_{ij}$ is
$(c_{ij}(Y)-1)/Y$, checked by the differential recurrence above.
For $i=j$ we have $P_{ii}=P$. For every pair the polynomial
comparison $U-DP_{ij}\ge0$ in Appendix~\ref{app:fourfold}
gives $W_{ij}\ge0$ by the same estimate as for one scale.
The Gaussian tail gives integrability and
$\widehat W_{ij}(0)=t(1-c_{ij}'(0))$.

\paragraph{The local cost.}
Apply the nonnegative quadratic form for $f$ to the vector of
weighted site measures minus its mean $z(\rho)\,dx$. The pointwise
bound on each pair gives, with $F_{ij}=f_{ij}(0)/2$,
\[
 -E_{\rm ind}\le \int\frac{z^\top F z}{\rho}
 +\frac12\int \widehat z^*\widehat W\widehat z .
\]
The first term restores the exact diagonal and is zero in vacuum.
For unbounded counts first use the quadratic form sample by
sample. The mean profile terms are integrable since $f$ is bounded
and the mean count is finite. The weighted off-diagonal sum is
bounded above by the pair energy and below by minus the diagonal
by positivity, justifying expectation.

The same matrix $M=\widehat W(0)+L$ must work in the Fourier
comparison and in the local estimate. Appendix~\ref{app:fourfold}
verifies the hypothesis of Lemma~\ref{lem:gaussian-increments}
and, for $1\le p\le4$, the inequality
\[
 e(p)=z(p)^\top F z(p)/p+\tfrac12 z(p)^\top Mz(p)<1.449902 p^{4/3}.
\]
All clipped functions $u_i(\rho)$ belong to $L^2$ since $\rho$
is bounded and integrable. The lemma therefore bounds the gain by
$\int e(\rho)$, with $e(0)=0$. This proves the theorem.
\end{proof}

\section{Consequences and open questions}

The universal estimate of Theorem~\ref{thm:universal} and the
allocation floor leave a gap greater than $0.0762795$.
The separation in Theorem~\ref{thm:interval} locates a loss before
one chooses an allocation. Even the exact supremum $S(\mu)$ of the
direct-energy difference forces a coefficient above the ion-sphere
value. Optimizing the endpoint costs alone therefore cannot recover
the saving from screening.

\paragraph{How much does allocation itself cost?}
For a fixed profile, is the infimum of $2\pi A(h)$ over admissible
channels and heights equal to $S(\mu)$? A strict inequality would
identify a second loss, due to the requirement that the same height
work at every pair of scales. Even for a uniform ball the effect
of optimizing all neutral channels remains to be determined.
Theorem~\ref{thm:exact-ball} supplies the benchmark with none.
For finite shell profiles, \eqref{eq:density-dual} separates the
question for shell channels into two comparisons of suprema.

\paragraph{What can one gain from a single neighbor?}
The constants in the bisector calculation were chosen for
feasibility. The oscillation terms use more than $24963$ of the
available $H=25000$. Improving~\eqref{eq:tangent-rectangle} alone
would leave that constraint in place. A better choice of the
cutoff $B$ would change both estimates.

Section~\ref{sec:tangent-radius} uses the distance to the nearest
neighbor twice, to estimate the volume available to one site and
to locate a region of overlap. The resulting two scalar inequalities
alone cannot give a decrement of $4.07\cdot10^{-6}$. To go further
along this route requires additional information. The shared-face
tests use several directions and the electric field. Can the remaining
overlap and field energy pay for sites that fail both population
tests of Theorem~\ref{thm:midpoint-budget}?

\paragraph{What survives at large particle number?}
The diameter correction becomes small relative to $I$ for large
uniform balls. A bound closer to the body-centered cubic value
would require a saving that persists in the bulk. Can one control
overlap on several charge levels simultaneously, with a quantitative
gain even when the radii vary very little in space?

\appendix
\section{Directional channels and duality for shell allocations}\label{app:certificates}
\label{sec:pairwise}

We return to the physical coordinates of Section~\ref{sec:allocation}.
We now allow non-radial auxiliary measures. The argument requires
the pointwise inequality for every separation direction at one
common orientation. We use the finite shell profile of Section~\ref{sec:allocation}.
Write $K_0(a,b)=\sum_{ij}p_ip_j\delta(r_i/a,r_j/b)$ for the
channel-free kernel and $\nu^{(s)}$ for the image of a measure $\nu$
under $u\mapsto su$. For a finite positive measure $P$ on
$(0,\infty)^2$ define its weighted marginal by
\[
 M_P(E)=\iint [\mathbf1_E(a)b^{-3}+\mathbf1_E(b)a^{-3}]\,dP(a,b).
\]
We allow $P$ to approach either axis. In particular, a bound on the
scales from above will suffice for the Fourier calculation.

\begin{proposition}[Pointwise pairwise certificates]\label{prop:pairwise}
Let $\nu_1,\dots,\nu_n$ be compactly supported finite signed Borel measures
on $\mathbb R^3$ with bounded Coulomb potentials and charges
$m_k=\nu_k(\mathbb R^3)$; they need not be radial. For $a,b>0$, a unit vector $e$ and rotations $R,R'$ put
\[
 I_k(a,b;e,R,R')=\iint\frac{d(R\nu_k)^{(1/a)}(u)\,d(R'\nu_k)^{(1/b)}(v)}{|e+v-u|},
\]
where integrating first in $v$ gives the potential of the second copy,
assumed bounded and defined everywhere. The orientations $R$ and $R'$ may be fixed or
chosen from the density near each point. Let
$\mathcal O\subset SO(3)^2$ be the set of orientation pairs that can occur,
and assume it contains a pair $(R_0,R_0)$. Let $h$ be measurable with
$\int_0^\infty|h(a)|a^{-2}da<\infty$ and
\begin{equation}
 2\Big[K_0(a,b)+\sum_kI_k(a,b;e,R,R')\Big]\le\frac{h(a)}{b^3}+\frac{h(b)}{a^3}
 \qquad(a,b>0,\ e\in S^2,\ (R,R')\in\mathcal O).            \label{eq:pw}
\end{equation}
Then:
\begin{enumerate}
\item[(a)] $h\ge0$ everywhere;
\item[(b)] every channel is neutral, $m_k=0$;
\item[(c)] $A(h)\ge\iint 2K_0\,dP$ for every finite positive measure
 $P$ carried by $(0,T]^2$ for some $T<\infty$ with
 $M_P(da)\le a^{-2}da$ and
 \begin{equation}
 \iint\bar I_\nu\,dP\ge0\qquad
 \text{for every compactly supported neutral $\nu$ of bounded potential},
 \label{eq:P}
 \end{equation}
 where $\bar I_\nu(a,b)=\frac1{4\pi}\int_{S^2}I_\nu(a,b;e,1,1)\,de$;
\item[(d)] condition~\eqref{eq:P} is equivalent to
 $\iint\zeta_\gamma\,dP\ge0$ for every real $\gamma\in L^2(0,\infty)$,
 where $j_0(t)=\sin(t)/t$, $j_0(0)=1$, and
 \[
 \zeta_\gamma(a,b)=\frac2\pi\int_0^\infty j_0(\kappa)
       \gamma(\kappa/a)\gamma(\kappa/b)\,d\kappa .
 \]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) As $b\to0$ the copy at the second point spreads over a region of
diameter of order $1/b$, so $K_0(a,b)\to\sum_{ij}p_ip_j=1$, and
$|I_k(a,b;\cdot)|\le b\,|\nu_k|(\mathbb R^3)\sup|\nu_k*|\cdot|^{-1}|\to0$
because the potential of $\nu^{(1/b)}$ is $b$ times a rescaled copy of that of
$\nu$; the bracket in~\eqref{eq:pw} is therefore nonnegative for
small $b$. If $h(a)<0$, then \eqref{eq:pw} gives $b^3h(b)\ge-a^3h(a)>0$ for all
small $b$, so $h(b)b^{-2}\ge -a^3h(a)\,b^{-5}$ is not integrable at $0$.
(b) On the diagonal $a=b$, with $(R,R')=(R_0,R_0)$, $K_0(a,a)=0$ once
$a\ge2\max_ir_i$, while both copies shrink to points at unit distance, so
$I_k(a,a;e,R_0,R_0)\to m_k^2$ uniformly in $e$. If some $m_k\ne0$, then
$h(a)\ge\frac12\sum_km_k^2\,a^3$ for large $a$ and $A(h)=\infty$.
(c) Average~\eqref{eq:pw} over $e\in S^2$ at $(R,R')=(R_0,R_0)$; a common
rotation commutes with this average. Newton's theorem gives
\[
 \bar I_\nu(a,b)=\iint\min(1,|u/a-v/b|^{-1})\,d\nu(u)\,d\nu(v).
\]
The bound $1$ on the angular mean also holds before integration
against $|\nu|\otimes|\nu|$, justifying Fubini. Integrating the
averaged inequality against $P$, the right side is
$\int h\,dM_P\le A(h)$ by (a). Each averaged channel term gives a
nonnegative contribution by (b) and~\eqref{eq:P}.

(d) Write $\hat\nu(k)=\int e^{-ik\cdot u}d\nu(u)$. First suppose $\nu$
has a smooth compactly supported density. Fourier inversion and angular
averaging give
\[
 \bar I_\nu(a,b)=\frac{4\pi}{(2\pi)^3}
 \int_{\mathbb R^3}\frac{j_0(|k|)}{|k|^2}
 \hat\nu(k/a)\overline{\hat\nu(k/b)}\,dk .
\]
In a real orthonormal basis $Y_{\ell m}$ of spherical harmonics for
surface area measure, the plane-wave expansion gives
$\bar I_\nu=\sum_{\ell m}\zeta_{\gamma_{\ell m}}$, with
\[
 \gamma_{\ell m}(t)=\sqrt{4\pi}\int j_\ell(t|u|)Y_{\ell m}(\hat u)\,d\nu(u),
 \qquad
 \sum_{\ell m}\|\gamma_{\ell m}\|_2^2
 =\frac1{4\pi}\int\frac{|\hat\nu(k)|^2}{|k|^2}\,dk<\infty ,
\]
where $j_\ell$ are spherical Bessel functions. Indeed the factors
$(-i)^\ell$ cancel in the product and the norm identity is Parseval's
formula on the sphere. Cauchy--Schwarz gives
$|\zeta_\gamma(a,b)|\le(2/\pi)T\|\gamma\|_2^2$ on $(0,T]^2$.
We may therefore integrate the series termwise. Nonnegativity for
every $\gamma$ proves~\eqref{eq:P} for smooth channels. Convolving a
general channel with a smooth compactly supported radial approximate
identity preserves neutrality. The bounded continuous kernel in (c)
and the uniform total variation bound pass the result to the limit.

Conversely, test~\eqref{eq:P} on finite linear combinations of
$\sigma_r-\sigma_s$, $r,s>0$. Their radial Fourier profiles are the
corresponding combinations of $j_0(rt)-j_0(st)$. The formula for
$\zeta$ follows by the same smoothing, since the profiles are in
$L^2$ and the smoothing multipliers converge boundedly to one.
These differences have dense span. Indeed $\|j_0(s\,\cdot)\|_2\to0$
as $s\to\infty$, and $rj_0(rt)=\int_0^r\cos(ut)\,du$ is, up to
normalization, the cosine transform of $\mathbf1_{(0,r)}$.
Such indicators span a dense subspace and the normalized cosine
transform is unitary. The bilinear Cauchy--Schwarz bound above gives
continuity of the integrated quadratic form, completing the proof.
\end{proof}

\subsection{Why the scales must approach zero}

Let $A_T(\mu)$ be the supremum of $\int 2K_0\,dP$ in
Proposition~\ref{prop:pairwise}(c) for fixed $T$. A positive lower
cutoff on both scales would make this supremum zero.

\begin{proposition}[The lower scale boundary]\label{prop:pair-support}
The only finite positive measure with compact support in $(0,\infty)^2$
passing condition~\eqref{eq:P} is zero. It suffices to test differences
of two concentric sphere probabilities. Consequently the dual value
with this compact support restriction is zero for every profile.
\end{proposition}
\begin{proof}
Suppose $K=\operatorname{supp}P$ is nonempty and compact. Put
\[
 M=\max_K\max(a^{-1},b^{-1}),\qquad L=\max_K(a^{-1}+b^{-1}).
\]
At a maximizer for $M$ the other inverse scale is strictly positive,
so $L>M$. Choose $1/L<R<1/M$ and $0<r<\min(R,1/M-R)$.
The neutral channel $\nu=\sigma_R-\sigma_r$ has bounded potential.
For every $(a,b)\in K$, each shell pair involving $r$ has sum of
scaled radii at most $(R+r)M<1$, hence mutual potential one at unit
separation. Therefore
\[
 \bar I_\nu(a,b)=-\delta(R/a,R/b)\le0 .
\]
At a maximizer for $L$ the scaled radii sum to $RL>1$, so the
shell formula gives strict negativity. By continuity and the
definition of support the integral is strictly negative.
\end{proof}

The separating channel depends on the support. A fixed finite list
of tests need not exclude the same measure.

\paragraph{A nonzero test at arbitrarily small scales.}
For the ball $B$ of radius $T/2$, set
\[
 W_T(a)=\frac{|B\cap(B+ae)|}{|B|},\qquad
 \int g\,dP_T=\frac12\int_0^T g(a,a)\,aW_T(a)\,da .
\]
Then $M_{P_T}(da)=W_T(a)a^{-2}da$. Changing variables $\kappa=at$
in (d) yields
\[
 \int\zeta_\gamma\,dP_T
 =\frac1\pi\int_0^\infty\gamma(t)^2
    \left(\int_0^T a^2W_T(a)j_0(at)\,da\right)dt\ge0 .
\]
Indeed $4\pi$ times the inner integral is the Fourier transform
of $|B|^{-1}\mathbf1_B*\mathbf1_B$ at $te$, namely
$|\widehat{\mathbf1_B}(te)|^2/|B|$. Absolute convergence follows
from $|j_0|\le1$ and $\gamma\in L^2$. As $T\to\infty$, $W_T(a)\to1$,
so Lemma~\ref{lem:diagcost} and dominated convergence give
\[
 A(h)\ \ge\ \sup_{T>0} A_T(\mu)\ \ge\
 \lim_{T\to\infty}\int 2K_0\,dP_T
 =\int_0^\infty aK_0(a,a)\,da=\frac{M_2(\mu)}3 .
\]
For example, for one unit shell and $T\ge2$ the lens volume gives
$W_T(a)=1-3a/(2T)+a^3/(2T^3)$ on $[0,2]$. Thus
\[
 \int 2K_0\,dP_T=\int_0^2 a(1-a/2)^2W_T(a)\,da
 =\frac13-\frac{2}{5T}+\frac{16}{105T^3}.
\]
This weak duality argument gives the same moment obstruction even
for the non-radial channels of Proposition~\ref{prop:pairwise}.

\subsection{Strong duality for shell allocations}

Fix a finite shell probability profile $\mu$ with strictly positive
radii, as in Proposition~\ref{prop:pairwise}. Let $E_T=(0,T]$ for
$0<T<\infty$ and $E_\infty=(0,\infty)$. A shell channel is a finite
real linear combination $z$ of sphere probabilities at arbitrary
positive radii, with $z(\mathbb R^3)=0$. Write $I_z=\bar I_z$, since
we use the same orientation for the two copies and a radial channel
is invariant under rotations. Define $H_T$ to be the infimum of
$\int_{E_T}h(a)a^{-2}\,da$ over nonnegative measurable heights and
finite lists of shell channels, including the empty list, satisfying
\[
 2\left(K_0(a,b)+\sum_j I_{z_j}(a,b)\right)
 \le h(a)b^{-3}+h(b)a^{-3}\qquad(a,b\in E_T).
\]
The number and radii of the channels may depend on $T$.

\begin{theorem}[Upper scale cutoff and unrestricted shell duality]
\label{thm:cutoff-duality}
For finite $T$, $H_T=A_T(\mu)$ and the dual maximum is attained.
The infimum is unchanged if one allows the auxiliary measures and
orientations of Proposition~\ref{prop:pairwise}, requiring neutral
channels and the common orientation hypothesis.
For $T=\infty$ one has
\[
 H_\infty=\max_P\int 2K_0\,dP ,
\]
where $P$ ranges over locally finite positive Borel measures on
$(0,\infty)^2$ with $M_P(da)\le a^{-2}da$ and
$\int I_z\,dP\ge0$ for every shell channel. All these integrals are
absolutely convergent. No finite total mass or moment condition is
imposed on this last dual.
\end{theorem}
\begin{proof}
Write $X=[0,T]$, taking the compact extended interval when $T=\infty$.
Put
\[
 w(a)=\frac{a^2}{(1+a^2)^{3/4}},\qquad
 dm(a)=w(a)a^{-2}\,da,\qquad
 d(a,b)=w(a)b^{-3}+w(b)a^{-3}.
\]
The measure $m$ is finite with no endpoint atoms. First restrict to
$h=wu$ for $u\ge0$ continuous on $X$. Dividing the allocation by $d$
gives the positive linear operator
\[
 Lu(a,b)=\frac{a^3w(a)u(a)+b^3w(b)u(b)}{a^3w(a)+b^3w(b)}.
\]
It maps $C(X)$ to $C(X^2)$ and $L1=1$. At equal endpoints take the
common value by the weighted average formula. At a zero paired with
a positive scale take the positive scale's value, and at any pair
containing infinity take $u(\infty)$.

For $F=K_0$ or $I_z$, $2F/d$ extends continuously by zero to the
added endpoints in either variable ($0$ and, for $T=\infty$, $\infty$).
Indeed $F$ is bounded and continuous at positive
finite scales. It vanishes when both scales exceed twice the largest
radius in the relevant profile or channel, by the shell formula and
neutrality for $I_z$. For $a\le b$ the increasing function $w$ gives
$d\ge w(b)/a^3\ge w(a)/a^3$, which diverges as $a\downarrow0$.
For bounded $a$ and $b\to\infty$ the first lower bound diverges too.
In particular $|F|\le C_F d$, and $\int d\,dP=\int w\,dM_P\le m(X)$
for every measure obeying the marginal bound.

On the real space $C(X^2)$ put $J_z=2I_z/d$ and define
\[
 p(g)=\inf\left\{\int u\,dm:\ u\in C(X),\ u\ge0,\
                    Lu\ge g+\sum_j J_{z_j}\right\}.
\]
The finite sums form a convex cone since $J_{\sqrt t z}=tJ_z$ for
$t\ge0$. Thus $p$ is sublinear and monotone, with
$0\le p(g)\le m(X)\|g\|_\infty$ by constant majorants. At
$g_0=2K_0/d$ the Hahn--Banach theorem gives a linear functional
$\ell\le p$ with $\ell(g_0)=p(g_0)$. It is continuous by the norm
bound and positive since $p(-g)=0$ for $g\ge0$. Represent it by a
finite positive measure $Q$ on $X^2$. For $u\ge0$ continuous,
$\ell(Lu)\le\int u\,dm$, so $L^*Q\le m$. Also $p(-J_z)=0$ by
choosing the single channel $z$ and $u=0$, hence $\int J_z\,dQ\ge0$.

Restrict $Q$ to $E_T^2$ and set $dP=d^{-1}dQ$ there. Discarding
$X^2\setminus E_T^2$ does not change the objective or channel tests because
their normalized kernels vanish there. The weighted average formula
gives $w\,dM_P\le d(L^*Q)\le dm$ on $E_T$, proving the marginal
inequality. In particular $P$ is locally finite, and for finite $T$
it is finite since $1/d\le a^3/w(a)$ when $a\le b\le T$.
It satisfies every shell test and $\int 2K_0\,dP=p(g_0)$.
Conversely, for any such dual measure, integrate an admissible
allocation and use the channel tests to get
$\int 2K_0\,dP\le\int h\,dM_P\le\int_{E_T}h(a)a^{-2}\,da$.
Taking the infimum gives $\int 2K_0\,dP\le H_T\le p(g_0)$,
where the last inequality follows by restricting the heights to $wu$.
This proves equality and attainment on the measure side.

For finite $T$, the density of shell differences in the Fourier
test space and the bounded-scale estimate in the proof of
Proposition~\ref{prop:pairwise}(d) identify the shell tests with
the full positivity constraint. Averaging at the common orientation
therefore proves the same lower bound for the larger primal class.
It contains the shell certificates, giving equality. Neutrality is
imposed here since arbitrarily large diagonal scales are unavailable
in a truncated problem.
\end{proof}

\paragraph{Which dual measures come from densities?}
For the finite shell profile considered here,
\begin{equation}\label{eq:density-dual}
 \frac{S(\mu)}{2\pi}\le\sup_{T>0} A_T(\mu)\le H_\infty .
\end{equation}
The second inequality follows by restricting any allocation to
$E_T$. For the first take a bounded, compactly supported test density
$\rho$ with $I=\int\rho^{4/3}>0$. On $\{\rho(x)\rho(y)>0\}$ put
$s=|x-y|$ and push forward
\[
 \frac{\rho(x)\rho(y)}{8\pi I s}\,dx\,dy
 \quad\text{by}\quad (x,y)\longmapsto
 (s\rho(x)^{1/3},s\rho(y)^{1/3}).
\]
The resulting finite measure $P$ is carried by $E_T^2$ for some
finite $T$. For nonnegative measurable $h$, symmetry and polar
integration give
\[
 \int h\,dM_P\le\frac1{4\pi I}\int_{\rho(x)>0}\rho(x)
 \int_{\mathbb R^3}\frac{h(s\rho(x)^{1/3})}{s^4}\,dy\,dx
 =\int_0^\infty h(a)a^{-2}\,da .
\]
By the smearing identity in Theorem~\ref{thm:smear} at $\lambda=1$,
\[
 \int I_z\,dP=\frac{D(\bar z)}{4\pi I}\ge0,\qquad
 \int 2K_0\,dP=\frac{F_1(\rho)}{2\pi I}.
\]
Thus $P$ passes all shell tests, hence~\eqref{eq:P} by
Proposition~\ref{prop:pairwise}(d). For general test densities first
replace $\rho$ by $\min(\rho,n)\mathbf1_{B_n(0)}$. The power integrals
converge, and the integrand for $F_1$ is dominated by
$\rho(x)\rho(y)/(2s)$ since $0\le K_0\le1$. Dominated convergence
and the supremum in Section~\ref{sec:beyond} prove~\eqref{eq:density-dual}.

In particular Proposition~\ref{prop:pairwise}(c) gives
$2\pi A(h)\ge S(\mu)$ even for the directional certificates considered
there. Neither equality in~\eqref{eq:density-dual} follows from
duality. The first comparison would require densities to approach
the optimal dual value. For the second, truncating a dual measure
need not preserve the channel inequalities.

\section{An explicit height from ten slope bounds}\label{app:ten-nodes}
We use the kernel, polynomial pieces and derivatives of
Section~\ref{sec:ball}. Steps~1 and~2 also enter the analysis
of greedy partners in Sections~\ref{sec:greedy} and~\ref{sec:exact-ball}.

\begin{proof}[Proof of Proposition~\ref{prop:ball}]
Apply Lemma~\ref{lem:slope} with $a_0=8/9$. Let $\hat p$ interpolate
the values $U_s$ in Table~\ref{tab:ballnodes} linearly on $[a_0,2]$.
For $s>2$ set
\[
 \hat p(s)=3\bar\chi(s^2-4)+U_2,\qquad \bar\chi=0.0450863.
\]
Here $\bar\chi$ bounds $\chi$ on $[0,1]$. Indeed
$\chi'(b)=3b^2p(b)$, so $\chi$ peaks at $t_0=(\sqrt5-1)/2$
with value $(5\sqrt5-11)/4<\bar\chi$ by $\sqrt5<2.236069$.

\emph{Step 1. The diagonal range.}
For $0<b\le a\le8/9$ region II has $b\le8/17<t_0$, so
$\Psi_{ab}>0$ by~\eqref{eq:ballmixed}. In region III we need the
sign of $C$. On $[0,a]$ its endpoint values are $4a^3$ and $a^2P(a)$, where
$P(a)=a^4+4a^3-8a^2-8a+10$. Both are positive since
$P'\le-8$ on $[0,1]$ and $P(8/9)=10/6561$. For $a\ge1/3$
we have $C_{bb}=2(a+4)(1-a)[3(1-a)b-2a]\le0$, so the chord
suffices. For $a<1/3$ drop the cubic term to obtain
$C\ge4a^3+ab[10-8a-7a^2-2(a+4)b]>0$ using $b\le a$.

\emph{Step 2. Partners $1\le b\le s$.}
For $s>1$ the cubic $C(s,b)$ is convex in $b\ge0$ and
$C(s,1)=4-5s<0$. Thus $\Psi_a(s,b)$ can only decrease and then
increase while $w>0$, and vanishes when $w\le0$. Its upper bound
is the largest of zero and the two endpoint values.
At $b=1$ the slope is $3/20$. At $b=s\le2$ it is
$\tfrac3{80}s^5(2-s)^3(10+s-6s^2-s^3)$, equal to $3/20$ at
$s=1$. While positive, its logarithmic derivative is at most
$5-3-14/4<0$ since the last factor decreases from four with
derivative at most $-14$. Hence $\Psi_a(s,b)\le3/20<U_1\le\hat p(s)$.

\emph{Step 3. Partners $0<b<1$ at the nodes.}
For $8/9\le s\le2$ let $m(s)=\sup_{0<b<1}\Psi_a(s,b)$.
Even when $s<b$, the symmetric formula of region III applies
since $s\ge8/9>b/(1+b)$. Put $b_s=s/(1+s)$.
By~\eqref{eq:ballmixed} the sign of $\Psi_{ab}$ is that of
$S(s,b)=5s^2p(b)+b^3$ below $b_s$ and of $C(s,b)$ above.

On $[0,b_s]$ we have $S_b=-10s^2+3(5s^2+1)b^2<0$ since
$5s^2-20s-7<0$. On $[0,1]$ the polynomial $C(s,\cdot)$ has
$C(s,0)=4s^3>0>4-5s=C(s,1)$. For $s<1$ it is
concave since $3(1-s)b<2s$. For $s\ge1$ it is convex and
$C_b(s,1)=10s^2-27s+12<0$ by the endpoint values at $s=1,2$,
so it is decreasing. Each sign can thus change only from positive
to negative. Continuity of $\Psi_{ab}$ at $b_s$ gives a unique
sign change $b^*$ on $(0,1)$, yielding $m(s)=\Psi_a(s,b^*)$.

At $s=1$ the root is $4/5$ and $m(1)=69/400$. For every other
row of Table~\ref{tab:ballnodes}, substitute $\beta$ and
$\beta'=\beta+1/400$ into $C$ in region III or $S$ in region II.
Both endpoints lie in the stated region and the signs are $+,-$.
Thus
\[
 m(s)\le \Psi_a(s,\beta)+\frac1{400}
 \begin{cases}
  \tfrac95(\beta')^2 S(s,\beta),&\text{II},\\
  \tfrac9{40}\max\{w(s,\beta)^2,w(s,\beta')^2\}C(s,\beta),&\text{III}.
 \end{cases}
\]
Indeed the expressions in braces bound $\Psi_{ab}$ on the bracket
since $w$ is affine in $b$ and $S$ or $C$ decreases there.
For $s=8/9$ use $C_b(8/9,71/80)<0$ and concavity.
All comparisons use only rational substitution in the polynomials
of Lemma~\ref{lem:ballkernel} and their derivatives.
\begin{table}[ht]\centering\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}cccccc@{}}
\toprule
$s$ & region of $b^*$ & $b_s$ & $\beta$ & bound for $m(s)$ & $U_s$\\
\midrule
$\frac89$ & III & $\frac8{17}$ & $\frac{71}{80}$ & $0.155458$ & $0.1555$\\
$1$ & III & $\frac12$ & $b^*=\frac45$ & $0.1725$ & $0.1725$\\
$\frac98$ & III & $\frac9{17}$ & $\frac{147}{200}$ & $0.200498$ & $0.2005$\\
$\frac54$ & III & $\frac59$ & $\frac{139}{200}$ & $0.235713$ & $0.23575$\\
$\frac{11}8$ & III & $\frac{11}{19}$ & $\frac{67}{100}$ & $0.277091$ & $0.2771$\\
$\frac32$ & III & $\frac35$ & $\frac{261}{400}$ & $0.324012$ & $0.32405$\\
$\frac{13}8$ & III & $\frac{13}{21}$ & $\frac{257}{400}$ & $0.375995$ & $0.376$\\
$\frac74$ & III & $\frac7{11}$ & $\frac{51}{80}$ & $0.432659$ & $0.4327$\\
$\frac{15}8$ & II & $\frac{15}{23}$ & $\frac{127}{200}$ & $0.493692$ & $0.4937$\\
$2$ & II & $\frac23$ & $\frac{253}{400}$ & $0.559012$ & $0.55905$\\
\bottomrule
\end{tabular}
\caption{Upper bounds on the ball slopes. The fifth column rounds
the bound of Step~3 upwards, with the exact value at $s=1$.
The last column defines the interpolant.}\label{tab:ballnodes}
\end{table}

\emph{Step 4. Between and beyond the nodes.}
Fix $0<b<1$. By~\eqref{eq:ballconvex}, $\Psi_{aaa}$ is
nonnegative in region II since $\chi(b)=b^3(1-b)^2(b+2)/2$.
In region III, $b<w\le2b$ and the concave quadratic
$(b+5)w(3b-w)-6b^2$ equals $2b^2(b+2)$ at either endpoint.
Continuity of $\Psi_{aa}$ now makes $\Psi_a(\cdot,b)$ convex on
$[8/9,2]$. It lies below its chords, hence below $\hat p$.

For $s>2$, on $2/3\le b\le b_s$ we have $s(1-b)\ge b$ and
$b^2+b-1\ge1/9$, so $5s^2|p(b)|\ge 5sb/9>b^3$.
Thus $\Psi_{ab}<0$ there. On $[b_s,1]$, $C(s,\cdot)$ is convex
and negative at both ends by continuity of $\Psi_{ab}$ and
$C(s,1)<0$. It therefore suffices to bound the slope for $b\le2/3$.
There region II applies at both $2$ and $s$, so
\[
 \Psi_a(s,b)=\Psi_a(2,b)+3(s^2-4)\chi(b)
 \le U_2+3(s^2-4)\bar\chi=\hat p(s).
\]

\emph{Step 5. The cost.}
Lemma~\ref{lem:slope} gives a feasible height $h(a)=2f(a)/a^3$.
It is nonnegative and measurable. Integrating first in $a$ on
the part above $a_0$ gives
\[
 A(h)=\int_0^{8/9}a\,q(a)\,da+\frac{a_0^2q(a_0)}4+\frac12\int_{8/9}^\infty\frac{\hat p(s)}{s^4}\,ds .
\]
The first two terms are $33256096/215233605<0.154512$ and
$1450000/43046721<0.033685$. For consecutive nodes $x<y$,
\[
 \int_x^y \hat p(s)s^{-4}\,ds=
 \frac{(y-x)[U_x y(2y+x)+U_y x(2x+y)]}{6x^3y^3}.
\]
The nine integrals sum to less than $0.098508$. The tail integral
from $2$ to infinity equals $\bar\chi+U_2/24<0.068381$. Hence
$A(h)<0.154512+0.033685+\frac12(0.098508+0.068381)<0.27165$, and by
Theorem~\ref{thm:smear} with $D=\frac35$,
\[
 C_*^3\le\tfrac{27}2\pi\cdot\tfrac9{25}\cdot0.27165<4.14760<1.6067^3,
\]
using $\pi<3.141593$.
\end{proof}

\section{Exact arithmetic for allocation, screening and Fourier minorants}
\label{app:arithmetic}
The standalone verifier \path{certificate/bisector.py} is under
\path{anc/} in the arXiv source archive. Run the file with
assertions enabled and no arguments.
It checks the polynomial and numerical inequalities of the first
three subsections below and the five Bernstein bounds in
Appendix~\ref{app:variance}, including those of degrees $51$ and
$57$ used for Lemma~\ref{lem:riccati}. The table in
Appendix~\ref{app:ten-nodes}, the arithmetic in
Theorem~\ref{thm:strict-allocation-floor}, the constants in
Appendix~\ref{app:packing} and the closing comparison in
Section~\ref{sec:packing} are evaluated in the text, outside this
verifier. The last two subsections specify separate checks for
the annular test and the Fourier minorants.

\subsection{The uniform-ball kernel}
All finite decimals here denote exact rationals. We specify the
polynomial checks by rectangles and signs. Each asserted strict sign
on a rectangle is verified coefficient by coefficient in the tensor
Bernstein basis of the polynomial's separate degrees, with no
subdivision beyond the intervals listed in Section~\ref{sec:exact-ball}. On $[l,h]$ the coefficient
of index $k$ for the monomial $x^i$ at degree $n\ge i$ is
\[
 \sum_{j=0}^{\min(i,k)}
 \binom ij\frac{\binom kj}{\binom nj}l^{i-j}(h-l)^j .
\]
Indeed expand $(l+(h-l)z)^i$ and use the binomial identity for $z^j$
in degree $n$. Multiply the two univariate coefficients for a product
of monomials and sum linearly. Extremal coefficients bound the
polynomial since basis functions are nonnegative and sum to one.
At a fixed argument substitute its value before this check.

\subsection{The bisector integral}\label{app:bisector-arithmetic}
We use $F_r$, $h_0$, $D_0$, $A$, $B$ and $H$ from
Section~\ref{sec:tangent-radius} to prove~\eqref{eq:tangent-rectangle}.
The only parameters to cover are $0<r<1$ and $z\ge0$ with
$D_0+Az^2<h_0$. On each rectangle we bound the integral from
below and both terms on the right from above. Monotonicity and
directed rounding extend the comparison to every point of the
rectangle.

\emph{Covering the parameter region.} Use $400$
equal intervals for $r\in[0,1]$. At the lower endpoint take the
upper bound $\bar h$ for $h_0$. Skip if $\bar h\le D_0$.
Divide $[0,\sqrt{(\bar h-D_0)/A}]$ into eight equal intervals
after rounding the upper limit up. Use lower endpoints of $r,z$
on the right of~\eqref{eq:tangent-rectangle} and upper endpoints
on the left. If the lower bound on $H F_r$ already exceeds both
$\bar h$ and $4\tau^3/9$, it applies to all smaller $z$.

\emph{Bounding the integral.} Use $112$ equal subintervals on each
axis $\theta,a$. Omitting the first interval on each axis can only
decrease the integral. On $[t,T]\times[a,b]$ take the lower sum
\[
 \frac{\tau(1-b^4)a^3}{2\cdot112^2 T^5(B-a)^3}
 f(2r;(B-b)t,bt)\,
 (1-T^3-T^2\sqrt{(B-.85a)/a^3}\,z)_+^2 .
\]
The fraction increases with $\theta$ by scaling and decreases with
$a$ by coupling points of the small ball at the same relative
coordinates, as in~\cite[Section 5]{Kolli}. For $u-v<d<u+v$
the two caps give
\[
 f(d;u,v)=\frac{(u+v-d)^2(d^2+2d(u+v)-3(u-v)^2)}{16dv^3},
\]
with value one for $d\le u-v$ and zero for $d\ge u+v$.

\emph{Directed rounding.} Round the initial weight (the first fraction) down in units
$10^{-22}$. Round $1-T^3$ down, the coefficient of $z$ in
absolute value up, and the upper bounds for $z$ up in units
$10^{-12}$. For a rational radicand $P/Q$ use
$10^{-12}(1+\lfloor\sqrt{\lfloor10^{24}P/Q\rfloor}\rfloor)$
as an upper bound on its square root. Round the whole summand
down in units $10^{-70}$. The resulting lower sums verify
\eqref{eq:tangent-rectangle} by integer comparison.
For example, on $[.9325,.935]$ and the highest of the eight
$z$-intervals, the ratio of the certified lower sum for $HF_r$
to the upper bound on the right side lies between $1.02963$ and
$1.02964$. This measures the margin of the finite comparison.

\subsection{The shared-face estimate}\label{app:face-arithmetic}
Use the functions $B_h,L_h,E_h,I_h,J_h$ of
Section~\ref{sec:midpoint-budget}. The required sign is
$B_h+L_h+E_h\ge0$ for $.9\le h\le1.067$.
For reproducibility the table gives strict lower bounds for the
smallest Bernstein coefficient on each indicated interval, with
the formulas extended from its interior.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
interval & polynomial & degree & lower bound\\
\midrule
$[.9,.93]$ & $h(B_h+L_h+E_h)$ & 11 & $1.9\cdot10^{-7}$\\
$[.93,.96]$ in steps of $.01$ & $h(J_h(B_h+L_h)+I_h^2/16)$ & 19 & $8.5\cdot10^{-8}$\\
$[.96,T]$ & $B_h$ & 8 & $6.9\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}
For a polynomial $\sum c_j t^j$ after affine substitution to
$[0,1]$, take the minimum over $0\le k\le n$ of
$\sum_{j=0}^k c_j\binom{k}{j}/\binom{n}{j}$.
The exact check is in \path{certificate/bisector.py}.
Changing $.00051$ to $.00052$ fails at $h=.936$ for these choices.

\subsection{The annular supporting plane}\label{app:annular-check}

Use the notation of Section~\ref{sec:annuli}. With $T_j(z)=z_+^j/j!$
a $k$th primitive in $d$
of $t g_t(d)$ is
\[
 P_k(d)=-2tT_{k+1}(d)+
 \sum_j\frac{3p_j}{2a(b\beta_j)^2}
 \sum_{\epsilon,\sigma=\pm1}\epsilon\left[
 T_{k+4}(z)-\frac{\sigma}{b\beta_j}T_{k+5}(z)\right],
\]
where $z=d+\sigma b\beta_j+\epsilon at$.
Indeed $|d|=2T_1(d)-d$ and the linear terms cancel.
Averaging over the first shell takes an endpoint difference of
primitives divided by $2at$. The density of $hV$ is
$\frac{3}{2h^2}\sum_{\sigma=\pm1}
(T_1(z+\sigma h)-\sigma T_2(z+\sigma h)/h)$, giving the other
integration.
For $d=r-y$ the mixed primitive of $ry\,t g_t(r-y)$ is
$-ryP_2(d)-dP_3(d)+P_4(d)$ by differentiation. Evaluate at rectangle
corners, reversing the reflected endpoints. Split at the reference
radii and the zeros of the active affine arguments. On each of
188200 intervals $B$ has degree at most nine and $F_0$ is cubic.
The verifier \path{floor/annuli.py} integrates $F,G$ and the
prefix polynomial exactly and checks nonnegative degree-twelve
Bernstein coefficients of the prefix slack for $L=.75930$.
It gives $F>.22909088$ and $G>.45968219$.

\subsection{The fourfold density range}\label{app:fourfold}

We give the rational checks for Theorem~\ref{thm:fourfold}.
The data and computations in this subsection are in
\path{certificate/fourfold.py}.

\paragraph{The mixed kernels.}
The 25 upper off-diagonal entries of matching parity are the integers
\texttt{GRAM\_DATA} in \path{certificate/fourfold.py}, in lexicographic
order, divided by $2\cdot10^{14}$. Coefficient comparison fixes the
diagonal. The verifier checks the identity and positive elimination
pivots by rational arithmetic.
For $i=j$ we have $P_{ii}=P$. For every other pair the verifier
checks $U-DP_{ij}\ge0$ by degree 23 Bernstein coefficients on
each unit interval up to 60, subdividing $[4,5]$ into tenths,
then by nonnegative coefficients in $y-60$.

\paragraph{The local comparison.}
Set $M=\widehat W(0)+L$ with
\[
 10^8 L=\operatorname{diag}(23571,88949,111774,106032,82097,47607,8099).
\]
For $1\le p\le4$ the verifier checks
\[
 e(p)=z(p)^\top F z(p)/p+\tfrac12 z(p)^\top Mz(p)<1.449902 p^{4/3}.
\]
It replaces $F_{ij}=(2+P_{ij}(0))/(2\sqrt t)$ by an upper bound
within $10^{-15}$ by integer square root. With this replacement,
on each interval $z=ps+h$ the two second derivatives are
$2h^\top Fh/p^3$ and $s^\top Ms$, both nonnegative by direct
comparison. Divide each interval into 256 equal parts. At both
endpoints $p$ of each part with midpoint $m$, the upper cost lies
below $1.449902\,m^{1/3}(4p-m)/3$ by cubing. Convexity compares the
chord to this tangent throughout.

\paragraph{Using the order of the levels.}
For each rate $\lambda$ in
$.05,\allowbreak .15,\allowbreak .25,\allowbreak .35,\allowbreak .45,\allowbreak .60,\allowbreak .80,\allowbreak 1.10,\allowbreak 1.30,\allowbreak 1.50$ take $H_\lambda$
symmetric with zero diagonal and nonnegative entries given by
\texttt{GAUSSIANS} divided by $10^8$ (zero-based pairs, rates in
hundredths, omitted entries zero). For these matrices we verify
\[
 B(x)=T(M-\widehat W(\xi))T^\top
        -\sum_\lambda H_\lambda(1-e^{-\lambda x})\succeq0.
\]

\paragraph{Verification for all frequencies.}
Write $E$ for the matrix of ones and
$J=TMT^\top-\sum H_\lambda$. The coefficient of $x^n$ in
$xe^{2x}B(x)$ multiplied by $n!/2^n$ vanishes for $n=0$, equals
$TLT^\top/2$ for $n=1$, and otherwise is
\begin{align*}
 C_n&=\tfrac n2\left[J+\sum_\lambda H_\lambda(1-\lambda/2)^{n-1}\right]
      -E+TA_nT^\top,\\
 (A_n)_{ij}&=(1-t/2)^n\sum_{k=0}^{\min(20,n)}
 \frac{n!}{(n-k)!}\left(\frac{t}{2-t}\right)^k [Y^k]c_{ij}(Y).
\end{align*}
For $2\le n\le767$ round the entries of $A_n$ and then of the
assembled matrix down to multiples of $10^{-14}$. Each row of $T$
has absolute sum below nine, so the operator error is at most
$7(81+1)10^{-14}$. Subtract $10^{-9}$ times the identity and check
positive pivots. Finally $J-E/384\succ .009\,{\rm Id}$,
$.42\le t\le1$, $|[Y^k]c_{ij}|\le1$ and the entries of
$\sum H_\lambda$ are at most one. For $n\ge768$ this gives
\[
 \|C_n-nJ/2+E\|\le
 7\cdot81\cdot21 n^{20}(.79)^{n-20}
 +7(n/2)(.975)^{n-1}<.001
\]
by checking the first value and the ratios. The leading term
$nJ/2-E$ dominates this error. The series converges everywhere,
proving the matrix assertion at every frequency.

\section{Variance and excess counts}\label{app:variance}
\subsection{The integrated charge comparison}
We use the level quantities of Section~\ref{sec:screen}. In
particular $M$ is the expression in $B,B',B''$ preceding
Lemma~\ref{lem:complete}, and $Z$ is the vector field of
Proposition~\ref{prop:screen-inputs}.

\begin{proof}[Proof of Lemma~\ref{lem:riccati}]
\emph{The cost of a derivative.}
Put $V_0(t)=M(t)t^{-2/3}$, $g_t=|\nabla r_t|$ and
$X_t=|Z'(t)|=(2/3)q_t^2 g_t$. We have $\int X_t^2d\nu\le M(t)$.
To exploit the decrease of $V_0$, let $p=\bar\rho_t/(tq_t^3)$,
the ratio of surface to volume means. In~\eqref{eq:level-monotone}
insert the formulas for $B',B'''$ and the lower bound
$B\ge t^2\int q_t^4p^2(1-g_t^2)d\nu$ from~\eqref{eq:level-moments}.
This yields
\begin{align}
 -V_0'(t)&\ge \tfrac{16}{27}t^{-5/3}\int q_t^4
 \frac{g_t^2+(1-g_t^2)(p-1)^2(2p+1)}{p}\,d\nu \notag\\
 &\ge \tfrac43 t^{-5/3}\int X_t^2 d_t\,d\nu ,\label{eq:schur-deriv}
\end{align}
where, writing $\gamma=g_t^2$, we take
\[
 d_t=\max\left(1-\frac{\gamma}{12(1-\gamma)},\,
 \min\left(0.9,\frac{15(1-\gamma)}7\right)\right).
\]
Indeed the fraction in the first line is at least $\gamma$ if
$p\le1$. For $p=1+h>1$ subtract $p\gamma$ from the numerator to
get at least $3(1-\gamma)h^2-\gamma h\ge-\gamma^2/[12(1-\gamma)]$.
To obtain the second branch, put $\delta=\min(0.9,15(1-\gamma)/7)$.
Subtract $p\gamma\delta$ instead and complete the square to obtain
at least $\gamma[1-\delta-\delta^2\gamma/(12(1-\gamma))]$.
The bracket is positive at its minimum $1-\gamma=0.42$, by
differentiation on the two branches.

\emph{A single comparison for each charge.}
Express $\mathcal V$ as half the expected squared norm of the
difference of the fields at two independent charges. Integrate the
field derivatives between these charges. For $s<t$ the probability
of straddling both levels in one prescribed order is $F(s)\bar F(t)$.
Bounding the inner product by $\int X_sX_t\,d\nu$ gives
\[
 \mathcal V\le\int_0^1\!\int 2F(s)X_sY_s\,d\nu\,ds,\qquad
 Y_s=\int_s^1\bar F(t)X_t\,dt .
\]
Write $z=s^{1/3}$ and let $\overline X_s=Y_s/b(s)$, where
\[
 b(s)=\int_s^1\bar F(t)\,dt=(1-z)^3 b_0(z),\qquad
 b_0(z)=(1+3z+6z^2+2z^3)/8 .
\]
The radii grow with charge, so $X_t\le (2/3)q_s^2$ for $t\ge s$.
Thus $X_s\ge g_s\overline X_s$. This comparison is particularly
useful where $g_s$ approaches one and $d_s$ becomes small.

\emph{Completing the square.}
To produce a negative term in $\overline X_s^2$, subtract the
integral of $(kY_s^2)'$ with an increasing multiplier $k$.
Choose $k$ so that the resulting coefficients satisfy $0<2a<P$
and the two integral inequalities verified below. We use
\begin{align*}
 \ell(z)&=1.96-1.85z+0.31z^2+1.3z^3-0.4z^4-1.14z^{20},\\
 k(s)&=z^4\ell(z)/(1-z)^2,\qquad
 h(z)=((4-2z)\ell(z)+z(1-z)\ell'(z))/3,\\
 P(z)&=(F(s)+k(s)\bar F(s))/z=(3-z^2)/2+z^3(1+z/2)\ell(z),\\
 a(z)&=k'(s)b(s)/z=b_0(z)h(z).
\end{align*}
Since $Y'_s=-\bar F(s)X_s$ and $k'(s)=zh(z)/(1-z)^3$, this gives
\[
 \mathcal V\le\int_0^1\!\int zb(s)
 (2P X_s\overline X_s-a\overline X_s^2)\,d\nu\,ds .
\]
Indeed $\|X_s\|_2=O(s^{-2/3})$ by Lemma~\ref{lem:complete}, so
$\|Y_s\|_2=O(1)$ at zero and $O((1-z)^3)$ at one.
These estimates justify absolute integration and give zero
boundary contributions.

We claim
\[
 2P X_s\overline X_s-a\overline X_s^2\le (2P-a)X_s^2+
 \frac{(P-a)^2}{0.96a}d_s X_s^2 .
\]
For $X_s=0$ this is immediate. Otherwise set $v=\overline X_s/X_s$
and $r=a/P$. For $v\le1$ the first term suffices. For $v>1$ we need
$d_s\ge 0.96[1-((1-rv)/(1-r))^2]$. If $g_s\le0.55$, use $d_s\ge0.96$.
Otherwise $v\le1/g_s<2$, so $r\le1/2$ bounds the right side by
$0.96[1-(2-1/g_s)^2]$. This is below $0.94$ on $[0.55,4/7]$,
where $d_s>0.94$. On $[4/7,1)$ it is at most $0.9$ and at most
$15(1-g_s^2)/7$, since $(3g-1)/(g^2(1+g))\le2$ there.
Indeed $2g^2+2g^3-3g+1$ is positive at $4/7$ and increasing.

\emph{The remaining gradient term.}
Allocate a fraction $\alpha=199/200$ of $J$ to the variance.
The first term in the claim is controlled by $M(s)=s^{2/3}V_0(s)$,
the second by $-V_0'(s)$ via~\eqref{eq:schur-deriv}. To combine
these bounds define
\begin{align*}
 R(s)&=\int_0^s
 \big(\alpha W(t)-t^{1/3}b(t)(2P(t^{1/3})-a(t^{1/3}))\big)t^{2/3}\,dt,\\
 T(s)&=\frac{3z^6(1-z)^3(P(z)-a(z))^2}{4\cdot0.96h(z)} .
\end{align*}
By~\eqref{eq:variance-weight} and integration by parts,
\begin{align*}
 \tfrac83\alpha J-\mathcal V
 &\ge\int_0^1 \big(R' V_0+T V_0'\big)\,ds\\
 &=R(1)V_0(1-)+\int_0^1(R-T)(-V_0')\,ds .
\end{align*}
Indeed $R=O(s^2)$ at zero and $s^2 V_0(s)\to0$ by monotonicity and
$\int_0^1sV_0(s)\,ds<\infty$ from~\eqref{eq:variance-weight}.

We verify that $R-T\ge0$ everywhere and $R-T\ge0.00144$ for
$s\ge0.995^3$. For each polynomial $p$ in $z$ in the table
(with $s=z^3$), expand $p(l+(h_1-l)x)=\sum q_jx^j$.
The last column bounds the minimum Bernstein coefficient
$\min_{0\le i\le n}\sum_{j=0}^i q_j\binom ij/\binom nj$
strictly from below. This also bounds the polynomial from below
since the binomial weights $\binom ni x^i(1-x)^{n-i}$ on $[0,1]$
sum to one and their average of $\binom ij/\binom nj$ is $x^j$.
\[
\begin{array}{lccr}
 p &[l,h_1]& n &\text{lower bound}\\ \hline
 h &[0,1]&21&0.119\\
 P-2a &[0,1/2]&24&0.30\\
 P-2a &[1/2,1]&24&0.048\\
 0.96h(R-T)/z^6 &[0,1]&51&0.000065\\
 0.96h(R-T-0.00144)&[0.995,1]&57&1.59\cdot10^{-8}
\end{array}
\]
To reproduce the last two rows expand
$\alpha W(z^3)/z-b(z^3)(2P(z)-a(z))$ and replace each
$z^i$ by $3z^{i+6}/(i+6)$ to form $R(z^3)$.

Since $T(1)=0$, keeping the endpoint and integrating over $[u,1)$
gives $\tfrac83\alpha J-\mathcal V\ge0.00144 V_0(u)$.
Now $V_0(u)\ge4 E_u/(9u^{2/3})$. Substitution in~\eqref{eq:screen-start}
gives the stated estimate, leaving $J/200$ available for the
overlap comparison in Section~\ref{sec:packing}.
\end{proof}

\subsection{The cost of excess sites}\label{app:excess}
We return to Section~\ref{sec:packing}, with $u=.987$,
$\lambda=1-u$, $b=1.02$, $\delta=2.52\cdot10^{-8}$ and
$\sigma^2=E/A$. The weighted excess $H$ counts all sites in the
observation ball except the nearest one when the ball is nonempty.

\begin{proof}[Proof of Lemma~\ref{lem:shell-overlap}]
\emph{The cost on a shell.}
For a site at $x$ put $d=|y-x|$, $e=(y-x)/d$, $t=Q(y,d)$,
$f(t)=F'(t)$ and $g(t)=1-F(t)$. For $0<t<1$,
\[
 -d^2\nabla\phi=g(t)e+3f(t)\mathcal H,\qquad
 \mathcal H=d^3\bar\rho_t(e-\nabla r_t),\qquad g(t)+3tf(t)=1-t .
\]
Indeed $\partial_d Q=3d^2\bar\rho_t$ and the center derivative is
$-(\partial_d Q)\nabla r_t$. At fixed $y$ the expected sum over sites
uses $\rho(x)d\nu(x)$, which in polar coordinates becomes $dt$ times
the angular law with density $\rho(y-r_t e)/\bar\rho_t$ relative to
uniform directions. Its mean direction is $\nabla r_t$ by the divergence
theorem. Denote angular expectation by brackets. Then
\begin{align}
 \int q_t^4\langle|\mathcal H-te|^2\rangle\,d\nu
 &=\int r_t^2\bar\rho_t S_t\,d\nu-3tB'+t^2 A_t
 \le \tfrac94 t^2M(t).\label{eq:shell-square}
\end{align}
Here the cross term uses $B'=\frac23\int q_t S_t\,d\nu$.
By~\eqref{eq:level-moments}, we may bound the first integral by $B(t)$ and
use $A_t=-9B''/2$ in the definition of $M$.
The component in direction $e$ gives $d^2|\nabla\phi|\ge g(t)$,
and $g(t)\ge(1-t)^2/6$ by $g''(t)\ge1/3$ and $g(1)=g'(1)=0$.

\emph{Comparison with the constant-density field.}
For constant density $\mathcal H=te$ and $d^2|\nabla\phi|=1-t$.
We charge deviations from this value to~\eqref{eq:shell-square}.
At level $s<u$ put $h=1-s$, $g=1-F(s)$ and
$a=|y-x_i|^2|\nabla\phi_i|$. We have $a\ge g\ge h^2/6$.
For $a<\lambda/\sqrt b$, maximize
$(\lambda^2-ba^2)(h-g)^2/(h-a)^2$ by first replacing $g$ by $h^2/6$
and then optimizing over $a\ge h^2/6$. The derivative has the
sign of $\lambda^2-bah$. Evaluating at $\lambda^2/(bh)$ or at the left
endpoint gives the upper bound
\[
 W_*(h)=
 \begin{cases}
 \lambda^2(1-h/6)^2/(1-\lambda^2/(bh^2)), & bh^3<6\lambda^2,\\
 (\lambda^2-bh^4/36)_+, & bh^3\ge6\lambda^2 .
 \end{cases}
\]
At fixed $y$ the potential $(1-F(Q(y,d)))/d$ decreases strictly
with $d$ while positive. Thus if $N_u(y)>0$ the owner is counted.
On each counted nonowner use
$\lambda^2\le ba^2+W_*(h)(h-a)^2/(h-g)^2$, valid also when
$ba^2\ge\lambda^2$. After division by $6|y-x_i|^4$, the first
term is paid by $bL$. Extend the second to all sites and use the
reverse triangle inequality
$|h-a|\le3f(s)|\mathcal H-se|$. There are $(N_u-1)_+$ counted
nonowners, each with $|y-x_i|^{-4}\ge q^4$.
Since $h-g=3sf(s)$, the shell identity~\eqref{eq:shell-square}
cancels the denominator and gives
\[
 \lambda^2H/6\le b\mathbb E L+
 \tfrac38\int_0^u W_*(1-s)M(s)\,ds
 \le b\mathbb E L+0.0041J .
\]
For the last inequality use $M(s)\le(616/3)s^{-4/3}J$
from~\eqref{eq:level-weight}.
Write $a_0=\lambda/\sqrt b$.
On $[\lambda,0.28]$, $(1-h)^{-4/3}\le1+2h$ by convexity and
the endpoint bounds, and $W_*$ vanishes thereafter. Up to $0.1$
use the unconstrained maximum to bound $W_*/\lambda^2$ by
$1+a_0^2/(h^2-a_0^2)$. Its integral against $(1+2h)\,dh$ is at most
\[
 [h+h^2]_\lambda^{0.1}+0.6a_0\log\frac{\lambda+a_0}{\lambda-a_0}<0.144 ,
\]
since the ratio is below $202<e^6$. From $0.1$ to $0.28$ the
second branch applies and $W_*/\lambda^2\le1-(h/0.28)^4$,
whose integral with the same weight is below $0.167$.
Thus $77\lambda^2(0.144+0.167)<0.0041$ as required.

By Lemma~\ref{lem:complete}, $E\le462u^{-4/3}J<475J$ if $J>0$,
and $E=0$ otherwise. Thus $(0.005-0.0041/b)J\ge0.000002 E$,
giving~\eqref{eq:screen-budget}. If $\mathcal B<\delta I$, then
\[
 A\ge u^{-4/3}(1-200\delta\cdot1078/9)I>1.0169I,\qquad
 (0.000242+0.005/475)E<\delta I .
\]
Division by $A$ gives the bound on $\sigma$, and
$80H/(uA)<480b\delta/(1.0169u\lambda^2)<0.073$.
\end{proof}

\section{Packing at a varying observation radius}\label{app:packing}
We prove Proposition~\ref{prop:forced-overlap}. Keep the notation
of Section~\ref{sec:packing}. We first construct the radial weight
at unit scale, then estimate the effect of replacing that scale by
the local radius. Finally we use the cap in Figure~\ref{fig:screening}
to recover the volume lost to close neighbors.

\subsection{A packing weight for separated sites}

For a family of sites separated by at least two, we seek a radial
weight whose translates sum to at most one. The baseline weight
$(1-r^2/2)_+$ has this property by the squared norm estimate below. To increase its integral we
extend its support beyond $\sqrt2$, and use reflection to keep the
two-site constraint sharp. This requires controlling up to six sites
simultaneously.

\begin{lemma}[Six-site packing inequality]\label{lem:six-pack}
Let $\epsilon=0.06$, $R=\sqrt{2+2\epsilon}$. For $1\le r<R$ take
\[
 U(r)=y+1.10(1/4-y)_+^2,\qquad y=1-r^2/2 .
\]
Put $U=0$ at and beyond $R$, $U=1$ below $2-R$, and
$U(r)=1-U(2-r)$ for $2-R<r<1$, using the right limit at $2-R$.
For any finite family of vectors $v_i$ in three dimensions at pairwise
distances at least two, $\sum_i U(|v_i|)\le1$.
\end{lemma}
\begin{proof}
The weight is nonincreasing, since $2(1.10)(0.25+\epsilon)<1$.
For $r<1$ its excess over $y$ lies between zero and $(1-r)^2$.
On the reflected part this uses concavity of
$1-r-\sqrt{1.10}((2-r)^2/2-0.75)$ and positivity at $2-R$ and
$2-\sqrt{1.5}$. Below $2-R$ use $r^2/2\le(1-r)^2$.
Keep only the $n$ active vectors, those with $r_i=|v_i|<R$. For $n\le2$ use monotonicity and
reflection. Write $y_i=1-r_i^2/2$. We have
$v_i\cdot v_j\le-y_i-y_j<2\epsilon$ for distinct indices.

\emph{Three and four sites.}
For nonnegative $a_i$ summing to one, expansion of
$|\sum a_iv_i|^2$ gives $\sum a_i y_i\le\sum a_i^2$.
Taking first $a_i=1/n$ and then $a_i=y_i/2+(1+\Delta)/(2n)$
with $\Delta=1-\sum_i y_i\ge0$ yields
$n\sum_i(y_i-1/n)^2\le(4+\Delta)\Delta$.
At most one radius $r$ is below one. If it exists, projecting the
remaining vectors onto the direction opposite to this vector gives
\[
 (n-1)(1.88-r^2)/(2r)\le\sqrt{(n-1)(2+2\epsilon(n-1))}.
\]
Thus $r>0.673$ for $n=3$ and $r>0.746$ for $n=4$.
For three sites each excess is below $0.107$ and at most
$0.684(y_i-1/3)^2$. For the outer radii use
$1.10(0.31/(1/3+0.06))^2<0.684$. For the inner radius compare
$1-r$ to $\sqrt{0.684}(2/3-r^2/2)$ at $0.673,1$ and use concavity.
Failure implies $\Delta<0.321$, contradicting $0.684(4+0.321)<3$.

For four sites put $p_i=(1/4-y_i)_+$, $z_i=(y_i-1/4)_+$,
$P=\sum p_i^2$, $Z=\sum z_i^2$, $s=\sum p_i$.
Then $P+Z\le\Delta+\Delta^2/4$. Without an inner radius,
failure implies $\Delta<1.10P\le0.341s$, so $\sum z_i>0.659s$.
At most three $z_i$ are positive since $P>0$. Hence
$Z\ge0.659^2s^2/3>0.1P+\Delta^2/4$, a contradiction.
With an inner radius its excess is at most $0.30(y_i-1/4)^2$ by
the same concavity test at $0.746,1$. Failure now gives
$\Delta<1.10P+0.30Z$ and $0.7Z<0.1P+\Delta^2/4$.
If at least two $z_i$ are positive then $P\le2(0.31)^2$, so
$0.7Z<0.0193+(0.212+0.3Z)^2/4$, impossible by checking the endpoints
of $[1/16,0.75]$ containing $Z$ (at most one $z_i$ exceeds $1/4$). With just one positive $z_i=z$
we have $1/4<z\le0.75$ and $P\le0.31(\Delta+z)$. Thus
$\Delta<(0.341z+0.3z^2)/0.659<0.86z$, giving
$0.1P+\Delta^2/4<(0.031\cdot1.86\cdot4+0.86^2/4)Z<0.7Z$.

\emph{Five or more sites.}
The normalized vectors have off-diagonal inner products at most
$a=\epsilon/(1+\epsilon)$. Indeed $(r^2+s^2-4)/(2rs)$ increases in
each radius below two. There are no zero vectors with another active site.
Sum $(t+1)(t-a)$ over all ordered inner products $t$. The linear sum
is nonnegative and the sum of squares is at least $n^2/3$ by the trace
and rank of the Gram matrix. The off-diagonal terms of the polynomial
are nonpositive. Thus $n^2(1/3-a)\le2n(1-a)$ and $n\le6$.

Call $y_i>\epsilon$ large. Each such vector has negative inner
product with every other vector. There are at most three large vectors.
Indeed any four would be linearly dependent, but a relation with
both signs gives two equal positive combinations on disjoint sets
with negative mutual inner product. A one-sign relation is excluded
by pairing with a fifth vector.

Take any $k\ge1$ of the large vectors with sum of their $y_i$ equal to
$S$. Their Gram matrix $G$ is positive definite with nonpositive
off-diagonal entries, so $G^{-1}$ is entrywise nonnegative by expanding
$(I-(I-G/\|G\|))^{-1}$ in a geometric series in the operator norm.
Project the remaining vectors onto the orthogonal complement of
their span. Two projected vectors have nonnegative inner product,
since $n-k>4-k$ and a family of pairwise negative inner products
in dimension $3-k$ is affinely independent. The complementary
projections onto the span have inner product at least
$d^TG^{-1}d$ for $d_i=y_i-\epsilon$, since both lists of negative
inner products with the selected vectors dominate $d$ in magnitude.
Consequently
\[
 2\epsilon\ge d^TG^{-1}d
 \ge (S-k\epsilon)^2/(\mathbf1^TG\mathbf1)
 \ge (S-k\epsilon)^2/(2k(1-S)).
\]
Thus $S\le 2\sqrt{k\epsilon}-k\epsilon$, below $0.43,0.573,0.669$
for $k=1,2,3$ respectively. In particular every radius exceeds one.

Now take all large vectors. Each remaining site has weight below $0.1$ and each
large site has excess below $0.04$. This suffices for $k\le1$ and for
$k=2$ when $S\le0.52$. If $0.52<S\le0.54$ both large entries exceed $0.09$
and one exceeds $0.25$, so their total excess is at most $1.1(0.16)^2$.
For $S>0.54$ the same bound is $1.1(0.14)^2$. Adding at most $0.4$
proves the claim. For $k=3$ every pair of small vectors has nonnegative
inner product by the projection argument in dimension zero. Hence the
small $y_i$ sum to at most zero, and their total weight is bounded by
$3(1.10)(0.25^2+0.06^2)<0.219$ by expansion. This suffices when
$S\le0.66$. Otherwise the largest entry exceeds $0.22$ and the three
excesses sum to less than $0.081$, giving a total below
$0.669+0.081+0.219<1$.
\end{proof}

\subsection{Integration at the local scale}

Throughout the
remaining argument assume $\sigma<0.010$ and $80H/(uA)<0.073$.
We measure distances in units of $r_u(y)$, so $t$ will now denote
a scaled distance.

Fix a distinct configuration. For each site take $h$ half its
nearest-neighbor distance and orient the polar axis toward that neighbor,
breaking ties by index. Put $t=q|y-x_i|$, $m=qh$,
$n=(y-x_i)/|y-x_i|$, $z$ the polar cosine and $\xi=tn$. If $N=1$
take $m=\infty$ with an arbitrary axis, using the constant large-$m$
branches below. The site is counted when $t<1$. The inequality
$tz>m$ says that $y$ lies beyond the perpendicular bisector of the
segment joining the site to its neighbor. In that case the neighbor
is closer to $y$, so the counted site cannot be the owner.

Figure~\ref{fig:screening} shows this geometry for a fixed radius.
The next lemma controls the error when the radius varies with $y$.

Use the probability average
\[
 [f]=(uA)^{-1}\mathbb E\int q^4\sum_i{\bf1}_{t_i<1}f_i\,d\nu .
\]
Then $[|\nabla q|^2/q^4]=\sigma^2$ since $\mathbb E N_u=u$ pointwise.
The next identity estimates the error made by treating the scale as
constant when integrating a divergence.

\begin{lemma}[Divergence at a moving scale]\label{lem:moving-scale}
For each site take a vector field $F(\xi,m)$ for which the weak
chain rule holds under the above substitution. Then
\begin{equation}\label{eq:cone-div}
 \operatorname{div}_y(q^3 F)=q^4\operatorname{div}_\xi F+
 q^2\nabla q\cdot\mathcal D F,\qquad
 \mathcal D=3+t\partial_t+m\partial_m .
\end{equation}
Suppose $F$ vanishes for $t\ge1$ with zero trace at $t=1$,
is bounded near the sites, and the flux of $q^3F$ at infinity
vanishes. If the terms are integrable, then
\begin{equation}\label{eq:cone-test}
 |[\operatorname{div}_\xi F]|\le\sigma[|\mathcal D F|^2]^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Differentiating $q^3$, $\xi=q(y)(y-x_i)$ and $m=q(y)h$ gives the
three terms of $\mathcal D$. When $N=1$ omit $m\partial_m$.
Integrate~\eqref{eq:cone-div}, sum over sites and average. The
divergence on the left integrates to zero, so
$[\operatorname{div}_\xi F]=-[q^{-2}\nabla q\cdot\mathcal D F]$.
Cauchy--Schwarz gives~\eqref{eq:cone-test}.
\end{proof}
We check the weak derivatives and boundary terms for all the fields
together at the end of the argument.

\paragraph{Rescaling the packing weight.}
When $m<1$ we shrink the packing radius to $m$. Let
$\beta=\min(m,1)$, $\ell=1-\beta^3$, $\Omega=U(t/\beta)$.
At each $y$ put $v_i=(x_i-y)q/\beta_i$ for the active weights.
For $\beta_i\ge\beta_j$, $|v_i-(\beta_j/\beta_i)v_j|\ge2$
by the half separations. Since $|v_i|<2$, convexity gives $|v_i-v_j|\ge2$,
so $\sum\Omega_i\le1$ by Lemma~\ref{lem:six-pack}.
The loss of volume in this rescaling is the fraction $\ell$.
To compare the rescaled weight with a constant on the unit ball,
take a radial primitive and subtract a term of equal total mass. Set
\[
 P(t,\beta)=\int_0^t3s^2U(s/\beta)\,ds,\quad k=P(R,1),\quad
 F_P=\frac n{3t^2}(P(t,\beta)-k\beta^3\min(t^3,1)).
\]
Then $\operatorname{div}_\xi F_P=\Omega-k\beta^3{\bf1}_{t<1}$.
Integrating the polynomial pieces gives
$0.74759<P(1,1)<0.74761$ and $1.21710<k<1.21711$.
By scaling and monotonicity $0.74759\beta^3t^3\le P\le t^3$
for $t<1$. There the radial coefficient of $\mathcal D F_P$ equals
\[
 \begin{cases}
 (4P-7k\beta^3t^3)/(3t^2),&m<1,\\
 (P-kt^3)/(3t^2)+t(\Omega-k),&m\ge1,
 \end{cases}
\]
of magnitude at most $1.515kt$ by
$(7\cdot1.21711-4\cdot0.74759)/(3\cdot1.21710)<1.515$.
For $t>1$ it equals $-4(k\beta^3-P)/(3t^2)$ for $m<1$
and $t\Omega-(k-P)/(3t^2)$ otherwise.
For $1\le r=t/\beta<R$ the ratio $(k-P(r,1))/(r^2U(r))$
is below $1.08$. Through $1.18$ use the basic weight $Y(r)=(1-r^2/2)_+$.
With $x=r/\sqrt2$,
\[
 \frac{\int_r^\infty3s^2Y(s)\,ds}{r^2Y(r)}
 =\sqrt2\frac{(1-x)(3x+6+4/x+2/x^2)}{5(1+x)}
 \le2(4\sqrt2/5-0.7)<0.87
\]
by monotonicity. The extra integral above $1$ is below $0.039$,
while $r^2Y(r)>0.423$. Thereafter use $(R^3-1.18^3)/1.18^2<1.04$.
Thus $|\mathcal D F_P|/k\le1.20\Omega$ outside since
$\max(4\cdot1.08/3,R)<1.20k$.

\paragraph{Angular and radial tests on the unit ball.}
We shall compare averages over counted sites with averages for a
uniform point in the ball, first in angle and then in radius.
Denote the uniform mean in $z$ by $\bar f=\int_{-1}^1 f\,dz/2$.
For $\bar a=0$ set
\[
 H_a(z)=\frac{\int_{-1}^z a(v)\,dv}{\sqrt{1-z^2}},
 \qquad F_a=4t(1-t)H_a e_z+nt(t-1)a\quad(t<1),
\]
where $e_z$ is the unit tangent toward increasing $z$. Extend by zero.
On the sphere $\operatorname{div}_{S^2}(H_a e_z)=a$, hence
$\operatorname{div}_\xi F_a=[4(1-t)+4t-3]a=a$ even for $a=a(z,m)$
with $m$ held fixed. The radial correction ensures zero trace on the
actual surface $q(y)|y-x_i|=1$, whose normal need not be radial.
For $a=f(z)-\bar f$, $\mathcal D F_a$ has components
$t(16-20t)H_a$ and $t(5t-4)a$. Their factors are bounded by $4$ and $1$.
Since $|H_a|\le\frac12\sqrt{1-z^2}\operatorname{osc} f$ by subtracting
the two interval means, we get
\begin{equation}\label{eq:cone-angles}
 |[f]-\bar f|\le\sigma[a^2+16H_a^2]^{1/2}
 \le\sqrt5\,\sigma\operatorname{osc} f .
\end{equation}

For a radial function $f$ put $M_f=\int_0^1 3t^2f(t)\,dt$,
$B_f=t^{-2}\int_0^t s^2(f(s)-M_f)\,ds$ and $\tau_f=B_f+t(f-M_f)$.
Testing $n v(z) B_f$ on $t<1$ in~\eqref{eq:cone-test} gives
\[
 [fv]\le M_f[v]+\sigma\|\tau_f\|_\infty\sqrt{[v^2]},\qquad
 \|\tau_f\|_\infty\le\tfrac43\|f-M_f\|_\infty .
\]

\subsection{Angular concentration toward the nearest neighbor}

An angular weight concentrated near $z=1$ detects points beyond
the bisector even when $m$ is close to one. Concentration increases
the second moment of the test. We therefore smooth the edge of a
cap of area fraction $1/80$, keeping the mean weight equal to one.
Write $c_1=0.975$, $W=80{\bf1}_{z>c_1}$, $G_0=H_{1-W}$.
The tapered weight and its associated functions are
\[
 a=0.963,\quad e=0.987,\quad
 w=80\min\{1,(z-a)_+/(e-a)\},\quad
 G=H_{1-w},\quad V_1=w^2z^6/80 .
\]
Put $g=w(1-z^3)$, $\mu=\bar g$ and $\alpha=H_{g-\mu}/G$ off the poles.
The number $\mu$ measures the loss from replacing $w$ by $wz^3$.

\begin{lemma}[Moments of the tapered cap]\label{lem:angular-moments}
If $\sigma<0.010$, then $\bar w=1$, $\mu=0.039616747722$ and
\begin{gather*}
 0\le G\le G_0,\qquad [G_0^2]<4.30,\qquad [G_0^4]<11^2,\\
 [V_1]<0.906,\qquad [wz^3]\le[w]<1.14,\\
 -0.08<\alpha<0.00075,\qquad (1+\alpha)^2<1.002 .
\end{gather*}
\end{lemma}
\begin{proof}
\emph{The sharp cap.}
Below $c_1$ the primitive $G_0$ equals $\sqrt{(1+z)/(1-z)}$ and above $c_1$ it equals
$79\sqrt{(1-z)/(1+z)}$. Hence $G_0^2\le79$ and
\[
 \overline{G_0^2}\le\log80-(1+c_1)/2+79^2(1-c_1)^2/(4(1+c_1))<3.9 ,
\]
using $\log80<4.39$ by summing the exponential through degree fifteen.
For $f=G_0^2$, $|H_{f-\bar f}|\le4G_0$. Below $c_1$ the ratio
is the absolute difference between the left interval mean and
$\bar f$, both in $[0,4]$ since the former increases to
$2\log(80)/(1+c_1)-1<4$. Above $c_1$ use the right interval
mean and divide by $79$. Thus~\eqref{eq:cone-angles} gives
\[
 [G_0^2]\le3.9+\sigma\sqrt{335[G_0^2]+16}<4.30 .
\]
Here and below the final inequality follows by squaring at the
proposed threshold and comparing derivatives above it.
Put $p=G_0^4$. Integrating the two bounds
$4/(1-z)^2$ below $c_1$ and $79^4(1-z)^2/(1+c_1)^2$ above gives
\[
 \bar p\le\frac{2}{1-c_1}+\frac{79^4(1-c_1)^3}{6(1+c_1)^2}<107 .
\]
Below $c_1$ the mean of $p$ on $[-1,z]$ increases to at most
$160/(1+c_1)<107$. Above $c_1$ its mean on $[z,1]$ is at most $79^2$.
Subtracting $\bar p$ and using the two formulas for $G_0$ gives
$|H_{p-\bar p}|\le107G_0$, since the right interval contributes
the mean difference divided by $79$. If $[p]\ge121$, then
$[(p-\bar p)^2]\le79^2[p]$, so~\eqref{eq:cone-angles} implies
\[
 [p]\le107+0.010\sqrt{79^2[p]+16(107)^2(4.30)} .
\]
Squaring rules this out at $121$ and above, giving $[G_0^4]<11^2$.

\emph{The tapered cap.}
For positive integers $i$ and nonnegative integers $j$, use
\[
 \overline{w^iz^j}=\frac{80^i}2\left(
 \int_a^e \left(\frac{z-a}{e-a}\right)^i z^j\,dz+
 \int_e^1 z^j\,dz\right).
\]
Direct integration gives $\bar w=1$,
$\mu=\overline{w(1-z^3)}=0.039616747722$ and $\bar V_1<0.78546$.
The mean of the increasing $w$ on a left interval is at most one,
so $G\ge0$. Integrating from the left below $c_1$ and the right
above $c_1$ gives $G\le G_0$ since $0\le w\le80$.
For $f=w,V_1$ the same comparison gives
$|H_{f-\bar f}|\le(80/79)G_0$. Both functions increase and have
mean at most one. For $[f]\ge\bar f$ use
$[(f-\bar f)^2]\le80[f]$ in~\eqref{eq:cone-angles} to get
\[
 [f]\le\bar f+0.010\sqrt{80[f]+16(80/79)^2(4.30)} .
\]
Thus $[V_1]<0.906$ and $[wz^3]\le[w]<1.14$.

Below $a$ the ratio $\alpha$ is $-\mu$. For $a\le z<1$ denote the right
interval means of $w,g$ by $L_w,L_g$ respectively. Then
$L_w\ge 2/(1-a)>54$ and $\alpha=(\mu-L_g)/(L_w-1)$.
Since $w$ increases and $1-z^3$ decreases, their covariance on
the interval is nonpositive, so $0\le L_g/L_w\le3(1-z)/2$.
Consequently
\[
 -0.08<-\frac{54}{53}\frac{3(1-a)}2\le\alpha
 \le\frac{\mu}{53}<0.00075,\qquad (1+\alpha)^2<1.002 .
\]
\end{proof}

\subsection{The overlap forced by neighboring sites}

To compensate for the volume loss $\ell$ in the packing inequality,
we count sites for which $tz>m$. For a fixed $z>a$ the fraction of
the radial measure $3t^2\,dt$ on $(0,1)$ satisfying this inequality
is $(1-(m/z)^3)_+$. The next field compares this radial fraction
with the actual indicator and moves the weight towards the neighbor.

Use $\chi=\ell(1-w)+g-\mu$ and on $z>a$ put
$C=C(z,m)=(1-(m/z)^3)_+$ and $C_1=C(z,m/t)$, both zero elsewhere.
For $t<1$ set
\[
 F_C=\tfrac74 t(1-t^4)H_\chi e_z+nd(t)\chi
       +ntwz^3(C-C_1)/3,\qquad d(t)=t(t^4-1)/4 ,
\]
extended by zero. Its divergence at fixed $m$ equals
$\chi+wz^3(C-{\bf1}_{tz>m})$ by differentiating $t^3C_1$
and using $d'+2d/t=1-\tfrac74(1-t^4)$.
Now $\ell-\mu=\chi+w(\ell-1+z^3)\le\chi+wz^3C$.
Whenever $tz>m$, the neighboring site is strictly closer, hence
also counted and its residual potential larger. Each counted site beyond its
bisector therefore contributes one to $(N_u-1)_+$. Since $wz^3\le80$, equation~\eqref{eq:cone-test} gives
\begin{equation}\label{eq:loss}
 [\ell]\le\mu+80H/(uA)+\sigma[|\mathcal D F_C|^2]^{1/2}.
\end{equation}

\paragraph{Radial component of $\mathcal D F_C$.}
For this calculation only, write $x=t^4$, $d_1=3d+td'=t(2x-1)$,
$p_1=7t(1-2x)$ and $p_2=\tfrac{21}4 t(1-x)$.
The radial part independent of $w$ is $d_1(\ell-\mu)+d m\ell'$,
bounded by one at both endpoints of the affine dependence on
$m^3$ for $m<1$, and also for $m>1$. On the cone for $m>z$
the coefficient of $w$ is $d_1(1-z^3-\ell)-dm\ell'$,
of magnitude at most $1-a^3+0.75<0.99a^3$.
For $m<z$ it is
\[
 z^3t[(49-33x)C/12-(7-3x)/4-4C_1/3].
\]
After removing $z^3$, the concave piecewise affine function of $C$
has endpoints $-t(7-3x)/4$ and $-d_1$. Its kink value is
$t(28-49t^3-24t^4+33t^7)/12\le0.92$.
For $t^3\le24/33$ use $t(28-49t^3)/12$, maximized at $t^3=1/7$.
Otherwise use $(28-49(24/33)+9)/12$.
Hence the radial magnitude is at most $1+r(t)wz^3$ with
$r=1$ through $t=0.6$ and $r=t(7-3t^4)/4$ thereafter.
Indeed the latter function increases up to $t^4=7/15$ and then
decreases, and dominates $|d_1|$ above $0.6$ by direct comparison.
Thus $0.99\le r\le1.16$, $\operatorname{osc}(r^2)<0.38$ and
\[
 M_{r^2}=0.6^3+\tfrac3{16}\left[
 49(1-0.6^5)/5-42(1-0.6^9)/9+9(1-0.6^{13})/13\right]<1.175 .
\]
More precisely $1.17<M_{r^2}<1.1741$, so $|\tau_{r^2}|<0.26$.
Since $V_1^2\le80V_1$ the radial test gives
\[
 [r^2V_1]\le1.175(0.906)+0.26(0.010)\sqrt{80(0.906)}<1.089 .
\]

\paragraph{Angular component of $\mathcal D F_C$.}
The angular component divided by $G$ is
$p_1(\ell+\alpha)-p_2(1-\ell)$ for $m<1$ and $p_1\alpha$ for $m>1$.
By convexity of the square in $\ell$ its square after restoring
$G$ is at most
\[
 G^2[(1-\ell)f(t)+\ell j(t)],\qquad
 f=1.12p_2^2+0.06p_1^2,\quad j=1.002p_1^2 .
\]
Indeed $(p_2+0.08|p_1|)^2\le f$ by Young's inequality.

Bound $G$ by $G_0$ here.
For $a=f,j$ put $B_a=t^{-2}\int_0^t s^2(a(s)-M_a)\,ds$ and
$\tau_a=B_a+t(a-M_a)$. Apply~\eqref{eq:cone-test} with
$n G_0^2[(1-\ell)B_f+\ell B_j]$. After division by $G_0^2$ the
radial derivative under $\mathcal D$ is controlled by its three
endpoint values $\tau_f,\tau_j,\tau_f+3(B_f-B_j)$.

Here $5.62<M_f<5.63$ and $9.31<M_j<9.32$ by integration.
We have $0\le f<12$ since $p_2\le2.82$, $|p_1|\le7$, giving
$|B_f|\le4$, $|\tau_f|\le16$. Also $|B_j|\le10/3$.
Through $t=0.8$ use $j\le10$ by maximizing $p_1$ at $t^4=0.1$.
Above $0.8$ use $-tM_j/3\le B_j\le M_j(1-t^3)/(3t^2)$.
Thus $|\tau_j|\le10/3+1.002\cdot49-9.31<44$, and the mixed
endpoint costs at most $16+12+10$.
Thus the mean squared angular component is at most
\[
 5.63(4.30)+3.7[\ell G_0^2]+0.010(44)(11)
\]
by $[G_0^4]<11^2$. Using first $[\ell G_0^2]\le4.30$ gives
\[
 [|\mathcal D F_C|^2]\le
 1+2(1.16)(1.14)+80(1.089)+9.33(4.30)+0.010(44)(11)<12^2.
\]
By~\eqref{eq:loss}, $[\ell]\le\mu+0.073+12(0.010)<0.270$.

\paragraph{Using the bound on the lost volume.}
We now use the small mean of $\ell$ to improve the bound on $[\ell G_0^2]$.
Test $G_0^2$ in~\eqref{eq:cone-angles}
with its field multiplied by $\ell$.
On $m<1$ the angular derivative factors at the two
endpoints are $-12t(1-t)$ and $t(16-20t)$, bounded by four.
The radial factors are $3t(1-t)$ and $t(5t-4)$, bounded by one.
On $m>1$ the field vanishes. Hence
\[
 [\ell G_0^2]\le3.9(0.270)+0.010\sqrt{335(4.30)+16}<1.44 .
\]
This reduces the mean squared angular bound to
$5.63(4.30)+3.7(1.44)+0.010(44)(11)<34.38$.

\paragraph{Exterior packing mass.}
For $t<1$, $U(t/\beta)\ge(1-t^2/(2\beta^2))_+
\ge 1-t^2/2-\ell$ by splitting at $t^2=2\beta^2$ and using
$1-\beta^2\le\ell$. The radial test gives $[t^2]\le0.6+4\sigma/3$.
For $Z_{\rm out}=\sum_{t_i>1}\Omega_i$ packing therefore yields
\[
 \mathbb E\int q^4 Z_{\rm out}^2d\nu
 \le A(1-u[\Omega])
 \le A(1-u(1-(0.6+4\sigma/3)/2-0.270))<0.77^2 A .
\]

\paragraph{Weak derivatives.}
The packing field is continuous across $t=1$ and the moving support
edge. The other fields vanish at $t=1$. At the physical cone $z=c_1$
the jumps are radial and have zero normal component. At the poles
the meridional fields vanish. The positive parts and minima are locally
Lipschitz away from the sites within each angular piece, so the weak
chain rule applies, with either branch on a tie where the inner difference
has gradient zero a.e. In particular at $m=z$ the radial component
uses the chain rule for the entire composition. The sets $t=1$ have
zero volume by strict radial crossing. The fields are bounded near the
sites and the flux at infinity is $O(s^{-1})$ on spheres of radius $s$ since $q=O(s^{-1})$.
Thus integration on truncated domains yields the identities used above.
The bounds by $N_u$, the packing sum and Cauchy--Schwarz justify averaging.
In particular at either jump of $U$, for $m<1$ the level set
is on a physical sphere. For $m\ge1$ the inner jump is null by
strict radial crossing and at the exterior edge $t=R$ the
composed derivative is zero a.e.\ on that level set, consistent
with $U(R)=0$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:forced-overlap}]
The divergence of $F_P/k$ contains $-\beta^3$ inside the ball,
and subtracting the divergence of $F_C$ contributes at most
$-\ell+\mu$ there apart from the sites beyond the bisector.
Since $\beta^3+\ell=1$, the loss cancels.
Integrate~\eqref{eq:cone-div} for $F_P/k-F_C$. The frozen divergence
is at most $\Omega/k-(1-\mu){\bf1}_{t<1}
+80{\bf1}_{t<1,tz>m}$ per site.
Apply Cauchy--Schwarz inside as in~\eqref{eq:cone-test} and outside
using $|\mathcal D F_P|/k\le1.20\Omega$ and the estimate on
$Z_{\rm out}$. Summing $\Omega$ costs at most one by packing. Thus
\[
 \frac{80H}{uA}\ge 1-\mu-\frac1{ku}
 -\sigma\left(\frac{1.20(0.77)}u+
 [|\mathcal D F_P/k-\mathcal D F_C|^2]^{1/2}\right).
\]
The radial bounds add to $1.515+1+r(t)wz^3$. Only $F_C$ has
an angular component. Thus the coefficient of $\sigma$ is at most
\[
 \frac{1.20(0.77)}u+
 \sqrt{2.515^2+2(2.515)(1.16)(1.14)+80(1.089)+34.38}<12.55 .
\]
Since $1-\mu>0.96038$ and $k>1.21710$, the lower bound in
Proposition~\ref{prop:forced-overlap} follows. This completes the
proof of Theorem~\ref{thm:angular-screen}.
\end{proof}

\section*{Declarations}
\subsection*{Use of artificial intelligence}
OpenAI Codex assisted with mathematical exploration, drafting,
proof review and implementation of the exact checks.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The arXiv and Hexagon source packages include the verification files under
\path{anc/}. The Zenodo DOI is
\href{https://doi.org/10.5281/zenodo.25840910}{10.5281/zenodo.25840910}.
The annular calculation uses \path{floor/annuli.py}.
The two Fourier estimates use \path{certificate/laguerre.py}
and \path{certificate/fourfold.py}. Execute the latter with the Python module switch
\texttt{-m certificate.fourfold} from the directory
containing \path{certificate/}. Run the other files, including
\path{certificate/bisector.py}, directly. All inputs are in the
files.

\end{document}